\documentclass[12pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{array,booktabs,tabularx,longtable,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.85in,textheight=8.38in,centering,headheight=17pt,headsep=16pt,footskip=26pt]{geometry}
\definecolor{ink}{HTML}{142E43}
\definecolor{sea}{HTML}{006961}
\definecolor{stone}{HTML}{4D6573}
\definecolor{pale}{HTML}{EDF5F3}
\definecolor{gold}{HTML}{966022}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered,bookmarksopen=false,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Changing the Domain of a Mathematical Problem},pdfauthor={},pdfsubject={A field guide to reductions, structural invariants and proof discovery},pdfkeywords={mathematical discovery, reductions, tensor geometry, proof methods, computational complexity}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\makeatletter
\g@addto@macro\UrlBreaks{\do\a\do\b\do\c\do\d\do\e\do\f\do\g\do\h\do\i\do\j\do\k\do\l\do\m\do\n\do\o\do\p\do\q\do\r\do\s\do\t\do\u\do\v\do\w\do\x\do\y\do\z}
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex \@plus -1ex \@minus -.2ex}{1.7ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.8ex \@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}{-2.6ex \@plus -.6ex}{1.1ex}{\normalfont\normalsize\bfseries\color{ink}\raggedright}}
\makeatother
\setlist{itemsep=3pt,topsep=5pt,leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\routehead}{Methods}
\newcommand{\division}[3]{\clearpage\renewcommand{\routehead}{#2}\phantomsection\addcontentsline{toc}{part}{#1\space\space #2}\noindent{\sffamily\bfseries\color{gold}PART #1}\par\medskip
\noindent{\huge\bfseries\color{ink}#2\par}\medskip
\noindent{\color{sea}\rule{\linewidth}{.8pt}}\par\smallskip
{\noindent\large #3\par}\medskip}
\newcommand{\lesson}[2]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{8pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep}{\raggedright\textbf{\color{sea}#1.} #2}}\endgroup\par\medskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\bfseries\color{sea}MATHEMATICAL METHODS\hfill 16 DECEMBER 2026}\par
\vspace{1.5em}
\noindent{\raggedright\fontsize{31}{36}\selectfont\bfseries\color{ink}Changing the Domain\\of a Mathematical Problem\par}
\vspace{.55em}
\noindent{\raggedright\Large\color{sea}A field guide to reductions, structural invariants\\and proof discovery\par}
\bigskip\noindent{\color{gold}\rule{\linewidth}{.8pt}}\par
\medskip\noindent\textbf{Abstract.}
A useful change of domain preserves the information needed to return an answer. We develop a method for choosing that information before choosing a representation. Worked examples cover counting by graph gadgets, geometric lower bounds for tensor rank, universal existence by matching and polynomial chains, cancellation in determinants, symmetry, descent and effective limits. We give a sparse construction that encodes polynomial systems over every field in the ordinary rank of a binary tensor with a supplied optimal degeneration. Its slices have at most four nonzero entries in the specified direction. Over commutative rings we exhibit the solution scheme as a retract of the scheme of ordered decompositions of that length. Other examples separate a short adaptive rule from an exponential menu and derive a deterministic signed-moment test for exact matching under a variation bound. We compare human and machine-assisted discoveries by reconstructing the mathematical steps that made them checkable. A directory of problems, counterexamples and proposed experiments explains how to try these methods elsewhere and how to recognize when the transfer has failed.\par
\bigskip
\noindent{\sffamily\small\bfseries\color{sea}THREE WAYS TO READ THIS PAPER}\par\smallskip
\noindent Start a research problem on page~\pageref{sec:first}.
Follow a complete chain of reductions from page~\pageref{geo:color}.
Find a problem by number on page~\pageref{sec:index}.
\vfill
{\small\noindent\textbf{Scope.} Survey and research arguments. The dated literature record distinguishes preprints, announcements and independent checks. This text was developed with generative AI. The new arguments have not been independently refereed or formally verified.\par}
\clearpage
\renewcommand{\routehead}{Contents}
\begingroup\linespread{.92}\selectfont\tableofcontents\clearpage\endgroup

\renewcommand{\routehead}{Problem index}
\phantomsection\addcontentsline{toc}{part}{Index by Atlas number}\label{sec:index}
\noindent{\Large\bfseries\color{ink}Index by Atlas number}\par\medskip
\noindent The numbers follow ProofAtlas edition 36, correction 5 \cite{Atlas}.
Select a topic to go to its treatment. These entries include worked proofs,
restricted results and proposed tests.\par\bigskip
\begingroup\fontsize{10.35}{11.5}\selectfont\renewcommand{\arraystretch}{1.01}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlr@{\hspace{1.45em}}rlr@{}}
\toprule
\textbf{No.}&\textbf{Topic}&\textbf{Page}&\textbf{No.}&\textbf{Topic}&\textbf{Page}\\\midrule
31&\hyperref[atlas31]{Quantum PCP}&\pageref{atlas31}&399&\hyperref[atlas399]{Kazhdan--Lusztig}&\pageref{atlas399}\\
78&\hyperref[atlas78]{Kissing configurations}&\pageref{atlas78}&402&\hyperref[atlas402]{Plurality stability}&\pageref{atlas402}\\
126&\hyperref[atlas126]{Rational points}&\pageref{atlas126}&404&\hyperref[sec:tiles]{Integer tilings}&\pageref{sec:tiles}\\
164&\hyperref[atlas164]{Secret sharing}&\pageref{atlas164}&405&\hyperref[atlas405]{Self-avoiding walks}&\pageref{atlas405}\\
172&\hyperref[atlas172]{Deletion channel}&\pageref{atlas172}&407&\hyperref[atlas407]{Edge reconstruction}&\pageref{atlas407}\\
183&\hyperref[atlas183]{Semidefinite feasibility}&\pageref{atlas183}&409&\hyperref[atlas409]{Lonely runners}&\pageref{atlas409}\\
193&\hyperref[atlas193]{Qubit depolarization}&\pageref{atlas193}&414&\hyperref[atlas414]{Reed's conjecture}&\pageref{atlas414}\\
196&\hyperref[atlas196]{Infinite-domain constraints}&\pageref{atlas196}&420&\hyperref[atlas420]{Total coloring}&\pageref{atlas420}\\
203&\hyperref[sec:permutation]{Exact matching}&\pageref{sec:permutation}&429&\hyperref[atlas429]{Berge--Fulkerson covers}&\pageref{atlas429}\\
206&\hyperref[atlas206]{Shrinking sign regions}&\pageref{atlas206}&432&\hyperref[atlas432]{Directed girth}&\pageref{atlas432}\\
223&\hyperref[atlas223]{Grothendieck constant}&\pageref{atlas223}&433&\hyperref[atlas433]{Property B}&\pageref{atlas433}\\
238&\hyperref[atlas238]{Shrinking sign regions}&\pageref{atlas238}&437&\hyperref[atlas437]{Heilbronn triangles}&\pageref{atlas437}\\
241&\hyperref[atlas241]{Prescribing curvature}&\pageref{atlas241}&438&\hyperref[atlas438]{Maeda's conjecture}&\pageref{atlas438}\\
246&\hyperref[atlas246]{Vertex reconstruction}&\pageref{atlas246}&442&\hyperref[atlas442]{Packing two graphs}&\pageref{atlas442}\\
258&\hyperref[atlas258]{Rational function fields}&\pageref{atlas258}&446&\hyperref[atlas446]{MDS codes}&\pageref{atlas446}\\
270&\hyperref[atlas270]{Synchronizing automata}&\pageref{atlas270}&458&\hyperref[atlas458]{Continued fractions}&\pageref{atlas458}\\
273&\hyperref[atlas273]{Kronecker coefficients}&\pageref{atlas273}&467&\hyperref[atlas467]{Borsuk partitions}&\pageref{atlas467}\\
275&\hyperref[sec:limit]{Shannon capacity}&\pageref{sec:limit}&470&\hyperref[atlas470]{Markov uniqueness}&\pageref{atlas470}\\
282&\hyperref[atlas282]{Packing for clutters}&\pageref{atlas282}&472&\hyperref[atlas472]{Braid images}&\pageref{atlas472}\\
305&\hyperref[atlas305]{Fourier entropy}&\pageref{atlas305}&477&\hyperref[atlas477]{Kreisel's conjecture}&\pageref{atlas477}\\
306&\hyperref[atlas306]{Passage shapes}&\pageref{atlas306}&478&\hyperref[atlas478]{Hamiltonian line graphs}&\pageref{atlas478}\\
309&\hyperref[atlas309]{Complementarity}&\pageref{atlas309}&479&\hyperref[atlas479]{Graceful trees}&\pageref{atlas479}\\
316&\hyperref[atlas316]{Site percolation}&\pageref{atlas316}&482&\hyperref[atlas482]{Foulkes' conjecture}&\pageref{atlas482}\\
332&\hyperref[atlas332]{Schubert coefficients}&\pageref{atlas332}&483&\hyperref[atlas483]{Loop erasure}&\pageref{atlas483}\\
343&\hyperref[atlas343]{Ramsey numbers}&\pageref{atlas343}&486&\hyperref[atlas486]{Matroid $h$-vectors}&\pageref{atlas486}\\
344&\hyperref[atlas344]{Planar $k$-sets}&\pageref{atlas344}&487&\hyperref[atlas487]{Difference sets}&\pageref{atlas487}\\
357&\hyperref[atlas357]{Lieb--Oxford constant}&\pageref{atlas357}&490&\hyperref[sec:metric]{Steiner ratio}&\pageref{sec:metric}\\
359&\hyperref[atlas359]{Witsenhausen control}&\pageref{atlas359}&491&\hyperref[atlas491]{Latin transversals}&\pageref{atlas491}\\
368&\hyperref[atlas368]{Evasiveness}&\pageref{atlas368}&492&\hyperref[atlas492]{Lee balls}&\pageref{atlas492}\\
378&\hyperref[atlas378]{Trifferent codes}&\pageref{atlas378}&493&\hyperref[atlas493]{Tetrahedron packing}&\pageref{atlas493}\\
379&\hyperref[atlas379]{Maximal determinants}&\pageref{atlas379}&494&\hyperref[atlas494]{Strong edge coloring}&\pageref{atlas494}\\
388&\hyperref[atlas388]{Cap sets}&\pageref{atlas388}&499&\hyperref[atlas499]{Online matching}&\pageref{atlas499}\\
390&\hyperref[sec:exists]{Additive EFX}&\pageref{sec:exists}&500&\hyperref[atlas500]{Erd\H{o}s similarity}&\pageref{atlas500}\\
397&\hyperref[atlas397]{Minimal transversals}&\pageref{atlas397}&&&\\
\bottomrule
\end{tabular*}\par\endgroup
\medskip
\noindent\small For a transfer to a new problem, choose the closest obstruction
on page~\pageref{sec:first} and use the questions on page~\pageref{sec:finish}
to test the return argument.\normalsize

\division{I}{Choosing a representation}{Start at the desired conclusion. Work backwards until the missing implication becomes a question with a recognizable mathematical form.}

\section{A first hour with a stuck problem}\label{sec:first}

Suppose someone offers you an extraordinarily fast test for whether
a tensor is a limit of sums of $r$ simple tensors. What can you do
with it? A reduction from coloring would make it a graph algorithm.
A construction in which the tensor always has border rank $r$
would render it useless for deciding whether the tensor has rank
$r$. Both constructions occur in this paper. In both, the forward
map is elementary. The difference lies in the proof one can extract
from an arbitrary limiting witness.

We use the word \emph{transfer} for a mathematical implication obtained
by changing the objects in which a question is expressed. This includes
algorithmic reductions, passage to a quotient, an estimate on every
scale, or a proof of existence obtained by excluding a dual obstruction.
A useful transfer exposes the hypotheses of a theorem one can
actually apply.

\subsection{Choose a route by its obstruction}

\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}YYY@{}}
\toprule
What defeats the current approach? & First change to try & Test before committing\\
\midrule
Exponential search with local rules & Functional gates, colorings, bounded-degree covers & Count extensions of one witness.\\
Approximation without an exact witness & Incidence variety, common kernel, normalized chart & Send the pivot to zero.\\
Every parameter needs an answer & Dualize failure, use matching or fill a cycle & Force two choices to share a parameter.\\
An induction never closes & Extract conserved forms and rank the residual moves & Find a state missed by every guard.\\
A determinant cancels & Character twists, unsigned support or moments & Switch one alternating cycle.\\
A cut loses information & Keep the full relation on its interface & Try the equality matrix across the cut.\\
A generic theorem misses rigid examples & Change the allowed actions, descend a witness & Test the orbit of one rejected input.\\
A mean looks decisive & Ask for a modulus or propagation of failure & Insert one late obstruction.\\
\bottomrule
\end{tabularx}
\end{center}

\noindent For exact reductions start with Sections~\ref{sec:fibres}
and \ref{sec:gate}. For universal existence see
Sections~\ref{sec:exists} and \ref{sec:fill}. For a partially
successful symbolic procedure see Sections~\ref{sec:permutation}
and \ref{sec:moment}. Research tasks appear in
Section~\ref{sec:projects}. Numbered problem references use
ProofAtlas, December 13, edition 36, correction 5 \cite{Atlas}.
The numbers locate questions. They do not certify current openness.

\subsection{Write two implications separately}

\begin{enumerate}
\item \textbf{Minutes 0--10.} State domains, quantifiers and output.
Replace \emph{solve} by decide, construct, count, approximate, classify,
or prove existence. Draw a bar after the data known when each choice
is made. Write a yes instance, a no instance if possible, and a
boundary instance.
\item \textbf{Minutes 10--20.} List one invariant that survives each
permitted change and a pair of objects it cannot distinguish. If
their required answers differ, that invariant alone cannot suffice.
\item \textbf{Minutes 20--35.} On one sheet build the new object
from a genuine witness. On another grant an adversary \emph{any}
object accepted by the new test. Recover the original assertion.
Do not assume the adversary used your construction.
\item \textbf{Minutes 35--45.} Calculate the price of this reverse
proof. Include denominators, precision, number of parameters, common
state space and access to an oracle. Compose two reductions.
\item \textbf{Minutes 45--60.} Remove one hypothesis at a time.
Keep the first small failure. Search under the equivalent formulation,
including withdrawn versions. Write the next lemma so another
mathematician can attempt it without accepting the whole plan.
\end{enumerate}

This procedure puts backward planning and revision by counterexample
to work \cite{Polya,Lakatos}. The time boxes are suggestions.
The best outcome of a first pass is often a smaller question that
isolates where the old proof fails.

\subsection{How much structure must return?}

Let $W_x$ be source witnesses and $V_{f(x)}$ target witnesses.
Decision needs equivalence of nonemptiness. Search needs recovery
with a resource bound. For counting let $d:V_{f(x)}\to W_x$
have fibres $E(w)$. Then $|d^{-1}(U)|=c|U|$ for every subfamily
$U\subseteq W_x$ exactly when $|E(w)|=c$ for each $w$.
Take singletons for necessity and sum for sufficiency. An identity
of totals alone allows compensating errors. A group size supplies
the factor if the action on each fibre is free and transitive.

Geometry may demand more. The schemes $\operatorname{Spec}K$ and
$\operatorname{Spec}K[e]/(e^2)$ have one point over every field
extension of $K$. Over $K[t]/(t^2)$ the second admits every image
$e\mapsto at$. This test separates field points from families.
Section~\ref{sec:gate} uses it to choose between arithmetic gates.
Similarly, labeling equivalence classes and selecting a member of
each class are different computational tasks \cite{Canon}. Finding
an actual transformation between two members adds another obligation.

If the output optimum is $ax+b$ with $a>0,b\ge0$, the promise
$x\le L$ versus $x\ge U>L>0$ gives ratio
\[
 \frac{aU+b}{aL+b}=1+\frac{a(U-L)}{aL+b}.
\]
Under a second transformation $y\mapsto cy+d$, $c>0$, the slope
becomes $ca$ and the offset $cb+d$. An uncertainty of $e$ on
each final value leaves absolute separation $ca(U-L)-2e$.
A chain of exact identities can be useless for approximation
hardness. In an adaptive oracle reduction check that every query,
even after a surprising answer, satisfies the promise or that any
off-promise behavior is harmless.

\section{A laboratory for exact encodings}\label{sec:fibres}

Consider a finite constraint system. A variable with $q$ possible
values can be represented by $q$ bits, one clause requiring at least
one and pairwise clauses forbidding two. A forbidden tuple gives
one clause excluding its simultaneous selections. This costs
quadratic size per domain and linear size in the explicit forbidden
table. If a relation is given by a circuit, enumerating its forbidden
table may be exponential. Instead give every gate a new bit and
write clauses excluding precisely the wrong rows of its truth table.
Acyclicity makes the extension unique. Unused source variables must
remain in the count.

Before translating, check for cheaper algebra. Parities are linear
over $\mathbb F_2$, so elimination gives a free dimension and hence
a count. A binary clause $x\lor y$ gives the two implications
$\neg x\Rightarrow y$ and $\neg y\Rightarrow x$.
If a variable and its negative share a strongly connected component,
no assignment exists. Otherwise set the later component in each
opposite pair true in a topological order. A violated implication
and its contrapositive would force a cyclic chain of inequalities
in that order. This gives a decision and search algorithm. It does
not give a formula for the number of assignments.

\subsection{A functional disjunction in two triangles}

Use a triangle with vertices $F,T,B$ as a palette for proper
three-coloring. For each variable join two literal vertices to
one another and to $B$. They must take opposite Boolean colors.
For Boolean inputs $x,y$ create four vertices $a,b,c,z$, triangles
$(x,a,b)$ and $(b,c,z)$, and edges $Fa,Tb,yc,Bz$.
With the palette fixed, the entire truth table is
\[
\begin{array}{cc|cccc}
x&y&a&b&c&z\\ \hline
F&F&T&B&T&F\\
F&T&T&B&F&T\\
T&F&B&F&B&T\\
T&T&B&F&B&T
\end{array}
\]
Indeed the first triangle forces $a,b$. With $b=B$ the second
triangle forces $c$ opposite $y$, while with $b=F$ it forces
$z=T$ and $c=B$. The output is $x\lor y$ and all auxiliary
choices are forced. Chain the gates for each long clause and join
the output to $F$. Join a unit literal directly to $F$. An empty
clause creates a vertex adjacent to the whole palette.

For $n$ variables and clause counts $m_k$, put
$g=\sum_{k\ge2}(k-1)m_k$, $h=\sum_{k\ge2}m_k$.
Write $u$ for the number of distinct signed unit clauses and $e$
for the indicator of an empty clause. The graph has
\[
       3+2n+4g+e\ \text{vertices},\qquad
       3+3n+10g+h+u+3e\ \text{edges}.
\]
The four rows hold even when the inputs coincide. Each model has
six labeled extensions, one for each permutation of the triangle.
For example $x\lor y$ has three models and eighteen colorings.
A gadget with the correct output but two ways to complete the
last row would give twenty-four. Testing only satisfiability would
miss the defect.

\subsection{Paying for a choice only once}

To count independent sets instead, shorten clauses of width above
three by replacing two literals by their disjunction and enforcing
the gate by its three defining clauses. This preserves counts.
An empty clause can be sent directly to a triangle with threshold
two. Otherwise let $N,M,L$ count variables, clauses and occurrences
after shortening. Arrange $t+2$ consecutive false--true pairs around
an even cycle for a variable occurring $t$ times. Reserve a distinct
pair for each occurrence. The two extra pairs make even an unused
variable a simple cycle. Each clause gets a clique of choices in
literal order. Join choice $j$ to the vertex making its literal
false and to every vertex making an earlier literal in that clause
true.

\begin{proposition}\label{prop:cover}
With $P=2N+L$, independent sets of size at least $P+M$ are in
bijection with models. The graph has maximum degree at most five.
\end{proposition}
\begin{proof}
Each pair and clique contributes at most one vertex. At equality
every pair is occupied. A true choice prevents the following false
choice, hence an entire cycle agrees. Exactly the first true literal
is available in a satisfied clause. The construction reverses by
choosing these vertices. A cycle vertex has two cycle neighbors and
at most two additional neighbors. A choice has at most two clique
neighbors and three tests.
\end{proof}

Complementation now counts covers of size at most $|V|-P-M$.
This is the point to choose the next domain. If the downstream
theorem prices covers, the second representation exposes the
quantity needed. If it tests a coloring by a rank-one section, the
first can be shorter. A later equality of optimum values does not
automatically preserve the number of optimal decompositions.

\lesson{Practical check}{Before writing a solver, use a contradictory
clause, a tautology, a free variable and two repeated literals.
The four cases detect a lost empty instance, a missed symmetry,
a projected variable and a silent change of multiplicity.}

\section{Choose the transformations, then the invariant}\label{sec:action}

If acceptance is invariant on an orbit, sampling inside that orbit
cannot improve acceptance at a rejected point. A set of density
$1-1/N$ can miss one fixed point of an action on $N$ elements.
In average-case tensor isomorphism, for example, a reliable test for
most source tensors against \emph{every} target still permits failure
on an entire exceptional family.

\subsection{A short universal list}

Let a finite alphabet index $r$ by $r$ matrices $A_s$ over a field.
Multiply in word order and include the empty word. For input $x$
let $b_x$ be a column and $\lambda$ a fixed row. Trying word $w$
succeeds if $\lambda A_w b_x\ne0$. Assume success supplies a
decodable solution.

\begin{proposition}\label{prop:words}
If $d=\dim\operatorname{span}\{\lambda A_w\}$ is positive, a common
list of $d$ words of length at most $d-1$ succeeds on every input
on which any word succeeds. If both the row and column depend on
the input, at most $r^2$ words of length at most $r^2-1$ suffice.
\end{proposition}
\begin{proof}
Queue the empty word with its row if nonzero. Extend each queued
row by each generator on the right, retaining and queuing a word
only if its row increases the span. At exhaustion the span contains
$\lambda$ and is invariant under every generator. Each retained
word has a chain of retained prefixes. Vanishing on a basis is
vanishing on the span. The zero case needs no words. For variable
readouts work in matrix space starting at the identity, with linear
test $A\mapsto\lambda_x A b_x$.
\end{proof}

This is the reachable-space calculation familiar from weighted
automata \cite{Kiefer}. Over rational inputs clear denominators
per generator. Scaling does not affect nonvanishing and the entry
bit length grows at most linearly in word length for fixed generators.
A cyclic shift with first-coordinate readout and inputs all coordinate
vectors needs all $r$ residues and a word of length at least $r-1$.
With variable readouts and all matrix units as generators, a product
is zero, the identity or a matrix unit. Testing off-diagonal entries
requires $r(r-1)$ different words.

For tests that must succeed for the same word, tensor the corresponding
rows, columns and generators. A product of scalars detects conjunction
over a field. The dimension multiplies. Using independent words
would let one coordinate vector expose both coordinates under
different permutations though it can never do so at once. For a
disjunction concatenate lists. Adding the outputs can cancel.

\subsection{The price of insisting on permutations}

Let $B$ be an $n$ by $k$ matrix of full column rank, $1\le k\le n$.
A trial permutes the rows and tests invertibility on the first $k$.
The exterior power $\bigwedge^k B$ records precisely the minors.
A universal list needs $\binom nk$ permutations. Take $B$ to consist
of the coordinate columns in each possible $k$-set. Only trials
with exactly those rows first succeed. One permutation per set
attains the bound. For central $k$ this is exponential even though
adaptive elimination finds a pivot in polynomial time.

Allow linear mixing in characteristic zero. Read a column $b$
as the polynomial $f_b(t)=\sum_{j=0}^{n-1}b_jt^j$. Let $H(t)$
take derivatives of orders zero through $k-1$ at $t$.
Then $\det(H(t)B)$ is a Wronskian. Change column basis to get
distinct increasing degrees $d_1,\ldots,d_k$. Its coefficient
at degree $\sum d_i-k(k-1)/2$ is the product of leading coefficients
times the Vandermonde in the degrees. The falling factorials are
monic in their respective degrees, proving the determinant identity.
Lower terms cannot affect it. The maximum possible degree, using
the $k$ largest degrees below $n$, is $k(n-k)$. Changing the basis
back multiplies by a nonzero constant. Consequently $k(n-k)+1$
fixed evaluations suffice. Appending the remaining derivatives
completes each trial to an invertible change of rows by Taylor
expansion. Compare the rank condensers of \cite{Forbes}.

In characteristic $p$ ordinary derivatives fail on $1,t^p$.
When $p\ge n$ the degree argument works with enough distinct points,
possibly requiring an extension. A point solving $x^2+1=0$ over
the complex numbers need not descend to a real point.

\subsection{A descent test that works}

Let $L/K$ be a finite Galois extension and $U\subseteq L^n$ an
$L$-linear subspace stable under every coordinatewise automorphism.
The unique reduced row echelon basis matrix of $U$ is sent to another
reduced matrix with the same pivot conventions and row space.
Uniqueness fixes each entry, so the rows are over $K$. This
supplies a witness downstairs even when individual vectors supplied
upstairs are not fixed. By comparison, a conjugation-stable pair
of nonreal points need not have a real member. The linear span
may descend while all the distinguished rank-one generators one
hoped to use are lost.

\lesson{Check the action}{A successful mixture of rows must still
describe an allowed object and give an answer after decoding.
If the input class is binary, general linear changes can leave it.
If the test is orbit invariant, try a new ambient representation
with a proved return map before launching another random search.}

\division{II}{Tensor geometry}{A graph constraint becomes a linear section. A limit of decompositions becomes a subspace condition. The cost of repairing that condition determines which hardness statement returns.}

\section{A coloring test that fails by exactly one term}
\label{geo:color}

Suppose a tensor has $r$ independent matrix slices. The easiest
possible decomposition to describe is a basis of $r$ rank-one matrices
for their span. Now allow a sequence of such decompositions and take a
limit. The individual matrices can diverge or coalesce, and a count of
the rank-one matrices remaining in the limiting span can be misleading.
This section gives a setting in which a graded calculation restores the
force of that count. We then ask how many additional terms an instance
failing the test actually needs.

We use the coloring construction of Ganz~\cite[Chapters 2--5 and 7]{T01}.
The upper bound on negative instances will come from relaxing just one
equation. This sharpens the bound in \cite[Proposition 16.1]{T01}.
Our second reduction, from vertex cover, will use a different obstruction
to degeneration~\cite{T02}. H\aa stad~\cite{T05} established hardness of ordinary rank over
the rationals and NP-completeness over fixed finite fields.
Swernofsky~\cite{T07} obtained ordinary rank approximation hardness
over every field for factors below $1+1/1852$. Neither lower bound
is automatically preserved on taking a closure. A further distinction
concerns geometric rank in the sense of Shitov~\cite{T16}. That
invariant measures the codimension of a bilinear zero set. Here we
study the number of simple terms in a limiting decomposition.

The contrast between the sizes of the two
gaps has consequences for how one chooses a source problem.

\subsection{What stays closed when the slice space moves?}
\label{geo:hilbert}

For a field $K$, let $R_K$ be ordinary rank over $K$. We write
$\underline R$ for border rank over an algebraic closure, defined
using Zariski closure. When working geometrically, write
$\mathrm{cR}$ for cactus rank and $\underline{\mathrm{cR}}$ for
border cactus rank. In detail, a nonzero tensor has cactus rank
at most $s$ if its projective point belongs to the linear span of
a finite subscheme of length at most $s$ on the Segre variety of
simple tensors. The linear span is cut out by the linear forms
vanishing scheme-theoretically. Take the closure of the union of
these spans for the border version. All four ranks of zero are
zero. We will only use the comparisons
\[
 \underline{\mathrm{cR}}\le \underline R\le R_K,\qquad
 \underline{\mathrm{cR}}\le \mathrm{cR}\le R_K .
\]
Reduced points suffice for a list of summands. A scheme can also
encode infinitesimal information, and its length counts that
information. For broader treatments see \cite{T10,T11}.

Let $T\in A\otimes B\otimes C$, with $\dim C=r$ and the contraction
$C^*\to A\otimes B$ injective. Write $W$ for its image. A list of
$r$ simple terms for $T$ gives a rank-one basis of $W$, since the
$r$ first-two-factor products must span the image. Conversely,
expanding the given slices in a rank-one basis gives a list of $r$
terms. More generally, if $W$ lies in the span of $s$ rank-one
matrices, possibly outside $W$, the same expansion gives a list of
at most $s$ terms. This last observation will be important in the
negative case.

Over the algebraically closed field, put $M(t)=\sum_{i=1}^r t_i T_i$
for the matrix of a general slice, where $T_i$ are the given slices.
Let $I_T$ be the ideal generated by the two-rowed minors of $M(t)$
in the polynomial ring $S$ on the $r$ variables. Set
\[
                         h_T(d)=\dim(S/I_T)_d .
\]
Use the ideal as generated, \emph{before saturation}.

\begin{lemma}[The slice test, after {\cite[Theorem 7.2]{T01}}]
\label{geo:slicetest}
If $\underline{\mathrm{cR}}(T)\le r$, then $h_T(d)\ge r$ for every
$d\ge1$.
\end{lemma}
\begin{proof}
First let $Z$ be a finite spanning scheme of length at most $r$.
Restrict linear forms on $A\otimes B$ along the projection of $Z$ to
the first two factors. This gives a map to the sections of an
invertible sheaf $\mathcal L$ on $Z$. Its kernel is contained in
$W^\perp$. Indeed, multiplying such a form by any linear form in the
third factor gives a trilinear form vanishing on $Z$, hence vanishing
on $T$. The image of restriction therefore has dimension at least
$r$. Since the space of sections of $\mathcal L$ has dimension equal
to the length of $Z$, equality holds throughout. In particular the
kernel is $W^\perp$ and restriction is surjective.

Choose a linear form nonzero at all projected support points. This is
possible since the field is infinite. The form trivializes $\mathcal L$
on every local Artin component. Multiplying by its $(d-1)$st power
gives surjectivity of degree-$d$ restriction onto an $r$-dimensional
space. It factors through the degree-$d$ polynomials on $W$ modulo
$I_T$, since the projection into matrix space lies on the two-factor
Segre scheme. Thus $h_T(d)\ge r$.

For $d\ge2$ put the coefficient vectors of the products of every minor
by every monomial of degree $d-2$ into a matrix. The rank of this matrix
is $\dim S_d-h_T(d)$, and its entries are polynomial in the entries
of $T$. The condition $h_T(d)\ge r$ is closed. For $d=1$ it is automatic.
Taking closure on the open locus of injective flattenings proves the
lemma.
\end{proof}

The proof uses the full length budget at the first restriction map.
With even one extra unit of length the dimension argument need no
longer identify its kernel with $W^\perp$. A calculation in a single
slice space would then miss directions needed to span $T$.

\subsection{Making one coloring supply a basis}

Let $G$ be a simple graph on $m\ge2$ vertices with $b$ edges.
Three-colorability is NP-complete~\cite{T40}. In two copies of the
graph, give each vertex a part with four symbols, three colors and a
dummy. Add a final part with two selectors $\sigma_1,\sigma_2$.
The following rules define a compatibility graph $H$ on the symbols.
\begin{enumerate}
\item A part has no internal edges. Within one copy, distinct parts
allow every pair except equal genuine colors at adjacent vertices
of $G$.
\item The two ordinary copies are joined completely.
\item The selector $\sigma_j$ is joined to every ordinary symbol
except the dummies in copy $j$.
\end{enumerate}
Let $k=2m+1$ be the number of parts, $a=8m+2$ the number of symbols
and $e$ the number of edges of $H$. Counting within copies, across
copies and at the selectors gives
\[
 e=2\left(16\binom m2-3b\right)+16m^2+14m
   =32m^2-2m-6b .
\]
A clique meeting every part is called full. It selects a genuine
coloring in the copy specified by the selector. Conversely a coloring
can be used in either active copy and completed by dummies in the
inactive copy.

Let $U$ be the space of vectors on the symbols whose sums over all
parts agree. It has dimension $u=a-k+1=6m+2$. Choose a reference
transversal with one symbol in every part, with no compatibility
condition. Its indicator and the indicators of all transversals
obtained by replacing one symbol form a basis of $U$. The differences
give the zero-sum subspace within each part, and the reference
indicator has common sum one.

\begin{lemma}\label{geo:span}
If $G$ has a coloring, the indicators of the full cliques span $U$.
\end{lemma}
\begin{proof}
Fix one coloring. For each selector freeze the corresponding active
copy at that coloring. In the inactive copy start with dummies and
change any one part to any genuine color. All of these choices give
full cliques. Taking differences produces all ordinary within-part
differences, since each copy is inactive once. Modulo these differences,
a vector of $U$ is determined by its two selector entries. The initial
cliques for the two selectors project to the two coordinate vectors
there.
\end{proof}

The duplicate copy permits a symbol to contribute a direction to
the linear span even if that symbol never occurs in any genuine
solution. Requiring many distinct solutions of the source instance
would have changed the completeness condition.

\subsection{Binary slices and a calculation by supports}

Work in characteristic zero on symmetric matrices with indices $0$
and the $a$ symbols of $H$. Write
\[
 M_{00}=c,\quad M_{0i}=M_{i0}=M_{ii}=u_i,\quad
 M_{ij}=M_{ji}=v_{ij}\quad(ij\in E(H)).
\]
All other entries are zero. Define $q_i=u_i-\sum_{j\sim i}v_{ij}$,
using the same edge variable in both orders. Impose $q\in U$ and call
the resulting space $W$. Its free coordinates are $(c,v,q)$ because
one may add the incident sums back. Thus
\[
                 N=a+1,\qquad r=\dim W=1+e+u .
\]
For a clique $S$ let $z_S$ have entries $(1,\chi_S)$ and put
$B(S)=z_S z_S^{\mathsf T}$. Each selected vertex has $|S|-1$
selected neighbors. Consequently
\begin{equation}\label{geo:q}
                    q(B(S))=(2-|S|)\chi_S .
\end{equation}
The squares for the empty clique and all edges form a basis of the
kernel of $q$ on $W$. Adjoin the matrices $(c,v,q)=(0,0,\chi_F)$
for the reference transversal and its single replacements. These
are binary even when $F$ contains a forbidden pair, since their edge
coordinates vanish. We now have $r$ binary symmetric slices of an
$N\times N\times r$ tensor $T_G^{\rm col}$, constructed without a
coloring. Writing the dense tensor costs $O(m^4)$ entries.

If $G$ is colorable, Lemma~\ref{geo:span} and the nonzero multiplier
$2-k$ in \eqref{geo:q} give a basis of squares after adjoining
suitable full cliques to the kernel basis. Hence $R_{\mathbb Q}=r$.
In the other direction we compute the graded dimension exactly.

\begin{proposition}[Support calculation, {\cite[Theorem 5.1]{T01}}]
\label{geo:support}
For the indicated tensor and $d\ge m+1$,
\[
          h_{T_G^{\rm col}}(d)=1+e+\#\{\text{full cliques of }H\}.
\]
\end{proposition}
\begin{proof}
The entries of the generic slice span the linear forms in the slice
coordinates, by independence of the slices. Display a product of $d$
entries as a pairing of $2d$ labels. Symmetry reverses pairs, and the
minor identities $M_{ij}M_{\ell h}=M_{ih}M_{\ell j}$ switch partners.
To obtain any prescribed pairing, form one required pair by a switch,
keep it fixed and continue with the other labels. Thus the class in
the quotient depends only on the multiset of labels. Two distinct
nonadjacent nonzero labels kill the product by being paired together.
Two occurrences of a nonzero $i$ can be paired and replaced by $0,i$
using $M_{ii}=M_{0i}$. Repeating leaves a clique support $S$, with
each element present once, and zeros filling the remaining positions.
Write $P_d(S)$ for this class. There was no division by $M_{00}$.

Suppose $0<s=|S|<k$. The class $P_{d-1}(S)$ exists, since
$s\le k-1\le2d-2$. Multiply it by the difference of the sums of $q$
over a part meeting $S$ and a part missing $S$. The result is zero.
Look at the terms retaining support $S$. The unique selected symbol
of the first part supplies one positive term from $u_i$ and $s-1$
negative edge terms. The missed part supplies none. All remaining
nonzero terms strictly enlarge the support. Thus
\[
              (2-s)P_d(S)+\sum_{J\supsetneq S} a_JP_d(J)=0 .
\]
Descend through the support sizes, solving for each nonempty proper
support except those of size two. The empty, edge and full supports
therefore span. To prove independence evaluate on the corresponding
squares. The value of $P_d(S)$ on $B(J)$ is $\mathbf 1_{S\subseteq J}$.
Ordering both lists by increasing size gives a triangular matrix with
unit diagonal.
\end{proof}

When $G$ is uncolorable the value is $1+e<r$.
Lemma~\ref{geo:slicetest} therefore rules out even border cactus
rank $r$. The argument applies to unrestricted three-factor
decompositions. Symmetry was used only in computing the quotient for
the specified input. The degree calculation is a proof device. The
coefficient matrix in the closed test has $\binom{r+d-1}{d}$ columns,
which need not be polynomial in $m$.

\subsection{Removing the selector equation}
\label{geo:relaxation}

Proposition 16.1 of \cite{T01} gives a rational upper bound $r+2m$
without computing a coloring. One can tighten this to $r+1$. The
observation is that only one equation couples the two selector
coordinates to the ordinary parts.

\begin{theorem}\label{geo:plusone}
On every input of the construction,
\[
\begin{aligned}
 R_{\mathbb Q}(T_G^{\rm col})
 &=R_{\mathbb C}(T_G^{\rm col})
  =\mathrm{cR}_{\mathbb C}(T_G^{\rm col})\\
 &=\underline R_{\mathbb C}(T_G^{\rm col})
  =\underline{\mathrm{cR}}_{\mathbb C}(T_G^{\rm col})\\
 &=r+\mathbf1_{\{G\text{ has no three-coloring}\}} .
\end{aligned}
\]
A rational list of $r+1$ nonzero terms with binary equal first
and second factors can be supplied in deterministic polynomial time
in both cases.
\end{theorem}
\begin{proof}
Keep the equal-sum conditions among the $2m$ ordinary parts and
release the selector sum. The enlarged space for $q$ is
\[
                  U^+=U_{\rm ord}\oplus
                         \mathbb Q^{\{\sigma_1,\sigma_2\}} .
\]
The common ordinary sum and the two selector entries are now
independent. This removes one independent equation. The enlarged
matrix space $W^+$ has dimension $r+1$ and the same kernel basis
for $q$ as before.

The singleton squares for the two selectors map under $q$ to the
two selector units. Omit the selector altogether in the next step.
Choose the ordinary all-dummy transversal and all its single
replacements by a genuine color. Each is a clique, since at most
one genuine color occurs in the entire transversal. Their indicators
form a basis of $U_{\rm ord}$. By \eqref{geo:q} the corresponding
squares have these images multiplied by $2-2m$, which is nonzero
for $m\ge2$. Together with the kernel and singleton squares these
are $1+e+(6m+1)+2=r+1$ rank-one matrices forming a basis of $W^+$.

Expand the original slices in this basis and take the rows of the
coefficient matrix as third factors. The kernel terms actually occur
among the original slices. Both selector coordinates occur in the
projection of $U$, and $U\to U_{\rm ord}$ is surjective, since any
common sum can be assigned to the selectors. Thus each of the other
basis functionals is nonzero somewhere on $W$. All third factors are
nonzero. Rational elimination is polynomial in bit complexity here because
a square nonsingular row minor of the binary basis matrix gives
Cramer determinants of size at most $r+1$, with bit length
$O(r\log(r+1))$. This proves the upper bound and list assertion.
The lower bounds and the positive case were proved above.
\end{proof}

\begin{example}
For $G=K_4$ the counts are $a=34$, $e=468$, $u=26$ and $r=495$.
The degree-five quotient has dimension $469$. Its deficit from $r$
is $26$, yet precisely one extra summand suffices. Removing an
edge of $K_4$ permits a coloring and adds six compatibility edges.
The new threshold is $501$, attained exactly. Thus even in this pair
of small examples an absolute rank comparison across inputs would
order the answers incorrectly. The threshold is part of the instance.
\end{example}

There are two useful consequences. First, even given a rational list
just one term longer than the flattening bound, deciding whether it
can be shortened is NP-hard. Deciding optimality of the supplied list
is coNP-hard. No general complexity class membership is asserted.
Algorithms relying on an identifiability condition, such as
\cite{T26}, have extra hypotheses absent here.

Second, group corresponding modes in a tensor power of exponent $j$.
The third flattening has rank $r^j$ and multiplying the supplied list
gives an upper bound $(r+1)^j$ on ordinary rank. For a fixed
$\eta>0$, a gap of factor $1+\eta$ above the powered flattening bound
would require
\[
     j\ \ge\ \frac{\log(1+\eta)}{\log(1+1/r)}
           \ \ge\ r\log(1+\eta).
\]
Even the third dimension of the explicit powered tensor would be
$r^{\Omega(r)}$. This rules out the direct dense powering strategy,
without making a multiplicativity assumption. Such assumptions can
fail for tensor rank~\cite{T35}.

The characteristic-zero qualification matters twice. The triangular
relations can lose their leading coefficients in small characteristic,
and the relaxation itself uses the inverse of $2-2m$. The positive
characteristic hardness results of \cite{T01} use additional
constructions. No conclusion over all primes follows by reducing
this particular basis modulo a prime.

\section{A common subspace for a matrix with one extra row}
\label{geo:row}

The coloring test spends its entire length budget on the slice
dimension. To retain information when many extra terms are allowed,
we next measure the dimension of a space on which a family of
identities holds simultaneously. This is the part of the cover
reduction~\cite{T02} that can be used independently of graphs.

Let $A$ have dimension $n$. Contract a tensor of format
$n\times(m+1)\times m$ along the first factor by $y\in A^*$ and
write the result as a square top block $B(y)$ and a last row $b(y)$.
Fix $u\in A^*$ with $B(u)$ invertible. Define
\begin{equation}\label{geo:normalize}
 M(y)=B(u)^{-1}B(y),\qquad w(y)=b(y)-b(u)M(y).
\end{equation}
Then $M(u)=I_m$ and $w(u)=0$. The order of multiplication in the
first formula matters. These are operations on the rows of the
contracted tensor and are fixed once $u$ is chosen.

\subsection{From a scheme span to commuting operators}

\begin{lemma}[Common subspace, {\cite[Lemma 2.2 and Theorem 2.3]{T02}}]
\label{geo:kernel}
Over an algebraically closed field, if the tensor has border cactus
rank at most $m+k$ for $k\ge0$, there is a subspace $L\subseteq A^*$
of codimension at most $k$ such that
\begin{equation}\label{geo:skew}
             w(y)M(t)=w(t)M(y)\qquad (y,t\in L).
\end{equation}
For real tensors of real Euclidean border rank at most $m+k$ the
same conclusion holds with real $u,L$ whenever $B(u)$ is invertible.
\end{lemma}
\begin{proof}
The case $k\ge n$ allows $L=0$. Suppose first that a finite scheme
$Z$ of length $s\le m+k$ spans the tensor and that $u$ avoids the
first coordinates of the support. Choose linear forms in the other
two factors avoiding their projected support points. Dividing forms
in each factor by the chosen form gives three linear maps into
the commutative algebra $D=H^0(Z,\mathcal O_Z)$ of dimension $s$.
Write these maps as $\alpha,\beta,\xi$, with $\alpha(u)=1$.

Restriction of trilinear forms under this trivialization has kernel
the annihilator of the span. Evaluation against the tensor thus
factors through the image of restriction. Extend that functional
linearly to a functional $\ell$ on $D$. For probes $y,v,c$ the
tensor evaluates to
\[
                  \ell\big(\alpha(y)\beta(v)\xi(c)\big).
\]
No nondegeneracy of the trace form has been assumed. This point is
essential for algebras with nilpotents. For a related treatment of
multiplication tensors and larger lifts see~\cite{T12}.

In a basis of $D$ let $D(y)$ denote multiplication by $\alpha(y)$.
The matrix $Q$ has columns given by $\xi$ on the third dual basis.
Take as rows the functionals $x\mapsto\ell(\beta(v)x)$ on the second
dual basis and apply the operations in \eqref{geo:normalize}, obtaining
$m$ rows $P$ and one further row $p$. Thus
\[
 M(y)=P D(y)Q,\qquad w(y)=pD(y)Q,\qquad PQ=I_m,\quad pQ=0 .
\]
Here $D(u)=I_s$. Put $K_0=I_s-QP$. The complementary subspaces
$\operatorname{im}Q$ and $\ker P$ show that $K_0$ is a projection
of rank $s-m$. The linear map $y\mapsto pD(y)K_0$ takes values in
its row space, of dimension at most $k$. Choose an $(n-k)$-plane
$L$ in its kernel. On $L$ we have $pD(y)=w(y)P$. Therefore
\[
                 w(y)M(t)=pD(y)D(t)Q \qquad(y\in L).
\]
If $t$ also lies in $L$, commutativity of multiplication gives
\eqref{geo:skew}.

To pass to the closure, work on the open set of pairs consisting
of a tensor and a probe $u$ for which $\det B(u)\ne0$. There the
entries in \eqref{geo:normalize} are regular functions of the pair
for fixed $y$. The incidence with an $(n-k)$-plane satisfying
\eqref{geo:skew} is closed in the product with the Grassmannian.
On each basis chart it suffices to test the equation on all pairs
of basis columns. Projection off the Grassmannian is closed by
projectivity. For a fixed witnessed tensor the acceptable probes
avoiding its support are dense in the nonempty minor chart. Thus
the assertion holds there for every probe. Next fix $u$ and take
the closure of witnessed tensors within its open minor chart.
This gives the border cactus statement.

For real lists one can use the same factorization with $D$ a
product of copies of $\mathbb R$. Perturb the probe to avoid the
finitely many first factors and take a limit of planes in the compact
real Grassmannian. For a sequence of real lists converging to the
given tensor, invertibility holds eventually. Take another convergent
subsequence of planes. The normalized equations are continuous on
the chart, which proves the real assertion.
\end{proof}

This proof retains the subspace while discarding the multiplication
matrices before taking the limit. Neither the matrices nor the
summands need have bounded entries. Commutation checks on slices and
extensions have a long history~\cite{T08,T09,T20,T33}. In the
application below every normalized top block is diagonal. The
commutator of any pair of such blocks vanishes even on the hardest
negative instances. The last row is what records incompatibility.

\subsection{The formula for a diagonal top}

Take vectors $g_i,h_i\in A$ with $g_i\ne0$ for $1\le i\le m$.
Write $f_1,\ldots,f_m,z$ for a basis of the second space. In the
third space use a basis $c_1,\ldots,c_m,d_1,\ldots,d_q$. Allow
$q=0$. Put
\begin{equation}\label{geo:pairs}
 T=\sum_{i=1}^m (g_i\otimes f_i+h_i\otimes z)\otimes c_i
       +\sum_{j=1}^q v_j\otimes z\otimes d_j,\qquad
 V=\operatorname{span}\{v_1,\ldots,v_q\}.
\end{equation}
The $f_i$ will be called private rows, since each occurs in just one
column. The remaining row $z$ is common to all the columns.

For a quotient map $\pi:A\twoheadrightarrow D$ killing $V$, call
the quotient \emph{affine feasible} if
$\pi h_i\in K\pi g_i$ for every $i$, over the field $K$ in use.
Call it \emph{projectively feasible} if
$\pi g_i\wedge\pi h_i=0$ for every $i$. Only the kernel matters.
Write $a_K$ and $p_K$ for the largest feasible quotient dimensions
in the two cases, respectively. When $g_i,h_i$ are independent the
projective condition says that $\ker\pi$ meets their two-plane in
a nonzero vector. The affine condition asks for an intersection
with the line $h_i+Kg_i$. They can differ only when $\pi g_i=0$,
where affine feasibility still requires $\pi h_i=0$.

\begin{theorem}[Diagonal top, {\cite[Theorem 4.1]{T02}}]
\label{thm:diagonal}
For \eqref{geo:pairs} over any field $K$, with $\dim A=n$,
\[
 \begin{aligned}
 R_K(T)&=m+n-a_K,\\
 \underline{\mathrm{cR}}_{\overline K}(T)
       =\underline R_{\overline K}(T)&=m+n-p_{\overline K}.
 \end{aligned}
\]
For $K=\mathbb R$ the real Euclidean border rank is $m+n-p_{\mathbb R}$.
The ordinary rank proof also recovers a feasible quotient from a
supplied list by linear algebra over its field of definition.
\end{theorem}
\begin{proof}
We give the private-row elimination argument for ordinary rank,
a specialization of rank-one matrix minimization
\cite[Theorem 2]{T04}. Take an affine feasible quotient of maximal
dimension and write $W=\ker\pi$. Choose $\lambda_i$ such that
$h_i+\lambda_i g_i\in W$. Subtract the $m$ simple terms
\[
                 g_i\otimes(f_i-\lambda_i z)\otimes c_i .
\]
The residual tensor has only the $z$ row. Its matrix there has
columns $h_i+\lambda_i g_i$ and $v_j$ in $W$, so costs at most
$\dim W=n-a_K$ terms.

Conversely, in a list of $s$ simple terms, the second factors
project to a spanning list modulo $Kz$. Otherwise a functional
annihilating $z$ and all the second factors would give a nontrivial
relation among the matrices $g_i\otimes c_i$. These are independent.
Choose $m$ second factors whose projections form a basis. There is
a functional killing those factors and taking value one on $z$.
Denote its values on the $f_i$ by $\lambda_i$. Contracting with it
gives a matrix of rank at most $s-m$ with exactly the residual
columns displayed above. Quotient by its column span. The result is
affine feasible of dimension at least $n-(s-m)$. This proves equality.

For the geometric lower bound extend to $\overline K$ and choose
$u$ nonzero on every $g_i$. There are only finitely many forbidden
hyperplanes over an infinite field. The first $m$ columns of the
contraction at $u$ have invertible top block, hence every spanning
length, including a limiting one, is at least $m$ by matrix rank.
If $\underline{\mathrm{cR}}(T)=m+k$, Lemma~\ref{geo:kernel} gives
the simultaneous identities for these columns. We explain why the
\emph{same} $L$ can also be required to annihilate every $v_j$.

In the proof of that lemma keep the additional columns, with
normalized top $N(y)$ and bottom row $b'(y)$. In the finite
algebra calculation they have the form $P D(y)Q'$ and $pD(y)Q'$.
The identity $pD(y)=w(y)P$ on $L$ gives
\[
                         b'(y)=w(y)N(u)\quad(y\in L).
\]
This is a further closed incidence condition tested on the same
basis columns of $L$. Include it before projecting away the
Grassmannian and taking either of the closures. For \eqref{geo:pairs}
we have $N=0$ and $b'(y)=(y(v_j))_j$, proving the requirement.
For $k\ge n$ one may take $L=0$.

In column $i$ the difference in \eqref{geo:skew} equals
\begin{equation}\label{geo:det}
               \frac{y(h_i)t(g_i)-t(h_i)y(g_i)}{u(g_i)} .
\end{equation}
Let $W=L^\perp\subset A$ be the annihilator. It contains $V$.
The quotient $A/W$ identifies with $L^*$ and \eqref{geo:det} gives
projective feasibility. Thus $n-p_{\overline K}\le\dim W\le k$.
The real case follows by the real part of the lemma, with the
additional closed condition just proved.

For the upper bound choose a projectively feasible quotient of
maximal dimension over the field in question. Use a private term
and an affine correction in $W=\ker\pi$ whenever possible. Otherwise
$g_i\in W$ and $h_i\notin W$. Introduce the same variable $t$ for
all these columns and use
\[
 \begin{aligned}
 &(g_i+t h_i)\otimes(f_i+t^{-1}z)-t^{-1}g_i\otimes z\\
 &\hspace{3em}=g_i\otimes f_i+h_i\otimes z+t h_i\otimes f_i .
 \end{aligned}
\]
The correction belongs to $W\otimes Kz$ after extension of scalars
to the rational function field. After restoring the third factors
all corrections and additional columns together cost at most
$\dim W$ terms, by using one third factor per vector of a fixed basis
of $W$. The resulting tensor is $T+tE$ for a constant tensor $E$.
Its value at zero belongs to the required closure, and for real
data taking real $t\to0$ proves the real assertion.
\end{proof}

\begin{example}[An intersection only at infinity]
Let $A$ have basis $e_1,e_2,e_3$ and take two pairs with
$g_1=g_2=e_1$, $h_1=e_2$, $h_2=e_3$, without additional columns.
The line $Ke_1$ solves the projective problem and the zero space
does not. But $e_2+\lambda e_1$ and $e_3+\mu e_1$ are independent
for every $\lambda,\mu$. The border rank is three and the ordinary
rank is four. The term with a pole in the proof illustrates the
failure of attainment familiar from low-rank approximation
\cite{T15}. A feasibility argument that silently turns proportionality
into vanishing of the minors would lose the extra term.
\end{example}

\begin{corollary}\label{geo:power}
Let $s=m+n-p_K$. For the power of \eqref{geo:pairs} with corresponding
modes grouped, over the same field $K$,
\[
             R_K(T^{\otimes j})\le \binom{j+2}{2}s^j .
\]
\end{corollary}
\begin{proof}
Choose the quotient over $K$. In the displayed degeneration, multiply
each private term by $t$ in the factor carrying its possible pole,
and multiply the grouped corrections by $t$ in the third factor.
This gives $s$ polynomial simple terms summing to $tT+t^2 E$, with
zero terms allowed. Raise to the grouped power and extract the
coefficient of $t^j$. For each of the $s^j$ products that coefficient
is a sum of at most $\binom{j+2}{2}$ simple terms, one for each weak
composition of $j$ among the three vector factors.
\end{proof}

Coefficient extraction avoids any need for many field elements.
The distinction between $p_K$ and $p_{\overline K}$ remains. A
quotient over the algebraic closure alone would not give this
argument over $K$. For more on polynomial degenerations and recovery
of ordinary bounds see~\cite{T23,T35}.

\section{A cover cost that survives degeneration}
\label{geo:cover}

\subsection{The graph formula and its witnesses}

Let $G$ now denote a finite simple graph on $n$ vertices with $m\ge1$
edges. Give edge $i$ an arbitrary orientation $(a_i,b_i)$. In
\eqref{geo:pairs} take $q=0$ and
\[
                   g_i=e_{a_i}+e_{b_i},\qquad h_i=e_{b_i}.
\]
Write $T_G$ for this tensor, $\alpha(G)$ for the independence number
and $\tau(G)=n-\alpha(G)$ for the minimum vertex cover size. A cover
is a set of vertices containing at least one endpoint of each edge.
The $i$th third-mode slice has exactly three ones.

\begin{proposition}[{\cite[Theorem 3.1]{T02}}]\label{geo:coverformula}
For every field $K$, the ordinary rank over $K$ and all four ranks
over its algebraic closure are
\[
                              m+\tau(G).
\]
\end{proposition}
\begin{proof}
In a projectively feasible quotient the images of adjacent
coordinate vectors are dependent. Indeed the wedge condition for
$g_i,h_i$ reduces to that for $e_{a_i},e_{b_i}$. Extract a basis
from the images of the coordinate vectors. Its vertices are
independent, proving $p_{\overline K}\le\alpha(G)$.

Conversely take $W$ to be the span of the coordinate vectors in a
minimum cover. If $b_i$ belongs to the cover then $h_i\in W$.
Otherwise $a_i$ belongs to it and $h_i-g_i=-e_{a_i}\in W$.
This gives the affine quotient of dimension $\alpha(G)$ already
over $K$. Apply Theorem~\ref{thm:diagonal} and the rank comparisons.
\end{proof}

The correction in each column uses only coefficients $0,1,-1$.
The shared row collects them at the price of one term per cover
vertex. The complementary lower bound chooses a coordinate basis
of a quotient, which need not itself be a coordinate quotient.
This distinction allows the bound to hold for arbitrary limiting
decompositions.

\begin{example}[Three vertices]
Orient the triangle cyclically as $(1,2),(2,3),(3,1)$ and take
the cover $\{1,2\}$. The private matrices in the three slices are
\[
 (e_1+e_2)\otimes f_1,\quad
 (e_2+e_3)\otimes(f_2+z),\quad
 (e_3+e_1)\otimes f_3 .
\]
Append the two terms $e_2\otimes z\otimes(c_1-c_2)$ and
$e_1\otimes z\otimes c_3$. This gives five terms. Projective
feasibility makes every pair of vertex images dependent, so the
quotient has dimension at most one and five is optimal. The largest
flattening rank is four. The private rows are independent, and the
common row cannot be their linear combination since already in
the first slice $e_2$ is independent of $e_1+e_2$.
\end{example}

\begin{remark}
In characteristic zero the all-ones probe gives $B(u)=2I_m$. In
characteristic two this probe gives zero. The proof uses a generic
probe over the algebraic closure for the lower bound and the signed
cover decomposition for the upper bound over the original field.
In particular a failure to find a probe over a small field would
not refute the formula there.
\end{remark}

\subsection{Why the additional edge cost matters}
\label{geo:constant}

The rank formula transfers a unit difference in the cover number
to a unit difference in rank. Multiplicative comparisons also have
to pay for the $m$ private terms. To see the effect, suppose the two
cover promises on graphs of maximum degree $D$ are
$\tau\le K$ and $\tau>(1+\delta)K$. For $0<m\le DK$ take
$r=m+K$. Then the negative rank exceeds
\[
                       r+\delta K\ge
                         \left(1+\frac{\delta}{D+1}\right)r .
\]
If $m>DK$ a cover of size $K$ is impossible. Edgeless graphs
are immediately positive. For the degree-four ratio $53/52$
from the partial decision problems of Chleb\'ik and Chleb\'ikov\'a
\cite[Theorem 17 and Corollary 18]{T03}, this gives $261/260$.
The two trivial branches can output the triangle with threshold
four and a single edge with threshold two, respectively. Passing to
the floor of a positive completeness threshold preserves the yes
inequality by integrality and can only strengthen the no inequality.

One can retain a larger fraction of the original gap by following
the actual counts in the graph reduction. We spell out which facts
are imported and which belong to the tensor calculation.

\begin{lemma}[Regular input, after {\cite[Lemma 10.2]{T02}}]
\label{geo:regular}
For any fixed rational $0<\eta<1/4$ it is NP-hard to distinguish
\[
 \tau(G)<(257/10+\eta)Q
       \quad\text{from}\quad
 \tau(G)>(131/5-\eta)Q
\]
on simple four-regular graphs with $n=(247/5)Q$, where $Q$ is a
positive integer divisible by $40$.
\end{lemma}
\begin{proof}
We use the author-version numbering of \cite{T03}. Its Theorem 2
and the cyclic copying immediately following it give a gap for
three-variable parity equations. For sufficiently large fixed $k$
each variable occurs $k$ times in each position. The maximum
satisfied fraction $s$ is promised to be greater than $1-\eta$
or less than $1/2+\eta$. Cyclic copying preserves the satisfied
fraction of every assignment. With $v$ variables there are
$q=vk$ equations in the balanced system.

For the degree-four construction of \cite[Section 3.2 and
Theorems 16--17]{T03}, the fixed consistency graph $H$ has
$|V(H)|=2M(H)$, with $x=M(H)/k\le217/10$. The calculation is
on page 19. The count on page 23, in the case denoted
Max-$4(5)$-IS there, gives a graph $G_0$ of order $n_0$ with
\[
 n_0=(2x+6)q,\qquad \alpha(G_0)=(x+1+s)q .
\]
Here the variable graphs contribute $2xq$ vertices and each
equation supplies six additional vertices. Regularity uses the
specific degree-four construction, as stated after Corollary 18
and checked for the degree-four graphs in Section 5 of \cite{T03}.
A maximum-degree bound by itself would be insufficient.
The consistency graph is a fixed finite object once the gap
parameters are fixed.

Take $40$ disjoint copies of $G_0$ and put $Q=40q$. Append
\[
             b=\frac{(247/5)Q-40n_0}{8}
                =\frac{(217/10-x)Q}{4}
\]
disjoint copies of $K_{4,4}$. The first expression proves
integrality, the second nonnegativity. Each such graph contributes
eight vertices and has cover number four, by a perfect matching and
one side of the bipartition. Since cover costs add across components,
\[
           \tau(G)=(x+5-s)Q+4b=(267/10-s)Q.
\]
This gives the two promised inequalities and the required order.
\end{proof}

\begin{theorem}[Fixed-factor gap, {\cite[Theorem 10.3]{T02}}]
\label{geo:hard}
For each fixed rational $1<\gamma<250/249$, it is NP-hard by
deterministic polynomial-time many-one reductions to distinguish
$R_{\mathbb C}(T)\le r$ from
$\underline{\mathrm{cR}}_{\mathbb C}(T)>\gamma r$ on binary tensors
of format $n\times(2n+1)\times2n$ with three ones per third-mode
slice. The threshold is computable from $n$, and all four ranks
agree on the constructed inputs.
\end{theorem}
\begin{proof}
Choose rational $\eta>0$ small enough that
$\gamma(249/2+\eta)<125-\eta$. For the regular graph of
Lemma~\ref{geo:regular}, $m=2n=(494/5)Q$. Adding this to the
cover thresholds gives costs below $(249/2+\eta)Q$ and above
$(125-\eta)Q$, respectively. Set
\[
                 r=\left\lfloor(249/2+\eta)Q\right\rfloor,
                     \qquad Q=5n/247 .
\]
Proposition~\ref{geo:coverformula} gives the asserted gap.
Orienting the graph deterministically and writing the dense tensor
costs $O(n^3)$ operations. All disjoint unions in the argument are
performed on graphs before forming the tensor.
\end{proof}

For example $\gamma=251/250$ permits $\eta=1/2048$, since
\[
 125-\eta-\tfrac{251}{250}(249/2+\eta)
   =\tfrac1{500}-\tfrac{501}{250\cdot2048}>\tfrac1{1000}.
\]
The limiting ratio $250/249$ itself is excluded. A numerical
algorithm returning a value between border rank and $\gamma$ times
border rank would separate the two cases. For a two-sided factor
$c$ the corresponding obstruction requires $c^2<250/249$, using
an intermediate $\gamma>c^2$. This is an error on the output value.
We treat changes to the tensor itself below.

\subsection{When the positive rank has to be known exactly}

The yes threshold of Theorem~\ref{geo:hard} need not be attained.
A different promise on the source problem fixes this. We use the
bounded-occurrence matching gap attributed to Petrank~\cite{T13}
in the exact form stated in \cite[Theorem 5]{T14}. With $N$ elements
per class and each element occurring in at most five triples,
distinguishing a perfect three-dimensional matching from maximum
size at most $(1-\epsilon)N$ is NP-hard for some $\epsilon>0$.
Decrease $\epsilon$ to at most $1/2$ if needed.

Make a graph with one vertex for each of the $q$ triples and join
two vertices whenever their triples intersect. Its independence
number is the maximum matching size $\nu$. Each triple conflicts
with at most twelve others and $q\le5N$. Hence the number $m$ of
edges is at most $6q$. When $q<N$ use the fixed negative triangle
branch. Otherwise adjoin one disjoint edge to ensure a nonempty
tensor. The rank formula now gives
\[
                m+2+q-\nu .
\]
Thus the positive rank is exactly $r=m+2+q-N\le36N$ for $N\ge1$.
The negative rank is at least $r+\epsilon N$, giving the factor
$1+\epsilon/36$ as in \cite[Theorem 10.4]{T02}. This argument
does not transfer the explicit regular ratio to exact completeness.

A further distinction is between exact completeness and completeness
at the largest flattening bound. On concise binary cubes of side $d$,
\cite[Theorems 12.1 and 12.4]{T02} gives positive rank $\beta d$
for fixed rational $1<\beta<5/3$ with a linear additive gap, or
$d+d^\sigma$ with a gap proportional to $d^\sigma$ for fixed
rational $0<\sigma<1$ along integral sizes. The latter is a
constant-factor gap on the \emph{excess} over $d$. Its stated
relative gap on the total tends to zero. Neither result supplies
a fixed-factor gap with positive rank exactly $d$.

There is also an elementary obstruction within the initial graph
family. It is instructive to locate exactly which inputs can attain
their largest flattening bound \cite[Proposition 22.1]{T02}.

\begin{proposition}\label{geo:stars}
For a nonempty simple graph with $n'$ nonisolated vertices the largest
flattening rank of $T_G$ is $f=\max(n',m+1)$. Equality $R(T_G)=f$
holds precisely when every nontrivial component is a star.
\end{proposition}
\begin{proof}
The two vertex vectors of each edge are spanned by $e_a+e_b,e_b$,
so the first mode has rank $n'$. The private and common rows have
rank $m+1$ by the same independence argument as for the triangle,
and the distinct private entries give rank $m$ in the third mode.
If $f=m+1$, equality means $\tau(G)=1$, so all edges share a vertex.

For the other case delete the isolated vertices. In each remaining
component $C$ the contribution to $m+\tau(G)-n'$ is
\[
                         |E(C)|-|V(C)|+\tau(C).
\]
For a tree this equals $\tau(C)-1$, which vanishes exactly on a
star. A component containing a cycle contributes at least one.
Conversely, for a union of nontrivial stars the displayed sum
vanishes and $n'\ge m+1$, proving the assertion.
\end{proof}

Thus on inputs supplied with this graph presentation, recognizing
equality at $f$ takes a traversal of the components. A reduction
aimed at that precise threshold would need a different ingredient.

\subsection{Direct sums in the one-row family}

The use of graph unions in the reduction avoids a possible error
about tensor sums. General direct-sum additivity can fail for
ordinary rank~\cite{T28} and border rank~\cite{T29}. The present
family has its own argument~\cite[Section 13]{T02}.

\begin{proposition}\label{geo:sum}
For a direct sum of tensors of the form \eqref{geo:pairs}, with
the same order of the modes, ordinary rank is the sum of their
ordinary ranks. Both geometric border ranks are the sum of their
respective geometric border ranks.
\end{proposition}
\begin{proof}
Identify all common row vectors $z$ by a linear map keeping the
private rows disjoint. This leaves \eqref{geo:pairs} with disjoint
variable and column blocks. Any affine feasible kernel $W$ for
this smaller tensor meets each variable block $A_j$ in an affine
feasible kernel there. Indeed every required $h_i+\lambda_i g_i$
already lies in its own block, as do the extra columns. The same
holds projectively, since restriction of the quotient to $A_j$
has kernel $W\cap A_j$. The sum of the dimensions of these
intersections is at most $\dim W$. Conversely a direct sum of
feasible kernels is feasible for the merged tensor. Theorem~\ref{thm:diagonal} now gives the respective sums for the merged
tensor.

Ordinary rank and border rank cannot increase under the indicated
linear map, by applying the map to lists and then taking closures.
For border cactus rank a support point killed by the map requires
care. For each finite spanning scheme first vary the input by
invertible changes of coordinates so that no support point is
killed. These changes form a dense open set. The projective map
is then defined on the scheme, whose scheme-theoretic image is
finite of no greater length and spans the transformed output if
nonzero. This follows by pulling back linear forms defining the
image span. Take closure first in the changes of coordinates and
then in the input tensors. Thus the merged lower bounds hold for
the original sum. Concatenation of lists gives the ordinary upper
bound, and simultaneous degeneration of the blocks gives the
border upper bound, also sufficient for border cactus rank.
\end{proof}

Appending a diagonal tensor of size $a$ to a graph tensor increases
both its rank and its maximum flattening rank by $a$. Indeed a
scalar unit is a one-row example with $m=1$, $h_1=0$, after adding
a zero row. Zero padding has a left inverse by restriction.
Multiplying instead by a diagonal tensor of size $a$ creates $a$
disjoint copies, so both costs are multiplied by $a$. The first
operation keeps any positive threshold excess unchanged and dilutes
the relative gap. The second preserves the ratio and multiplies
the excess. Neither operation moves a positive excess to zero.

\section{A fixed gap under distributed error}
\label{geo:noise}

An exact equality of ranks on the constructed tensors might still
leave a nearby tensor with much smaller rank. The max-entry norm
can conceal how much total error a dense perturbation carries. Here
we prove a bound in Frobenius norm following
\cite[Theorems 14.1 and 14.6]{T02}. It uses a second choice of graph
coloring, this time one that can always be made greedily.

Let $G$ have maximum degree at most $D\ge1$. Assign colors
$c_j\in\{1,\ldots,D+1\}$ to the vertices so adjacent colors differ.
Order each edge with the larger color at $a_i$ and the smaller at
$b_i$. Write $q=D+1$, $r_G=m+\tau(G)$ and
$\rho=\underline{\mathrm{cR}}_{\mathbb C}$.

\begin{theorem}\label{geo:noisebound}
There is a constant $K_D$ depending only on $D$ such that every
complex tensor $X$ of the same format satisfies
\[
                 r_G-\rho(X)\le K_D\|X-T_G\|_F^2 .
\]
For every integer $0\le s\le r_G$,
\[
 \sqrt{s/K_D}\ \le\
    \inf_{\rho(X)\le r_G-s}\|X-T_G\|_F
 \ \le\ \inf_{R_{\mathbb C}(X)\le r_G-s}\|X-T_G\|_F
 \ \le\ \sqrt{3s}.
\]
\end{theorem}

For a matrix or row of linear forms use the Hilbert--Schmidt norm
obtained by summing squared Frobenius norms over an orthonormal
basis of the input space, then taking the square root. For bilinear
forms use all ordered pairs of basis vectors. Contractions are
complex linear. The Hermitian inner product enters only in lengths,
orthogonal projections and the choice of bases. We prove the
theorem in four steps.

\subsection{From a small sum of determinants to an independent set}

Let $L\subset\mathbb C^n$ have dimension $d$, and let the columns
of $U$ be an orthonormal basis. For two distinct rows put
\[
 p_{ij}=\|U_i\|^2\|U_j\|^2-|\langle U_i,U_j\rangle|^2 .
\]
These numbers control the expected edge count in a sample of
coordinate bases. The identity is a special case of projection
determinantal processes~\cite{T22}.

\begin{lemma}\label{geo:dpp}
Suppose $A(y,t)$ is the row of alternating forms
\[
      A_i(y,t)=(y_{b_i}t_{a_i}-y_{a_i}t_{b_i})/\beta_i,
                     \qquad 0<|\beta_i|\le 2q .
\]
Then
\[
       d-\alpha(G)\le \sum_{ij\in E(G)}p_{ij}
                   \le 2q^2\|A|_{L\times L}\|_{\rm HS}^2 .
\]
\end{lemma}
\begin{proof}
Sample $d$ distinct row indices $S$ with probability
$|\det U_S|^2$. The sum is one by Cauchy--Binet. Dependent rows
never occur together. For an independent pair change the column
basis unitarily so the pair is supported in the first two columns.
Each minor using both rows factors, up to sign, into the determinant
of that pair and a minor in the remaining columns. Those columns
are orthonormal even with the pair of rows removed. Cauchy--Binet
again shows that the probability of including the pair is its
squared area $p_{ij}$. This also covers $d<2$, when all those
probabilities vanish.

Removing an endpoint of each induced edge leaves at least
$d-|E(G[S])|$ independent vertices. Take expectations. Finally,
summing the squared determinant on ordered pairs of basis columns
of $U$ gives $2p_{a_i b_i}$ for edge $i$. Dividing by
$|\beta_i|^2$ proves the last inequality.
\end{proof}

In the exact argument one nonsingular coordinate minor sufficed.
For distributed errors we need control of how many vertices are lost
in total. An arbitrary choice of one minor need not give that control.

\subsection{A probe adapted to the error}

Write the original contraction as $\binom{B(y)}{b(y)}$ and its
error as $\binom{E(y)}{e(y)}$. Thus $B$ is diagonal with entries
$g_i(y)=y_{a_i}+y_{b_i}$, $b_i(y)=y_{b_i}$, and
$\varepsilon^2=\|E\|_{\rm HS}^2+\|e\|_{\rm HS}^2=\|X-T_G\|_F^2$.
Here $b_i(y)$ denotes an entry of the row, while the subscript
$b_i$ in a vertex coordinate denotes the head of the edge.
Take $u_j=c_j\xi_j$ with independent uniform phases on the unit
circle. Set
\[
 B_0=B(u),\quad v=b(u)B_0^{-1},\quad
 M_0(y)=B_0^{-1}B(y),\quad w_0(y)=b(y)-vB(y).
\]
The distinct integer moduli give $1\le|g_i(u)|\le2q$ and
$\|B_0^{-1}\|_{\rm op}\le1$. Each entry of $w_0$ is
$(u_{a_i}y_{b_i}-u_{b_i}y_{a_i})/g_i(u)$, so
$\|w_0\|_{\rm op}\le q\sqrt{2D}$ as a map on probes.

The row $v$ could have length of order $\sqrt m$. To avoid losing
this factor, put $F=e-vE$ and $h=5q^3\varepsilon$. We claim there
is a choice of phases with
\begin{equation}\label{geo:three}
               \|E(u)\|_F,\quad \|F\|_{\rm HS},\quad \|F(u)\|_2
                         \ \le h .
\end{equation}
Indeed $\mathbb E\|E(u)\|_F^2\le q^2\|E\|_{\rm HS}^2$ and the
same estimate holds for $e$. By the chosen orientation,
\[
 v_i=\sum_{\ell\ge1}(-1)^{\ell-1}
       (c_{b_i}/c_{a_i})^\ell\,\xi_{b_i}^{\ell}\xi_{a_i}^{-\ell}
\]
converges absolutely. Distinct edges have disjoint characters
since the graph is simple. Orthogonality and $|v_i|\le q$ give
$\mathbb E\|vE\|_{\rm HS}^2\le q^2\|E\|_{\rm HS}^2$.

For $vE(u)$ the phases occur twice. The frequency indexed by
$(i,\ell,j)$ is $\ell(\mathbf e_{b_i}-\mathbf e_{a_i})+\mathbf e_j$
in the integer character lattice. Each frequency has at most $4D$
representations. The head is one of at most two positive positions.
There are at most $D$ incident edges, and its coefficient determines
$\ell$ up to whether $j$ is the head. This fixes $j$ as well.
Cauchy--Schwarz within each frequency and orthogonality across
frequencies now give
\[
 \begin{aligned}
 \mathbb E\|vE(u)\|_2^2
 &\le 4D\sum_{i,j} c_j^2\|E(\mathbf e_j)_{i,*}\|_2^2
                   \sum_{\ell\ge1}(c_{b_i}/c_{a_i})^{2\ell}\\
 &\le 4Dq^4\|E\|_{\rm HS}^2 .
 \end{aligned}
\]
The inner sum equals $\mathbb E|v_i|^2$. All expansions can first
be truncated and then passed to the limit by uniform convergence.
The expected sum of the three squared norms in \eqref{geo:three}
is at most $(5q^2+8Dq^4)\varepsilon^2\le h^2$, proving the claim.
The reduction never has to compute these phases.

\subsection{Repairing a singular reference block}

Fix the probe from \eqref{geo:three}. A large distributed error
can make $B_0+E(u)$ singular. We show that a tensor $\widetilde X$
with invertible reference block and normalized pair $M,w$ can be
chosen with
\begin{equation}\label{geo:repair}
 \begin{aligned}
  \rho(\widetilde X)&\le\rho(X)+104h^2,\\
  \|M-M_0\|_{\rm HS}&\le6h,\qquad \|w-w_0\|_{\rm HS}\le6h .
 \end{aligned}
\end{equation}
Adding $j$ simple terms costs at most $j$ in border cactus rank.
For an actual finite scheme, adjoin the reduced points that are
not already in its support. For the closure, translate by the fixed
sum of terms and use continuity.

Use $\lambda(y)=u^*y/\|u\|^2$. Write $E(u)=A+J$ by putting the
singular values above $1/2$ in $J$. Then
$\operatorname{rank}J\le4h^2$, $\|A\|_{\rm op}\le1/2$ and
$\|A\|_F\le h$. Subtract $\lambda(y)J$ in the top block, at a cost
of at most $4h^2$ simple terms. The new error
$\widetilde E=E-\lambda J$ has HS norm at most $\varepsilon$.
Indeed $E-\lambda E(u)$ is orthogonal to the input direction $u$,
and $A,J$ are Frobenius orthogonal. The new inverse has norm at
most two by the bound on $B_0^{-1}$. Thus
\[
 M-M_0=(B_0+A)^{-1}(\widetilde E-A M_0).
\]
Each diagonal form of $M_0$ has norm at most $\sqrt2$, so
$\|AM_0\|_{\rm HS}\le\sqrt2\|A\|_F$. This proves the top estimate.

If $h\ge1/10$, subtract the single term
$\lambda(y)(b(u)+e(u)-v(B_0+A))$ from the last row. Its cost is
at most $100h^2$. Now the bottom reference row equals $v(B_0+A)$.
After normalization the new row is
$w_0+F-\lambda F(u)$ because the terms involving $vJ$ cancel.
Projection orthogonal to the probe bounds the error by $h$.
For $h<1/10$, $J=0$ and no further term is spent. In this case
$w-w_0=F-F(u)M$, and the diagonal estimate gives
\[
  \|F(u)M\|_{\rm HS}\le \|F(u)\|_2(\sqrt2+6h).
\]
This proves \eqref{geo:repair}, including for arbitrarily small
positive $h$ when a cost of even one term would be too much.

\subsection{Charging the lost dimensions}

\begin{proof}[Conclusion of the proof of Theorem~\ref{geo:noisebound}]
Set $r'=\rho(\widetilde X)$. We have $r'\ge m$ from the reference
block. Apply Lemma~\ref{geo:kernel} to the normalized pair for
$\widetilde X$. Intersect the resulting subspace with the orthogonal
complement of the right singular directions of $w-w_0$ having
singular values above one.
At most $36h^2$ further dimensions are lost. On the remaining
space $L$,
\[
 d=\dim L\ge n-(r'-m)-36h^2,\qquad
 \|w|_L\|_{\rm op}\le q\sqrt{2D}+1=:P .
\]

Before antisymmetrizing, write the product difference as
\[
        (w-w_0)(y)M_0(t)+w(y)(M-M_0)(t).
\]
The first term has HS norm at most $6\sqrt2 h$ by the diagonal
estimate. For the second fix a basis vector $t$ of $L$ and sum over
an orthonormal basis in $y$. Each column of $(M-M_0)(t)$ contributes
at most $P^2$ times its squared norm, since the ordinary transpose of
a complex matrix has the same operator norm. Summing over $t$ gives
the HS bound $6Ph$. After antisymmetrization the perturbed expression
vanishes on $L$. Hence the original alternating row there has HS
norm at most $12(\sqrt2+P)h$. It is exactly the row in
Lemma~\ref{geo:dpp} with $\beta_i=g_i(u)$. Combining the estimates,
\[
 r_G-\rho(X)\le
 \big(140+288q^2(\sqrt2+P)^2\big)h^2 .
\]
This gives a constant $K_D$ since $h=5q^3\varepsilon$.

For the opposite distance inequality erase $s$ third-mode slices
if $s\le m$. The remaining cover cost cannot increase and the edge
cost falls by $s$, at squared Frobenius cost $3s$. If $s>m$ erase
the entire tensor at squared cost $3m$. These constructions use
ordinary lists and give the stated upper bound.
\end{proof}

\begin{corollary}\label{geo:robust}
The negative promise in Theorem~\ref{geo:hard} can require
$\rho(X)>\gamma r$ for every $X$ with
$\|X-T\|_F\le\theta\|T\|_F$, for a fixed $\theta>0$ depending
only on $\gamma$.
\end{corollary}
\begin{proof}
Use an intermediate rational $\gamma'$ strictly between $\gamma$
and $250/249$ in the construction, orienting edges by the greedy
coloring. Since $\|T_G\|_F^2=3m$ and $m\le r$, choose any positive
rational $\theta$ satisfying $3K_4\theta^2<\gamma'-\gamma$.
The possible loss from Theorem~\ref{geo:noisebound} is then below
$(\gamma'-\gamma)r$.
\end{proof}

This proof establishes the orientation sufficient for the reduction.
The extension to arbitrary orientations in \cite[Theorem 15.1]{T02}
uses a further choice of probes. Reversing an edge preserves the
rank formula but need not preserve an error calculation with a fixed
probe distribution.

\subsection{Choosing a reduction}

For a proposed transfer first write down what a witness will cost
in the output. In the coloring construction the key question is
whether a full-clique indicator supplies a missing direction in a
slice space. Releasing just one scalar equation then supplies every
missing direction at once. In the cover construction every additional
unit of quotient codimension costs one term, and any coordinate basis
of the quotient decodes an independent set. The cost is additive
under an error measured by a count of lost dimensions. This is why
the latter calculation can be combined with a graph density gap.

A useful test for a new construction is to remove its witness
conditions one at a time. Compute the price of a spanning list or
a limiting list after the removal. If a single cheap relaxation
produces the entire missing span, there may still be a sharp decision
theorem, as in Theorem~\ref{geo:plusone}. For a relative gap one also
needs to bound the fixed overhead, check whether a projective solution
escapes the affine chart, and quantify how many independent choices
a small perturbation could erase. The three checks address different
failure mechanisms.

\section{Programming the gap between a limit and a witness}\label{sec:gate}

Start with a defect of the preceding method. The vanishing of a wedge
$G\wedge H$ permits $G=0$ and $H\ne0$. Solving $H=tG$ does not.
In the graph reduction one takes great pains to show that allowing this
extra possibility cannot improve the optimal cost. Here we deliberately
make it improve the cost exactly when a system of equations has no
solution. This is a useful way to invent a second reduction from a first
one. Find the case that required a repair and give it a job.

The equivalence of ordinary rank and solving polynomial systems has
substantial precedents. Derksen treats matrix completion and rank
minimization, and Shitov treats polynomial systems over integral
domains \cite{T04,SHI}. The question here is how many additional promises
can coexist with the encoding. We give the details of a sparse variant
so that the promises can be audited separately.

\subsection{The answer to be transported}

Specify integer polynomial equations by division-free arithmetic circuits.
Over a field $K$ interpret the integer coefficients by the unit map.
Use the diagonal construction of Theorem~\ref{thm:diagonal}, writing
\[
 T=\sum_{i=1}^m (g_i\otimes f_i+h_i\otimes z)\otimes c_i
       \in K^n\otimes K^{m+1}\otimes K^m .
\]
All $g_i$ are nonzero. The $f_i,z$ and the $c_i$ are the indicated
standard bases. For a quotient $\pi$ of the first space put
$G_i=\pi g_i,\ H_i=\pi h_i$. A quotient is \emph{affine feasible}
if $H_i\in K G_i$ for each $i$ and \emph{projectively feasible}
if $\dim\langle G_i,H_i\rangle\le1$ for each $i$. Two quotients
with the same kernel are identified. If their respective maximum
dimensions are $a,p$, ordinary rank over $K$ is $m+n-a$.
For geometric border and border cactus ranks the answer is $m+n-p$,
computing $p$ over an algebraic closure.

\begin{theorem}[Four entries per slice]\label{thm:gate}
There is a polynomial-time construction of a binary tensor of this
form and an integer $r$, independent of $K$, with the following properties.
\begin{enumerate}
\item All three flattenings have full mode rank. Each slice indexed by
$c_i$ contains at most four ones.
\item The two geometric border ranks are $r$. A formal degeneration of
length $r$ is supplied over the prime field. Real Euclidean border rank
is $r$ as well.
\item Over every field $K$, including $\mathbb F_2$, ordinary rank
is $r$ if the system has a $K$-solution and $r+1$ otherwise.
A list of at most $r+1$ terms is available without a solution.
A length-$r$ list recovers a solution by linear algebra.
\item Affine feasible kernels of dimension $r-m$ correspond bijectively
to solutions. In an explicitly normalized chart the construction
also recovers the solution functor on commutative unital rings.
\end{enumerate}
\end{theorem}

Here the chart in the last clause concerns quotient maps. We make no
identification with the parameter space of all shortest decompositions.
We prove the theorem in steps. Each step deals with a different obstacle
that recurs in other reductions.

\subsection{A small language that works at zero}

A direct addition gate can cost five entries. To reduce the support,
use multiplication, equality, negation, zero, one, and the relation
$x+y=-1$. These implement the successor $s(x)=x+1$ by introducing
$t=-s(x)$ with $x+t=-1$. The Tarski--Robinson identity, discussed
for example by Kossak \cite{Kossak}, gives
\[
 (zx+1)(zy+1)-\bigl(z^2(xy+1)+1\bigr)=z(x+y-z).
\]
Each side of the equality obtained by setting the left expression to
zero can be built with multiplication and successor. Using it once
would admit any $x,y$ when $z=0$. Apply the same equality a second
time to $(x+1,y,z+1)$. The two residuals are $zD$ and $(z+1)D$
where $D=x+y-z$. Their difference is $D$. Thus the pair of tests
is equivalent to $x+y=z$ over every commutative ring, even in the
presence of zero divisors. This argument does not use cancellation by
a variable.

Give each intermediate operation its own output. Treat $z$ in the two tests as the proposed output wire and compute both tests forward. Intermediate values
are uniquely determined for every assignment to the original inputs.
Use repeated doubling and binary expansion for constants and repeated
squaring for binary exponents before this replacement. Each addition
then costs a fixed number of new operations. Sharing a circuit wire
avoids expression-tree expansion. Include a wire $e$ constrained to
one even in an empty system. We use $L$ for the normalized size,
including the input list.

\subsection{A line which survives the loss of its anchor}

Make $b$ disjoint groups of basis vectors in the first factor. Each
has its own anchor $A$ and spare $D$. We use four types of groups,
with additional vectors respectively
\[
 \varnothing,\qquad U,\qquad X,Y,W,\qquad X,Y,W,E .
\]
Letters used in different groups denote distinct basis vectors. Every
ordered pair in the construction is a separate $(g_i,h_i)$ with
fresh $f_i,c_i$. Insert $(A,V)$ for every other vector $V$ of the
group, including $D$, and $(V,D)$ for each additional vector. For
each group $i$ insert $(A_j,D_i)$ from any one other group $j$.
There will be at least two groups.

For either type containing $X,Y,W$ insert
\begin{equation}\label{eq:threepairs}
       (X+W,Y),\qquad (Y,W),\qquad (X+Y,W).
\end{equation}
When $E$ is present insert $(E,X),(E,Y),(E,W)$ as well.

\begin{lemma}\label{lem:line}
In any projectively feasible quotient over a field, each group
spans at most one dimension. At affine dimension $b$ the anchor images
form a basis and the spares vanish.
\end{lemma}
\begin{proof}
If the image of $A$ or $D$ is nonzero, every image in that group is
on its line. If both are zero and $E$ survives, its three pairs do
the same. Otherwise only $X,Y,W$ need attention in the large groups.
If $Y$ survives then $W$ and $X+W$ are on its line. If $Y$ dies
then the last pair in \eqref{eq:threepairs} makes $X,W$ dependent.
In the two smaller types at most one additional vector remains.
At dimension $b$ the $b$ lines must all contribute independently.
For an affine quotient a dead anchor would kill its entire group.
Finally a spare must lie on two independent anchor lines.
\end{proof}

Two tempting shortcuts explain this design. If only $(A,V)$ is used,
several directions may survive at a dead anchor. If all anchor pairs for the additional vectors are
also reversed, every additional vector is forced to be nonzero in a full
affine quotient. Over $\mathbb F_2$ that leaves only one possible
nonzero coefficient. The three asymmetric pairs allow zero scalars
without permitting a second line at the boundary.

\subsection{Placing the gates}

Use one group with no additional vectors and call its anchor $A_0$.
For each wire $t$ use a single-$U$ group with anchor $A_t$.
At full affine dimension normalize the anchor images to the
coordinate basis. Write $U_t=t A_t$ in this quotient, using $t$ also
for the wire value. In a fresh large group write $B$ for the anchor
and $X=xB,\ Y=yB,\ W=\omega B$ for the images.
To copy $v$ to $X$ use
\[
                    (B+A_v,X+U_v).
\]
The coefficient of proportionality is forced to be $v$ and the
other coordinate forces $x=v$. The rule works with any additional
vector in place of $X$.

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}lYl@{}}
\toprule
Test & Local copies or pins & Additional pair\\
\midrule
$u=v$ & distinct wires & $(A_u+A_v,U_u+U_v)$\\
$u=0$ & none & $(A_0,U_u)$\\
$u=1$ & none & $(A_0+A_u,A_0+U_u)$\\
$u=-v$ & $x=u,\ y=v,\ W=0$ & $(A_0,X+Y)$\\
$u=vw$ & $x=v,\ y=u,\ W=0$ & $(X+A_w,Y+U_w)$\\
$u+v=-1$ & $x=u,\ y=v,\ \omega=v,\ E=eB$ & $(A_0,X+Y+E)$\\
\bottomrule
\end{tabularx}
\end{center}
Drop reflexive equalities. Each of the last three rows has its own
large group, with $E$ in the last row only. A zero pin on $W$ is
$(A_0,W)$. The two additional copies in the last row are made by the
same copy rule, from $v$ and from the unit wire $e$.

For multiplication the two vectors have coordinates $(v,1)$ and
$(u,w)$ on the $B,A_w$ axes. Thus $u=vw$ is exactly the condition.
Even $v=w$ uses independent axes since the local group is fresh.
For negation and the last test, an output along $B$ which is a
multiple of $A_0$ must be zero. The unit test fixes the scalar to one
via its $A_0$ entry. These computations explain every test in the table.
The largest pairs have supports $2+2$ or $1+3$. A basis vector
occurring on both sides sits in different tensor positions.

We must also verify \eqref{eq:threepairs} in the forward direction.
For multiplication $y=xw$ and $\omega=0$, so $Y=w(X+W)$.
For negation $Y=-(X+W)$ and $\omega=0$. In both cases the two
remaining output vectors are zero. In the final row,
$X+W=X+Y=-B$, $W=Y$, and $E=B$, so all the required multiples
exist. The argument even gives multipliers over arbitrary rings.

\lesson{Why the extra vector $E$ matters}{Replacing $E$ by the
anchor $B$ appears to save a coordinate. In the fallback construction
below, $B$ survives and $A_0$ dies. The pair $(A_0,X+Y+B)$ would
then have zero direction and nonzero output. A copy of the unit
can be turned off, whereas a surviving anchor cannot.}

\subsection{Closing both bounds}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gate}]
Set $r=m+n-b$. The projective optimum is $b$ by
Lemma~\ref{lem:line} and the quotient keeping just the spares.
Every first vector $g_i$ dies in this quotient. Thus the diagonal
formula gives the asserted geometric lower bounds. For an explicit
degeneration keep the private $g_i\otimes f_i$ terms and put
$h_i\otimes z$ in a common correction whenever $h_i$ contains no
spare. For a spare output use
\[
 (g_i+t h_i)\otimes(f_i+t^{-1}z)-t^{-1}g_i\otimes z
 =g_i\otimes f_i+h_i\otimes z+t h_i\otimes f_i .
\]
After restoring the $c_i$ factors, all common corrections lie in
the nonspare span tensored with $z$ and the third space, costing at
most $n-b$ simple terms by collecting the first coordinates. This
identity works in characteristic two. It also gives a real limit,
and complexification gives the matching real lower bound.

At affine dimension $b$ the normalization is forced and all nonanchor
coordinates are uniquely determined by the wires. The table and the
shifted identities give exactly the original solutions. For every
input there is also an affine quotient keeping just the anchors
other than $A_0$. Every output $h_i$ then dies, including $A_0+U_u$.
This leaves dimension $b-1$ and gives an integral list with at most
$r+1$ terms by collecting the common corrections in the killed basis.
The ordinary formula proves the dichotomy. From a length-$r$ list,
pick $m$ second factors forming a basis modulo $z$ and contract by
the functional killing them and taking $z$ to one. The resulting
columns $h_i+\lambda_i g_i$ span a space of dimension at most $r-m$.
Quotienting by it gives an affine feasible quotient of dimension at
least $b$ and hence exactly $b$. Read the wires in anchor coordinates.

Each $g_i$ is nonzero, so the private rows distinguish all the
third slices. The anchor pairs expose every basis vector of the
first factor. A dependence among the second rows gives
$\lambda_i g_i+\mu h_i=0$ for each $i$. A raw anchor-spare pair
forces $\mu=0$ and then all $\lambda_i=0$. This proves conciseness.
The construction has $m,n=O(L)$, hence $O(L^3)$ dense entries.
Extraction uses field operations, with the cost of representing
the supplied field and the supplied list charged separately.

For the last clause, over a commutative unital ring $R$ use projections
$R^n\to R^b$ whose anchor columns are the standard basis. Require the
existence of a scalar multiple for each ordered pair, without retaining
the multipliers as data. The anchor pairs force each group into its
axis and the spare pairs force zero by coordinate comparison.
The preceding tests used either a coordinate equal to one, equality
of coordinates, or an explicit polynomial multiplier in the forward
direction. Thus the projections and the solutions correspond by
polynomial substitutions inverse on points over every $R$. They
commute with ring maps. This proves the functor assertion on this
chart. Passing from this chart to arbitrary lists over rings needs a separate argument.
\end{proof}

\begin{example}[One equation, three answers]
Use the equation $t^2+1=0$. Over $\mathbb R$ the ordinary rank is
$r+1$, over $\mathbb C$ it is $r$ with two target kernels, and
over $\mathbb F_2$ it is $r$ with one. Over
$\mathbb F_2[\epsilon]/(\epsilon^2)$ both $1$ and $1+\epsilon$
solve the equation. A construction introducing a partial inverse
$u^2v=u$ for every wire would eliminate the infinitesimal solution
on a wire $u=t+1=\epsilon$. The shift trick avoids this loss.
\end{example}

\begin{corollary}
Over each fixed finite field, counting affine feasible kernels of
the target dimension in these presentations is $\#\mathrm P$-complete
under parsimonious reductions.
\end{corollary}
\begin{proof}
Use a Boolean circuit with idempotent inputs, multiplication for AND
and $x+y=1$ for complementation. Require output one. A field has exactly
two idempotents, and every internal value is forced. The theorem
preserves the resulting count exactly. For the starting counting
problem, a deterministic polynomial-time verifier on fixed-length
witness bits has a polynomial-size Boolean circuit obtained by unrolling
its computation for its time bound. Its accepting inputs are precisely
the witnesses. Conversely a normalized quotient is a unique polynomial
length certificate for its kernel. Check the scalar conditions by
linear algebra using unique encodings of field elements.
\end{proof}

\subsection{Reusing the construction}

Three changes of viewpoint were indispensable. First the unknown
solution became a quotient rather than a list of summands, removing
basis multiplicity. Then one local degree of freedom was reserved to
make the boundary easy for every instance. Finally an arithmetic
identity replaced division by a variable. Try these steps independently
in a new problem. If the object being counted has automorphisms,
a normalized kernel can be much cheaper than an orbit computation.
If approximate witnesses are always available, ask what exact
compatibility condition they have lost. If a local calculation
divides by a pivot, try two charts whose denominators generate the
unit ideal. A proof for all field points can still forget nilpotents.

The counting result concerns kernels of a fixed dimension, not all
optimal kernels when the instance is negative. On a negative instance
the target count is zero even though shorter-dimensional feasible
quotients exist. Nor does the construction give a constant relative
gap. Its two ordinary ranks differ by one and its geometric rank is
known in advance. These distinctions give useful tests for any proposed
extension to a different tensor invariant.

\subsection{From field points to a polynomial retraction}

A change of scalars can turn a choice made in Gaussian elimination
into a genuine obstruction. A spanning list over a ring may contain
no basis at all. The integers $2,3$ generate $\mathbb Z$ and neither
generates it alone. We give a stronger version of the encoding which
addresses exactly this difficulty. The key is that the nonlinear
unknowns can be made independent of the choice of pivot.

Let $X$ denote the affine scheme of solutions of the given equations
over $\mathbb Z$. One can read the argument using only rings. The
coordinate ring of an affine scheme given by equations is the polynomial
ring on its variables modulo those equations. Taking points in a ring
means substituting elements of the ring satisfying the equations.
Let $\mathcal D$ be defined by the entrywise equations
\[
       \sum_{\ell=1}^{r}a_\ell\otimes b_\ell\otimes c'_\ell=T .
\]
Here all vector entries are variables. The terms are ordered, zero
terms are allowed and no rescalings are identified.

\begin{theorem}\label{thm:retract}
For the same tensor there are polynomial maps over $\mathbb Z$
\[
 X\xrightarrow{\ s\ }\mathcal D\xrightarrow{\ \rho\ } X,\qquad
 \rho s=\mathrm{id}_X .
\]
In particular over every nonzero commutative unital ring the minimum
number of pure tensors is $r$ or $r+1$ according as the system has
a solution or has none.
\end{theorem}
\begin{proof}
Write the first space as $H\oplus N$, with $H$ spanned by anchors
and $N$ of rank $k=n-b$. From a solution construct the normalized
projection $\pi$ to $H$. The table gives polynomial choices of
$\lambda_i$ with $\pi h_i=\lambda_i\pi g_i$. In particular the
multipliers in \eqref{eq:threepairs} for the last row are $-y,1,-y$,
and those for the three pairs starting with $E$ are $x,y,y$.
Take as first $m$ terms
\[
             g_i\otimes(f_i+\lambda_i z)\otimes c_i .
\]
Collect $h_i-\lambda_i g_i$ in the graph basis
$e_j-\pi e_j$ of $\ker\pi$ for $e_j$ the coordinate vectors of $N$.
The remaining $k$ terms have these first factors, second factor $z$,
and third factors given by the corresponding rows of $N$-coordinates
of the differences. This defines $s$.

\smallskip\noindent\textbf{Choosing a basis locally.}
Use the universal list in the coordinate ring $S$ of $\mathcal D$.
For each $m$-subset $I$ of its indices let $d_I$ be the determinant
of the second factors in $I$ modulo $z$, taken in list order.
The $d_I$ generate the unit ideal. Otherwise reducing at a maximal
ideal containing all of them contradicts the private rows over its
residue field.

In $S_{d_I}$, where we have inverted $d_I$, the projections to $N$ of
the $k$ complementary first factors form a basis. To check this, reduce
at any maximal ideal of this localization. Over that field, contraction
as in Theorem~\ref{thm:gate} gives a space of dimension exactly $k$
inside the span of the complementary factors. It equals their span
and has the anchors as a basis of the quotient. Thus the determinant
of the projected factors belongs to no maximal ideal, so is a unit.

There is now a projection $\pi_I$ fixing $H$ and killing those
complementary factors. Over the localization itself, contract by the
functional taking $z$ to one and killing the selected second factors.
Each resulting column $h_i+\mu_i g_i$ belongs to the complementary
span. Thus the normalized chart gives a solution $x_I$ in this ring.
We include the expanded wires in $x_I$. Residue fields have only
tested invertibility. The equations themselves hold before reduction.

\smallskip\noindent\textbf{Identifying the coordinates that cannot change.}
Call a wire copied if the copy rule places it in a fresh gate group.
On $S_{d_Id_J}$ all copied coordinates of $x_I,x_J$ agree.
Indeed, localize again at any maximal ideal. Modulo this ideal
the two bases can be joined by single exchanges. Express a desired
new element in the current basis and replace an element outside the
intersection with nonzero coefficient. Such a coefficient exists by
independence of the desired basis. Every intermediate determinant
is therefore a unit in the local ring.

For consecutive bases the complementary lists share $k-1$ factors
whose projections to $N$ are part of a basis. The difference
$\Delta=(\pi_I-\pi_J)|_N$ kills these projected vectors since the
projections agree on $H$. In this step $I,J$ refer to the consecutive
bases. Hence $\Delta=v\phi$ with $\phi$ a row of an invertible matrix.
Some entry of $\phi$ is a unit in the local ring. Thus the image is
generated by one actual column of $\Delta$. Each column lies on its
own group's anchor axis by the anchor pairs. Only one group can
change. Changing a copied value would change both its wire group
and its gate group. This proves agreement along the exchanges.
Agreement at all maximal localizations proves agreement on the
overlap, since the annihilator of a nonzero difference would lie in
a maximal ideal.

\smallskip\noindent\textbf{Patching the linear part.}
After fixing the copied values the equations in the expanded language
are affine linear. In particular $u=vw$ copies both $u$ and $v$.
On $S_{d_J}$ write $M_J$ for the homogeneous system of differences
from $x_J$ after freezing copied coordinates, including zero differences
on those coordinates. With a common exponent $h$ write
$x_I=p_I/d_I^h$ with $p_I$ over $S$. Then
\[
            M_J(p_I-d_I^h x_J)=0
                 \quad\text{in }S_{d_Id_J}.
\]
The left side is defined over $S_{d_J}$. A power of $d_I$ hence
kills it there. Choose a common positive exponent $a$ for all pairs.
Since the powers $d_I^{h+a}$ still generate the unit ideal, take
$q_I\in S$ with $\sum_I q_I d_I^{h+a}=1$. Put
\[
                        x=\sum_I q_I d_I^a p_I .
\]
On each localization $M_J(x-x_J)=0$. All the original expanded
equations therefore hold globally. Forgetting auxiliary wires gives
$\rho$. On the image of $s$, the determinant of the first $m$ columns
is one and every other determinant is zero. Since $a>0$ only the
first branch contributes, and it recovers the given graph projection.
This proves the identity even on points with nilpotent coordinates.

Finally a nonzero ring has a residue field, giving the lower bound
$r$. The integral fallback supplies $r+1$. The two maps decide
existence of a length-$r$ list over the ring in terms of existence
of a solution there.
\end{proof}

Polynomial here refers to coordinate functions. The proof may use
many minors and gives no polynomial running time for general rings.
There is also a useful warning for a second application. Over
$\mathbb Z[a,b,c,d]/(ad,bc,ac-bd)$ the matrix
$(a,b)^{\mathsf T}(c,d)$ is diagonal with both entries $ac\ne0$,
as seen in degree two. Factoring through one free coordinate alone
would not have ruled out two changing axes. A unit entry of the row
was essential. When transferring a field argument to rings, look for
the particular determinant that makes each cancellation legitimate.

\division{III}{Existence and obstruction}{A proof for every input may need a different witness at every point. Keep that dependence visible until a theorem justifies eliminating it.}

\section{The order of choices}\label{sec:exists}

Let a finite action $a$ succeed on a profile $x$ in a cone $C$
when $\ell_{aj}(x)\ge0$ for each of its finitely many tests.
For linear tests the failure of universal solvability becomes
\[
 \exists x\in C\quad \bigwedge_a\bigvee_j \ell_{aj}(x)<0 .
\]
Choose one violated test $j(a)$ per action. If there is at least
one action, simultaneous strict feasibility on that branch is
equivalent to feasibility with each chosen value at most $-1$,
by positive rescaling. With a normalized parameter, first homogenize
and require the normalization coordinate to be positive. If $C$
is an orthant the selected system $Ax\le-\mathbf1,\ x\ge0$
is impossible precisely when some $y\ge0$ satisfies
$y^\top A\ge0$ and $\sum y_i=1$, by linear separation.
An obstruction with small support can thus discard many branches.

The actions $x_1\ge x_2$ and $x_2\ge x_1$ on the nonnegative
quadrant illustrate two opposite errors. Each can fail, but no
profile defeats both. Their union covers the quadrant, but neither
action covers it alone. Copying the input for each action or forcing
a common action changes the question.

\subsection{Discover a response and learn its region}

For a fixed finite action set, begin with no responses. Find a
profile defeating all retained actions by the preceding test. If
none exists, the retained list works everywhere. Otherwise solve
that profile. If every action fails, this is a common counterexample.
If a new action works, add its entire success region. Each successful
step adds a previously absent action, so the procedure terminates
with an exact pointwise oracle. This elementary argument explains
both the appeal and the weakness of learning from failures. The
number of actions can be enormous. To accelerate it, look for a
response that encodes a whole family of actions together with a
verifiable rule for selecting one.

\subsection{From indivisible goods to matching}

In complete additive EFX (Atlas 390) there are $n$ agents with
nonnegative additive valuations $v_i$ on $m$ distinct goods.
Partition all goods into bundles $B_i$ so that
\[
       v_i(B_i)\ge v_i(B_j\setminus\{g\})
          \quad\text{for all } i,j,\ g\in B_j .
\]
Deleting a good worth zero must also be tested. Fix an unordered
partition into $n$ slots, with empty slots allowed. Join agent $i$
to slot $j$ when its value is at least the largest value of a
one-good deletion from any slot, taking the empty maximum as zero.
A perfect matching is exactly an EFX assignment of those slots.
The threshold depends on the partition and the observer, but
is independent of who receives the other slots.

If no matching exists, a set of agents has fewer neighbors than
its size. For completeness, from an unmatched left vertex in a
maximum matching follow unmatched edges to the right and matched
edges back. No unmatched right vertex is reached, by augmentation.
All neighbors of reached left vertices are reached, and the matched
partners of these right vertices omit the starting vertex. This
gives the deficient set. Conversely any such set prevents a matching.
To certify failure of every partition, choose these sets for each
partition, certify the missing edges by strict inequalities and
keep the same valuations throughout. Forgetting the last requirement
would change a theorem into a collection of unrelated examples.

\begin{example}
With four goods and three agents, prepare two singleton slots and
one pair. A singleton holder need only beat the better member of
the pair. An agent valuing the two singleton goods at $4,3$ and
the pair at $5,0$ can take neither singleton. Testing only deletions
of a positively valued good from the pair would erroneously allow
both. A single zero can change the Hall obstruction.
\end{example}

\subsection{A lower bound on advance preparation}

Call a strictly positive row superincreasing if, in descending
order, every entry exceeds the sum of all later entries. This
represents lexicographic preferences. The serial allocation used
below is related to the quota rules of Hosseini et al.\
\cite{Lex}. A menu stores unordered partitions before the profile
is seen. One partition and the assignment of its slots can then
be chosen adaptively.

\begin{proposition}\label{prop:menu}
For $n\ge2$ and $m\ge n+1$ the least universal menu size on
superincreasing profiles is $\binom m{n-1}$. The lower bound already
holds when all rows are identical permutations of a single fixed
list, with a common permutation.
\end{proposition}
\begin{proof}
For identical rows the best good must be alone. Otherwise deleting
a different good leaves more value than another holder can possibly
own. Remove the singleton and its holder, preserving EFX on the
remainder. Inductively the best $n-1$ goods must be singletons.
Their set is arbitrary and the last bundle has size at least two,
so these partitions are distinct. Conversely offer all such forms
of partitions. In any order let the first $n-1$ agents take one
favorite remaining good each. Give the residue to the last agent.
Each singleton beats everything remaining at its choice, and every
comparison toward a singleton deletes its only item.
\end{proof}

For $m=2n-2$ and $n\ge3$ this menu has at least $2^m/(m+1)$
entries by averaging the binomial coefficients. The serial rule
uses at most $mn$ pairwise comparisons. This proves an exponential
separation in representation size. It supplies no exponential lower
bound on adaptive running time.

\subsection{Replace serial dictatorship by deadlines}

Set $k=m-n\ge1$. Sort a row as $a_1\ge\cdots\ge a_m$. Its deadline
is the largest $j\in\{0,\ldots,n-1\}$ such that
\[
            a_t\ge\sum_{u=1}^k a_{t+u}\quad(1\le t\le j).
\]
Suppose distinct rows can occupy positions $1,\ldots,n-h$ within
their deadlines. Remove those agents in order with a favorite
remaining good. If the $h$ residual agents admit a complete EFX
allocation in nonempty bundles, this solves the original instance.
Indeed, the favorite at step $j$ has rank at most $j$ in a fixed
tie order. Residual bundles have at most $k+1$ goods. After deletion
their value to this agent is bounded by the sum in the deadline
test. All comparisons toward singletons are automatic.
A schedule exists precisely when at least $n-h-j+1$ deadlines are
at least $j$ for each $1\le j\le n-h$, by assigning slots backwards.

In particular $h=3$ is available by the three-agent theorem
\cite{Three}. For strictly positive values every residual EFX
allocation is nonempty, since an empty holder would envy a positive
remainder. With zeros, approach the rows by positive rows and take
a constant subsequence of allocations. All weak comparisons pass
to the limit. At $n=4,m=10$ a single row $6,1,\ldots,1$ already
permits this argument. For all unit entries and $k\ge2$ no deadline
is positive, although balanced sizes solve the problem. The test
identifies a sufficient hypothesis, not a necessary one.

\subsection{An unbounded population from a finite verification}

A different route pays for types instead of exceptional rows.
Goods of the same type are identical to every observer, but different
observers may price them differently. Fix a bound $d$ on types
and an excess $k$.

\begin{theorem}\label{thm:cutoff}
For $d,k\ge2$, to prove complete additive EFX for every population
with at most $d$ types and $n+k$ goods it suffices to prove it for
\[
          2\le n\le B(d,k)
        =\max\left\{dk,\ k\binom{k+d-2}{d-2}\right\}.
\]
\end{theorem}
\begin{proof}
Use positive rows first. Let $M_i$ be the value of a favorite.
For each available multiset $z$ with $2\le l=|z|\le k$ put
$R(z)=\{i:v_i(z)>M_i\}$. Call it eligible when
$|R(z)|\le k+2-l$. Let $D$ be the union of the $R(z)$ for eligible $z$.

An agent $i$ outside $D$ can be removed with a favorite. In a
complete EFX allocation of the remaining goods all other agents
are nonempty. If a remainder $z$ beats the removed favorite it has
at least two items and at most $k$, since its original bundle
consumes $l$ extras. At most $1+k-l$ holders have nonsingletons.
Every remaining member of $R(z)$ must have one, since a singleton
cannot beat that same remainder. Counting $i$ gives eligibility,
a contradiction. Reinsert the agent with the singleton.

When $n>dk$, more than $k$ agents designate the same favorite
type. No eligible $z$ contains it, by positivity. Among the remaining
$d-1$ coordinates keep only maximal eligible vectors. Their $R$
sets still cover $D$ by monotonicity. They form an antichain.
Raise their first coordinate to make each total $k$. Equal images
would give comparable originals, so there are at most
$\binom{k+d-2}{d-2}$ such vectors. Each contributes at most $k$
agents. If $n>B(d,k)$ an agent outside $D$ exists. Induction now
works, and the same finite-subsequence argument removes strict
positivity while preserving types.
\end{proof}

This is a logical reduction. At fixed $n$ there are finitely many
type supplies and partitions, and the common-profile test decides
each. The cutoff depends strongly on both parameters. Taking $d$
equal to the number of goods does not give a uniform proof.
For general monotone valuations the $n+4$ result in \cite{Threshold}
is a useful comparison. A negative example involving interactions
among goods would require a separate argument to apply to additive
rows.

\subsection{A second elimination using populations of cells}

Fix a finite catalogue of distinct count vectors $b_j\in\mathbb N^d$
for allowed bundles, including zero if desired. There is an exact
description in Presburger arithmetic, the decidable first-order
theory of integers with addition and order \cite{Pres}.
For each slot type $j$, competing type $l$ and good type $r$
present in $b_l$, the relevant normal is $b_j-b_l+e_r$.
Partition nonnegative valuation space by the signs of these finitely
many forms, including zero signs. Each realizable cell has a rational
representative by rational linear feasibility, using a common
rescaling of strict inequalities if present. The number of cells
can be large but is fixed by the catalogue.

Let $N_t$ count agents in cell $t$ and $s$ denote the supply vector.
For a guessed support $J$ of occupied types put $z_{tj}$ agents
of cell $t$ in bundle type $j$. Require
\[
 z_{tj}\ge0,\quad \sum_jz_{tj}=N_t,\quad
 \sum_{t,j}b_jz_{tj}=s,\quad
 \sum_tz_{tj}>0\ \Longleftrightarrow\ j\in J.
\]
Set $z_{tj}=0$ if any comparison against $l\in J$ fails on cell
$t$. These are integer linear tests. Universally quantify over $s,N$
satisfying the desired linear population rules, take a finite
disjunction over $J$ and existentially quantify $z$. Any profile
gives these counts. Conversely realize arbitrary counts by repeating
representatives, and disaggregate a successful table within each
cell in any order. This proves equivalence. Allowing an unknown
bundle vector to multiply its unknown frequency would leave the
language. The fixed catalogue is doing mathematical work.

\section{Discovering invariants before attempting induction}\label{sec:descent}

Suppose an unfinished object is summarized by $x\in\mathbb N^d$.
A relation $M(x,y)$ overapproximates progress moves. For every
proposed rule prove three things. Its guard applies to the stated
objects. It gives either a solution or a smaller problem related by
$M$. A solution of that smaller problem lifts. If the guards cover
all unfinished objects and $M$ strictly decreases a well-founded
rank, a least counterexample is impossible. None of these implications
is supplied merely by listing integer states.

\subsection{Finding every conserved linear quantity}

The conserved rational linear forms are precisely the orthogonal
complement of the span of $y-x$ for $(x,y)\in M$. Start with no
differences. Compute a basis for the orthogonal complement of
what has been collected and ask, for each basis row $u$, whether
there is a move with $u(y-x)\ne0$. Such a witness increases the
dimension of the span. There are at most $d$ successful additions.
If all queries fail, the entire basis is conserved. For Presburger
relations these queries are decidable after clearing denominators.
With samples alone the negative answers have no force.

For termination, fix a finite family of nonnegative integer linear
forms, for instance all nonempty subset sums. Choose any form
nonincreasing on all remaining moves and strictly decreasing on
some. Restrict to moves where it ties and repeat. Every selected
form is independent of earlier ones, since it decreases on a move
where all earlier forms tie. An empty residual proves lexicographic
descent. If a nonempty residual admits no such form then no
lexicographic list from this family can work there. The first member
of any successful list acting nontrivially on that residual would
qualify. This proves completeness within the declared family, even
for greedy selection.

\begin{example}
Allow $(x,y)\to(x-1,y+t)$ for arbitrary $t\ge0$ when $x>0$ and
$(x,y)\to(x,y-1)$ when $y>0$. No nonnegative linear combination
decreases strictly on both kinds. The second requires a positive
coefficient of $y$, which the arbitrary $t$ defeats. The procedure
finds $x$ and then $y$. A claim of polynomial termination would
still be false with no control on $t$.
\end{example}

\subsection{Three different ways an induction can stall}

In an EFX procedure keep an active set of $t$ nonsingleton holders,
one good per outside agent, $u$ spare goods and $h$ goods beyond
two apiece inside. Conservation gives $t+u+h=k$. At excess five
the profiles of bundle sizes $2,2,3$ with one spare and $2,2,2,2$
with one spare both satisfy it. A reduction using a three-pair
lemma cannot automatically handle the triple or the fourth pair.
For either pattern ask separately whether the state is reachable,
whether every reachable realization is covered by a move, and whether
the move preserves the lower bounds owed to outside observers.
Failure of the numerical guard answers none of these questions.
An alternative is to change the representation of the state by
recording who can absorb a spare and which augmenting paths remain.

Three complementary tests are useful.
\begin{enumerate}
\item \textbf{Exchange.} For a proposed simultaneous improvement
draw the bipartite incidence of obligations and usable resources.
A matching supplies distinct resources. A Hall-deficient set is
a small reason to seek a move that serves several obligations together.
The union of individual possibilities alone does not prove that
the changes leave each other's valuations intact.
\item \textbf{Prices.} If the admissible resource vectors form a
finite set $V$, failure of $b\in\operatorname{conv}V$ is equivalent
to a separating price $p$ with $p\cdot b>\max_{v\in V}p\cdot v$.
A positive fractional answer still needs integrality. For $V=\{0,2\}$
the target one passes every such price test and is unattainable.
\item \textbf{Parity.} In a finite collection of simplices with
$n$ vertices labeled by $1,\ldots,n$, call a facet a door when
its labels are $1,\ldots,n-1$. A fully labeled simplex has one
door, a simplex with exactly those lower labels has two, and all
others have none. Pair incidences of identical doors. An odd
number of unpaired incidences forces an odd number of fully labeled
simplices. To use this for existence one must also decode the
different labels on one simplex into a single legal solution.
\end{enumerate}
This last requirement is especially important when taking a mesh
to zero. Compactness can deliver a limiting parameter. If the
solutions are discrete, use a constant subsequence and closed tests,
or give a direct rounding theorem. A limit of unrelated local
allocations is not itself an allocation.

\section{A linear certificate for continuously many choices}\label{sec:fill}

Suppose different linear systems become available on different parts
of a polytope. We can use an orientation on its boundary and a
polynomial family of potential separating functionals. This combines
the viewpoint of span programs \cite{KW} with the use of homology to
certify coverage \cite{dSG}. We give the argument for a simple
polytope so the boundary is particularly explicit.

\begin{theorem}[Polynomial filling]\label{thm:filling}
Let $P$ be a simple convex polytope of dimension $d\ge1$ with $f$
facets, $C_1,\ldots,C_m$ closed subpolytopes, and $a_i,b\in F^r$
over a field $F$, with $b\ne0$. For every enabled set $S$ the test
\[
 \forall x\in P\quad b\in\operatorname{span}_F
              \{a_i:i\in S,\ x\in C_i\}
\]
is equivalent to membership of one vector in the span of enabled
columns over $F$. The matrix can be constructed before $S$ is known.
Each column needs at most $d+1$ enabled indices. Only intersections
of at most $d+1$ sets, including facets, are required. Bounds for
columns and rows respectively are
\[
       \binom{m+f}{d+1}\binom{r+d}{d+1},\qquad
       \binom{m+f}{d}\binom{r+d}{d+1}.
\]
\end{theorem}

\subsection{Build a matrix from the failure witness}

Choose coordinates with $b=e_1$, form the formal row
$\lambda=(1,Y_2,\ldots,Y_r)$ and put $L_i=\lambda a_i$.
Regard the facets as additional always enabled sets of label one.
Form the nerve $N$, a simplicial complex with a simplex for each
nonempty common intersection. Use distinct indices for repeated sets.
The facet subcomplex $D$ is the boundary of the polar polytope,
translating an interior point to zero first. Simplicity ensures it is
simplicial. Take its oriented fundamental cycle $z$, the difference of
the endpoints for $d=1$.

For a $d$-simplex $\sigma$ let $J_\sigma$ be its nonfacet indices.
Include the columns
\[
       \partial[\sigma]\prod_{i\in J_\sigma}L_i\,Y^\alpha,
       \qquad |\alpha|\le d+1-|J_\sigma|.
\]
Enable them when $J_\sigma\subseteq S$. Expand in oriented
$(d-1)$-simplices and monomials of total degree at most $d+1$.
The target is $z$ at degree zero and zero elsewhere. The monomial
count in $r-1$ variables gives both bounds. These are formal
polynomials even when $F$ is finite.

\subsection{Why no false filling can pass}

Suppose the pointwise assertion fails. Its success set is closed,
being a finite union of intersections over spanning subfamilies.
Some failure point $p$ is in the relative interior of $P$. Choose a
functional $\lambda_0$ equal to one on $b$ and zero on all available
vectors there. Evaluate a putative filling at this functional.
Only facets and regions missing $p$ can occur in a surviving simplex.

Map the barycentric subdivision of their nerve to $P\setminus\{p\}$.
Send each simplex barycenter to a point of its common intersection
and extend affinely on nested flags. Every such image lies in all
sets of the smallest simplex by convexity. For facet-only simplices
choose the barycenter of the corresponding face. On the subdivided
$D$ this gives a homeomorphism to $\partial P$, by reversal of
the face orders. A filling would therefore bound the fundamental
class inside the punctured polytope. Radial retraction to the
boundary rules this out, using reduced homology for $d=1$.

\subsection{Why a successful family always fills}

Cut $P$ by all defining hyperplanes of the regions and barycentrically
subdivide the resulting complex. For each cell $\tau$ not contained
in the boundary, solve at a relative interior point. Every region
used there contains the closed cell. Choose coefficients with
$\sum_i q_{\tau i}a_i=b$ on those enabled sets and form the formal
zero-chain
\[
                 u_\tau=\sum_i q_{\tau i}L_i[i].
\]
Its coefficient sum is identically one. For a boundary cell choose
the vertex of any containing facet, also of mass one. On a flag
$\tau_0\subsetneq\cdots\subsetneq\tau_j$ take the alternating
multilinear expansion of $[u_{\tau_0},\ldots,u_{\tau_j}]$, giving
zero to repetitions. All sets chosen in a term contain $\tau_0$.
The operation commutes with boundary because deleting a factor
sums its coefficients to one. This is the exterior-algebra boundary
given by contraction with the all-ones functional. In top degree
each term contains precisely the required product of labels.

The oriented sum of the top simplices now has boundary in $D$.
We check its degree. On the boundary the chosen vertices give a
simplicial map. Compose with the face-barycenter map to $\partial P$
above. On each flag the composite and the identity both land in
the union of facets containing $\tau_0$. This union contracts by
segments to any point of $\tau_0$. Upon passing to a subflag the
union can only shrink. A homotopy can therefore be built in order
of increasing dimension, extending on each flag times an interval
inside this contractible union. The degree is one for compatible
orientations. As $D$ has no $d$-simplices, equality of the top
homology classes gives equality of cycles. This gives the required
filling and completes the proof of Theorem~\ref{thm:filling}.
\hfill$\square$

\subsection{A direct check on an interval}

On $[0,1]$ take two closed intervals $I,J$ covering it with overlap,
$I$ meeting the left endpoint and $J$ the right. Provide two copies
of each interval with labels $a=(0,1)$ and $a'=(1,-1)$, and take
$b=(1,0)$. Each pair has formal masses $Y,1-Y$. Call the two
resulting chains $u_I,u_J$, and let $l,r$ be the endpoint vertices.
The sum
\[
          [l,u_I]+[u_I,u_J]+[u_J,r]
\]
has boundary $[r]-[l]$. The middle term uses products of two labels,
including $Y(1-Y)$. As a function on $\mathbb F_2$ this product
vanishes, yet it is a nonzero formal polynomial. This is why
coefficient expansion is safer than sampling. If the intervals
leave a gap the middle edge is unavailable, and the failure-point
argument certifies that no substitute filling exists.

\subsection{Keeping shared parameters at the interface}

For a linear relation with internal choices, a boundary value is
feasible precisely when the local equations have a common extension.
To combine two parts, intersect on the common boundary and project
only then. For example the two relations $s=x$ and $s=1-x$
over $\mathbb R$ separately admit every $x$. Together they admit
only $x=1/2$. Replacing the shared $s$ by two copies before elimination
would invent a continuum of solutions.

In the span setting a separating functional is particularly useful
because it already has a fixed normalization on the target. If a
failure requires the same functional on several parts, carry its
restriction to each boundary subspace. Compatible linear forms on
$U$ and $V$ glue on $U+V$ exactly when they agree on $U\cap V$.
Indeed define $f(u+v)=f_U(u)+f_V(v)$. A change of representation
adds a vector in the intersection to one summand and subtracts it
from the other. On three or more parts, pairwise checks alone can
fail. On the three distinct lines spanned by $e_1,e_2,e_1+e_2$,
prescribe values $0,0,1$ on these generators. Every pair agrees on
zero and no global linear form works. Glue the first two before
testing the third.

\lesson{Cost test}{The subdivision in the proof establishes
existence. Verification needs only the indicated intersections
and a coefficient identity. The size bounds are polynomial for
fixed $d$. They give no small matrix when the parameter dimension
itself grows freely.}

\division{IV}{Signs and exact search}{A determinant can be evaluated quickly even when its zero coefficients conceal many solutions. We examine what an algorithm would need to recover them.}

\section{Exact matching on a single permutation}\label{sec:permutation}

Atlas problem 203 asks for a deterministic polynomial-time algorithm
for bipartite Exact Matching. In a simple bipartite graph \(G\) with
\(n\) vertices on each side, every edge has a red indicator
\(\rho(e)\in\{0,1\}\). The requested object is a perfect matching
with exactly \(k\) red edges. Let \(p_k(G)\) count such matchings.
Minimizing and maximizing the red count need not settle feasibility
at an intermediate value. On a four-cycle with two opposite edges
red, the attainable counts are zero and two.

For perspective, Goel's preprint \cite[Theorem A]{MatchGoel}
derives a deterministic \(2^{v^{o(1)}}\) time bound with witness
recovery on general \(v\)-vertex graphs using stated permanent
circuit lower bounds. This is a subexponential guarantee. We use
neither the circuit bounds nor that algorithm below. The aim here
is to describe reductions with explicit costs, including a polynomial
algorithm with a promise on signed moments in
Section~\ref{sec:moment}. No unrestricted polynomial bound follows.

\subsection{A normal form preserving every target}

\begin{proposition}
\label{sys:singleperm}
For \(n\ge1\), one can construct in deterministic polynomial time
a simple cubic bipartite graph \(H\) with side size \(N=O(n^4)\)
whose blue edges form a Hamiltonian cycle and whose red edges form
a perfect matching. For an explicit integer \(d\) the construction
gives bijections witnessing
\[
 p_k(G)=p_{N-2(nd+k)}(H)\qquad(0\le k\le n).
\]
All displayed target indices on the right are positive.
\end{proposition}

\begin{proof}
A loopless digraph with no repeated arcs defines a bipartite graph
with one row and one column per vertex. Add a red edge from each
row to its own column, and a blue edge from row \(x\) to column \(y\)
for every arc \(x\to y\). A perfect matching is a permutation.
Its nontrivial cycles give a packing of vertex-disjoint directed
cycles. Every packing extends uniquely by red diagonal edges.
Thus we can encode a red count by prescribing how many vertices
the cycles cover.

\paragraph{Encoding lengths.}
Label each input side independently by \(0,\ldots,n-1\). Set
\[
 h=\lceil\log_2 n\rceil,\qquad b=\max\{6,n\},
 \qquad d=b+2h+1.
\]
For each index make two disjoint complete binary trees of depth \(h\).
Direct the incoming tree toward its root and the outgoing tree away
from its root. Connect these roots in that order by a directed path
of length \(b\). Label the leaves of each tree starting at zero.
For every input edge \(ij\), connect leaf \(j\) of the outgoing tree
of \(i\) to leaf \(i\) of the incoming tree of \(j\) by a directed
path of length \(1+\rho(ij)\). All path interiors are private.
Finally subdivide every arc once. Call this digraph \(D_0\).

Any directed cycle using a tree must traverse its associated central
path. There can therefore be at most one traversal at each used
index in a packing. The selected connecting paths give a permutation
of the used indices. Conversely each such permutation using allowed
input edges specifies unique tree routes and hence a unique packing.
A fixed point of the index permutation uses a genuine directed cycle
through the two trees. If \(s\) indices are used and \(q\) selected
input edges are red, the total number of covered vertices is
\[
 2(sb+2sh+s+q)=2(sd+q).
\]
For \(s<n\) one has \(sd+q\le(n-1)(d+1)<nd\). Thus the sizes
\(2(nd+k)\) force \(s=n\) and encode the input target exactly.

\paragraph{Completing the degrees.}
All indegrees and outdegrees are at most two. In the bipartite blue
graph arising from \(D_0\), every edge has an endpoint of degree one,
since a subdivision vertex has indegree and outdegree one. Thus the
components are paths, including isolated vertices. Let \(w\) be the
number of missing outgoing incidences to reach outdegree two
everywhere. The number of missing incoming incidences is also \(w\).
For \(n\ge2\) the subdivisions of the central paths alone give
\(w\ge12\). For \(n=1\) there are at least thirteen vertices and
each has outdegree at most one.

Pair the missing row and column incidences so that joining these
pairs would make one cycle through all paths. To see how, count an
isolated vertex as a path with two free ends at that vertex. Paths
with two row ends and paths with two column ends occur equally often.
List them alternately, starting with a row-ended path. Append all
mixed paths oriented from row to column. The cyclic list pairs each
last end to a first end of opposite type, also when one portion of
the list is empty. Denote the pairs, row first, by
\((x_i,y_i)\), \(0\le i<w\). We do not add these direct edges.

Set \(T=2n(d+1)\) and \(L=2T+3\). Add vertices \((a,i)\) for
\(0\le a<L\), with the second coordinate modulo \(w\). Use arcs
\begin{align*}
 (a,i)&\longrightarrow(a+1,i),\ (a+1,i+1)
                 &&(0\le a<L-1),\\
 x_i&\longrightarrow(0,i),&
 (L-1,i)&\longrightarrow(0,i),\ y_i .
\end{align*}
Call the arcs that advance both coordinates shifts. Every indegree
and outdegree is now two. In the bipartite blue graph each proposed
join has become a three-edge path through the column of \((0,i)\)
and the row of \((L-1,i)\). This gives one cycle. Each transition
between successive layers gives another cycle, since alternating its
two types of edges advances the lane by one modulo \(w\).

\paragraph{Joining the cycles without shorter packings.}
Swapping the heads of arcs corresponding to edges of different blue
cycles joins those cycles. Removing one edge from each leaves two
paths and the crossed connections close one cycle. For
\(a=0,\ldots,L-3\), in that order, set \(i=4(a\bmod3)\).
Swap the heads of the shifts starting at \((a,i)\) and
\((a+1,i+2)\). They become
\[
 (a,i)\to(a+2,i+3),\qquad (a+1,i+2)\to(a+1,i+1).
\]
The sets of first and second starting lanes are disjoint, so no
shift is reused. Each swap joins the transitions already joined
through \(a\) to the next one. Finally swap the heads of
\(x_{w-1}\to(0,w-1)\) and the shift from \((0,1)\). This joins the
original cycle to the combined transition cycle.

All new horizontal arcs change lanes, including the last one from
\((0,1)\) to \((0,w-1)\). There is at most one horizontal arc per
layer. Each two-layer jump differs from the unchanged one-layer
arc at its tail. The final altered base exit goes to \((1,2)\),
distinct from every other base exit. These facts exclude loops and
repeated arcs. No arc internal to the base was modified.

A directed cycle visiting a new vertex must pass through the last
layer. Indeed, motion elsewhere in the layers increases the first
coordinate except for the horizontal arcs, which alone contain no
cycle. After a return or an entry from the base, one starts at
layer zero or one. Reaching the last layer takes at least
\(\lceil(L-2)/2\rceil>T\) arcs. Hence no packing of a requested size
uses a new vertex. The resulting bipartite graph has the asserted
degrees and colors, and \(N>T\). The base has \(O(n^2)\) vertices,
since \(2^h\le 2n\), and both \(w\) and \(L\) are \(O(n^2)\).
The inverse map reads the connecting paths used in the base.
\end{proof}

\subsection{The resulting selection problem}

Read the blue cycle as \(u_0,v_0,\ldots,u_{N-1},v_{N-1}\), with
\(u_i\) a row. The red matching is a single permutation
\(u_i v_{\pi(i)}\). For a positive target \(r\), select \(r\) indices
\(S\). Exactly one blue completion exists if and only if every
cyclic half-open interval \([i,j)\) between successive elements of
\(S\) contains exactly one element of \(\pi(S)\). A singleton uses
a full lap. Indeed deleting the selected endpoints leaves paths
with unique matchings exactly when every path has even order,
equivalently when the deleted endpoints alternate sides. At zero
the blue cycle itself has two matchings, explaining the positivity
condition in Proposition~\ref{sys:singleperm}.

For a practical test, cut the cycle and scan its endpoints. Keep
a state in \(\{0,1\}\). At \(u_i\) add the choice bit of chord \(i\),
and at \(v_j\) subtract the bit of chord \(\pi^{-1}(j)\). Reject
steps leaving the state set. Try both initial states and require the
final state to equal the initial state. For \(r>0\) any legal choice
has a unique periodic state sequence, since a selected positive step
must start at zero.

At a chord's first endpoint branch on its bit and add that bit to a
counter. Forget the bit after the second endpoint. If at most \(w_*\)
chords have exactly one endpoint scanned at any time, merging equal
records and summing multiplicities costs
\[
 O\big(N(r+1)(w_*+1)2^{w_*}\big)
\]
arithmetic operations using arrays and precomputed sets of open
chords. The counts have \(O(N)\) bits. This gives polynomial time at
logarithmic width. The normal form makes no such width guarantee.

\section{Gluing attainable costs and correcting signs}
\label{sys:match-gluing}

A determinant can compute exact counts with very little memory when
all perfect matchings have the same corrected sign. More generally
one can ask how much information about a subproblem the rest of a
proof needs. We give two answers. The first discards multiplicities
while keeping every feasible cost. The second keeps signed values and
computes the exact dimension needed for a linear interface.

\subsection{Replacement by positive polynomials}

A cell has finitely many ports. A joint assignment \(s\) of symbols
to its ports permits a finite set \(S(s)\) of nonnegative integer
costs. Joined ports must carry equal symbols. Choose any polynomials
\(Q_{v,s}\) with nonnegative integer coefficients whose supports are
the allowed sets for cell \(v\). Then the attainable global costs are
precisely the support of
\[
 Z(z)=\sum_{\text{consistent settings }s}\prod_v Q_{v,s|_v}(z).
\]
A product adds independent costs, and the sum takes a union because
there is no cancellation. The argument holds for every fixed assignment
to any remaining open ports, so the replacement is valid inside a
larger construction. The support of each polynomial must be exact.
Filling a gap between a minimum and a maximum would introduce false
witnesses.

Consider a balanced bipartite matching cell with four terminals
\(1,2,3,4\) alternating sides in that order on an abstract disc.
A setting is the subset of terminals matched by edges outside the
disc. Balance permits only
\(\varnothing,12,23,34,14,*\), where \(*\) denotes all four.
Suppose the exterior has a plane drawing respecting the terminal
orders on disjoint discs. Interiors can be nonplanar. Assume the
representatives are supplied, \(Q_*\ne0\), and
\begin{equation}
\label{sys:fourports}
 Q_\varnothing Q_* =Q_{12}Q_{34}+Q_{14}Q_{23}.
\end{equation}
This is the form of Kuo's graphical condensation identity
\cite[Theorem 2.1]{MatchKuo}. Here we require it of the chosen
representatives. For instance, if each support is
\(a_j+\{0,d,\ldots,b_jd\}\) with common positive step \(d\),
and the three opposite-pair sums of supports agree, take
\[
 Q_j=2^{\mathbf 1_{\{j=\varnothing\}}}z^{a_j}(1+z^d)^{b_j}.
\]
The combined offsets and combined exponents agree across the three
pairs. The factor two accounts for the two summands on the right.

Replace the cell by its boundary four-cycle. Give edge \(ij\) weight
\(Q_{\{1,2,3,4\}\setminus\{i,j\}}/Q_*\), and multiply the final
answer by \(Q_*\) once for this cell. When all terminals are matched
outside, the remaining matching is empty. When exactly two are
matched outside, the other two determine one edge. With none matched
outside, the two opposite-edge products give \(Q_\varnothing\) after
multiplication by the factor, by \eqref{sys:fourports}. Thus the
weighted plane graph computes the desired support.

For clarity, the determinant step uses the planar signing principle
of Kasteleyn, discussed in \cite{MatchKuperberg}. Work component by
component and reject unbalanced components. Around a bounded face
of length \(2\ell\) prescribe the product of edge signs to be
\((-1)^{\ell-1}\), counting repeated occurrences. Choose a dual
spanning tree rooted at the exterior face, fix the other signs, and
solve for each parent edge from leaves upward. For a simple cycle of
length \(2h\) containing \(I\) interior vertices, multiplying the face
equations inside gives \((-1)^{h-1+I}\). Indeed, with \(e\) edges
strictly off the boundary in the enclosed disc and \(f\) inside faces,
the exponent is \(h+e-f\), and Euler gives \(I-e+f=1\).
On an alternating cycle of two perfect matchings the interior vertices
pair among themselves, so \(I\) is even. The sign product exactly
cancels the change \((-1)^{h-1}\) of permutation sign. The symmetric
difference is a union of such cycles. Parallel edges, if present,
can be combined by adding their weights.

Evaluate at positive integers \(1,\ldots,N+1\), with \(N\) the original
side size. Denominators are positive. Take the absolute determinant
at each point and restore the cell factors. Interpolation gives the
polynomial because every realized cost is at most \(N\) for red
counts. With expanded representatives of polynomial bit length this
has polynomial bit cost. A common denominator divides the product of
the evaluated cell denominators, and the determinant expansion bounds
the bit sizes of all minors. Producing the representatives is a
separate requirement.

To recover a witness, try deleting each exterior edge and retain a
deletion whenever the target coefficient remains positive. A surviving
edge was necessary at the time of its test and remains necessary.
The final exterior therefore fixes the terminal settings. Use prefix
sums of the local cost sets, storing predecessors, to distribute the
residual cost among \(p\) cells in \(O(p(k+1)^2)\) Boolean operations.
One still needs a local witness for each selected cost. Artificial
multiplicities carry no such information.

\begin{example}
Fill a disc with a complete bipartite graph of side size \(h\ge3\).
Choose \(u\) nonterminal rows and \(v\) nonterminal columns with
\(u+v\le h-2\). Color their rectangle red and also color all edges
from any designated subset of the two terminal rows red. Every other
edge is blue. If \(t_S\) designated terminal rows survive deletion
of \(S\), the local costs are
\[
 t_S+\{0,1,\ldots,\min(u,v)\}.
\]
Indeed, on each remaining side of size \(h'\ge h-2\), send exactly
\(j\) chosen rows to distinct chosen columns. At least \(h'-v\ge u\)
other columns are available for the remaining chosen rows, and the
rest of the matching is unrestricted. Each opposite pair of settings
counts every designated row once across the pair. Thus the polynomial
test applies. The sets and witnesses are explicit even for arbitrarily
large nonplanar interiors.
\end{example}

\subsection{When the signed enumerator is already available}

A different strategy corrects a sign by character twists. We give the
binary case with an explicit cost bound. Let \(U\) be a finite vector
space over \(\mathbb F_2\), and let \(q:U\to\mathbb F_2\) be quadratic,
with \(q(0)=0\). Its polar form is
\[
 b(x,y)=q(x+y)+q(x)+q(y).
\]
Let \(R=\{u:b(u,U)=0\}\) and \(\ell=\dim U-\dim R\).
A signed enumerator groups contributions by labels \(x\in U\).
Suppose it gives \(F(\lambda)=\sum_x f(x)(-1)^{\lambda(x)}\) for
requested linear functionals \(\lambda\). To correct by
\(\theta(x)=(-1)^{q(x)}\), expand \(\theta\) in the same characters.
For the unnormalized transform one has
\begin{align*}
 \widehat\theta(\lambda)^2
 &=\sum_{u\in U}(-1)^{q(u)+\lambda(u)}
                     \sum_{x\in U}(-1)^{b(u,x)}\\
 &= |U|\,|R|\,\mathbf 1_{\{\lambda|_R=q|_R\}} .
\end{align*}
The first line pairs \(x\) with \(x+u\). In the second, \(q|_R\)
is linear. Exactly \(2^\ell\) twists survive. The answer is
\(|U|^{-1}\sum_\lambda\widehat\theta(\lambda)F(\lambda)\).
The signs of the surviving transforms can be computed by choosing a
linear complement to \(R\), evaluating there with one extension of
\(q|_R\) absorbed, and performing a binary Fourier transform on that
complement. Each coset contributes a factor \(|R|\). This costs
\(O((\ell+1)2^\ell)\) additions and subtractions beyond polynomial
linear algebra and evaluation of the input quadratic.

For a concrete application let \(x_e\) indicate membership of edge
\(e\) in a bipartite matching. The inversion parity of the resulting
permutation equals
\[
 q(x)=\sum_{\substack{e=(i,j),\ e'=(i',j')\\i<i',\ j>j'}}
             x_e x_{e'}\pmod2 .
\]
A determinant with entries \(z^{\rho(e)}\) enumerates these matchings
with sign \((-1)^{q(x)}\). A character multiplies each entry by a
known edge sign. The correction thus gives the unsigned count
polynomial from \(2^\ell\) determinants. One may first restrict to
any known affine space \(a+U\) containing the feasible vectors, for
example the vertex parity equations. Translate \(q\) to
\(q(a+x)+q(a)\) and keep the constant sign separately. Extend each
functional on \(U\) linearly to the edge space, accounting for its
known value at \(a\) during the translation. The relevant polar rank
is now computed on \(U\). Nothing ensures that it is logarithmic.

\subsection{A smaller price when the factors can be queried separately}

Suppose the labels split among factors indexed by \(I\), with
\(G=\bigoplus_{i\in I}G_i\) a direct sum of binary spaces. The target
is
\[
 \sum_{x\in L}(-1)^{q(x)}\prod_i f_i(x_i),\qquad L\le G,
\]
where \(q\) need only be defined on \(L\). A fixed affine offset can
be absorbed into the factors as above. For a cut \(S,T=I\setminus S\)
write \(G_S=\bigoplus_{i\in S}G_i\), and put
\[
 P_S=\pi_S L,\qquad K_S=L\cap G_S,\qquad
 R_S=\{u\in K_S:b(u,K_T)=0\}.
\]
The matrix with row \(x\in G_S\), column \(y\in G_T\), and entry
\(\theta(x+y)\) on \(L\) and zero elsewhere has rank over
\(\mathbb C\)
\begin{equation}
\label{sys:interfacerank}
 D_S=[P_S:R_S]
   =\frac{|L|}{|K_S||K_T|}\,
      2^{\operatorname{rank}_{\mathbb F_2}(b|_{K_S\times K_T})}.
\end{equation}
This combines the compatibility count familiar from tree realizations
of codes \cite{MatchKashyap} with a rank calculation across a cut
as in tensor representations \cite{MatchTree}.

Indeed, nonzero rows are indexed by \(P_S\). Their supports are cosets
of \(K_T\), equal precisely when row indices differ by an element
of \(K_S\). For rows of common support with difference \(u\), translating
the column by \(v\in K_T\) multiplies their ratio by
\((-1)^{b(u,v)}\). The ratio is constant for \(u\in R_S\).
Otherwise the rows are orthogonal by character cancellation.
Distinct supports are disjoint. These observations prove the first
equality. The second follows by taking the size of the image of
\(K_S\to K_T^*\) and using \(|P_S|=|L|/|K_T|\).
This is an exact lower bound for linear factorizations of this kernel
across that cut for arbitrary inputs.

Here is a way to attain the state count on a supplied binary tree
of factors. Choose a representative \(u_c\) of each class
\(c\in P_S/R_S\) and a completion \(z_c\in G_T\) with
\(u_c+z_c\in L\). Store
\[
 m_S(c)=\sum_{x\in u_c+R_S}
   \frac{\theta(x+z_c)}{\theta(u_c+z_c)}\prod_{i\in S}f_i(x_i).
\]
The ratio is independent of the completion by proportionality.
At a join \(S=C\sqcup E\) we have \(R_C+R_E\subseteq R_S\).
Enumerate \(P_S/(R_C+R_E)\). Its classes correspond exactly to
completable pairs of child classes \(b,d\). For their parent class
\(c\) add
\[
 m_C(b)m_E(d)\frac{\theta(u_b+u_d+z_c)}{\theta(u_c+z_c)} .
\]
Replacing either child representative by any member of its class
preserves feasibility. Doing the replacements successively gives the
two stored ratios, proving the formula. There are at most \(D_CD_E\)
products. The root has one class and returns the answer with zero
representative.

At a leaf \(i\), let \(T_i=G_i\cap\{u\in L:b(u,L)=0\}\).
The restriction \(q|_{T_i}\) is linear. Extend it to \(\lambda_i\)
on \(G_i\). Inverting the twists at \(\lambda_i+\psi\), for \(\psi\)
running over the dual of \(G_i/T_i\), gives the sums of
\(f_i(y)(-1)^{\lambda_i(y)}\) on each coset of \(T_i\).
Since \(T_i\subseteq R_{\{i\}}\), multiply each such sum inside
\(P_{\{i\}}\) by the stored phase ratio evaluated at a representative
\(v\) and by \((-1)^{\lambda_i(v)}\). This gives its contribution to
the leaf message. Thus \([G_i:T_i]\) requests suffice. A small cut
rank alone would give no bound on the cost of these requests.

More explicitly, put \(Q_i=[G_i:T_i]\) and
\(J_S=[P_S:R_C+R_E]\) for an internal node with children \(C,E\).
Given bases and a table for the quadratic form, binary elimination
finds quotient representatives and completions with polynomial
overhead per entry. The inverse transforms at the leaves and the
products at the joins cost
\[
 O\left(\sum_i Q_i\log(2Q_i)+\sum_{S\ {\rm internal}}J_S\right)
\]
arithmetic operations, apart from that overhead and the cost of
the requests. The transform bound follows by adding and subtracting
paired values once along each binary coordinate. When the entries
are polynomials, their degrees and coefficient sizes must also be
charged. The bound assumes a supplied tree and gives no guarantee
that a good tree exists.

\paragraph{When are the requests necessary?}
Suppose that the only access to each arbitrary complex-valued
\(f_i\) is a request for one character sum at a time. The count above
is then necessary in the worst case, even with adaptive deterministic
queries. To see this, take the Fourier transform on the entire
product of the kernel equal to \(\theta\) on \(L\) and zero elsewhere.
The previous squared-transform calculation on \(L\) says that the
active characters are exactly the functionals on \(G\) restricting to
\(q\) on the radical of \(b\) in \(L\). Their projection to a leaf
is exactly the set of extensions of \(q|_{T_i}\). Indeed, functionals
on the leaf and the radical that agree on their intersection define
one functional on the sum, which extends to \(G\).

In Fourier coordinates the desired contraction is a multilinear
polynomial in the local answers. Each active leaf answer has a
nonzero coefficient polynomial in the other leaves, since at least
one joint character using it has nonzero coefficient. The product
of these finitely many coefficient polynomials is nonzero somewhere.
At that input, changing any unqueried active answer alone would
preserve the transcript and change the result. Such a change is
possible by Fourier inversion for unrestricted functions. Relations
among answers of a combinatorial oracle could invalidate this lower
bound, so it is specific to the stated access model.

For example, on \(2h\) bits with no constraints let
\(q=\sum_{i=1}^{2h-1}x_i x_{i+1}\). The polar form has zero radical.
The end equations force the even coordinates to vanish starting at
the left and the odd ones starting at the right. A single arbitrary
factor therefore has every character active. With separate one-bit
factors, every proper nonempty prefix cut has polar cross rank one,
so left-to-right contraction uses two states and at most four
products per join. Access to the separate factors is what enables
this saving.

\section{A witness from signed moments}\label{sec:moment}

A decision procedure can sometimes pay less than the price of
correcting every sign. A nonzero signed sum already implies that
some matching exists. The obstacle is the converse. Before describing
a promise that suffices, it helps to see cancellation survive a
plausible attempt to assign different polynomials to different
matchings.

\subsection{A polynomial that vanishes on a nonempty family}

Du's version 3 \cite[Definitions 2.1--2.2]{MatchDuThree} uses the
matrix with entry \(z^{\rho(i,j)}(\lambda+i)^j\) on an edge and
zero elsewhere, with indices starting at zero. Version 4 was withdrawn
on 7 December 2026 for a flaw in the reasoning \cite{MatchDuFour}.
We use only the definition. The calculation below checks directly
what can go wrong with nonvanishing.

Use four disjoint blocks on successive triples of rows and columns,
with initial indices \(a=0,3,6,9\) and parameters \(d=1,1,2,2\)
respectively. Within each block label the positions locally by
\(0,1,2\). The middle row can use column 1 in red or column 2
in blue. Each outer row can use all columns, in blue except that
column 2 is red for \(d=2\). There are two completions for each
middle choice, and the unsigned polynomial of one block is
\(2(1+z^d)\).

Set \(u=\lambda+a+1\) and extract \((\lambda+i)^a\) from each
global row \(i\) in the block. Expansion along the middle row leaves
\[
 z^d u\big((u+1)^2-(u-1)^2\big)
   -u^2\big((u+1)-(u-1)\big)=-2u^2(1-2z^d).
\]
Consequently there are \(2^4(1+2)=48\) matchings with two red
edges, whereas the coefficient of \(z^2\) in the determinant is
identically zero in \(\lambda\), since
\[
 [z^2](1-2z)^2(1-2z^2)^2=4-4=0.
\]
The test to apply to a proposed weighting is linear independence
against the actual signs, or a weaker guarantee of noncancellation.
A distinction between the polynomials of two individual matchings
would settle only the two-term case.

\subsection{A promise on changes of sign}

Fix \(k\) and write \(\mathcal F\) for the perfect matchings at that
target. Order the \(m\) edges from zero and give edge \(e\) of index
\(i(e)\) the weight \(w(e)=2^{i(e)}\). Put
\[
 x(M)=\sum_{e\in M}w(e),\qquad
 \epsilon(M)=\operatorname{sgn}(\pi_M)\prod_{e\in M}s(e),
\]
where \(\pi_M\) is the matching permutation and the edge signs
\(s(e)\in\{1,-1\}\) are supplied. Read the signs of the matchings
in increasing order of their distinct integer codes \(x(M)\).
Let \(v\) be the number of changes between consecutive signs,
zero for the empty sequence.

\begin{proposition}
\label{sys:moment}
Given the ordering, signs and an integer \(D\ge0\), a deterministic
algorithm of bit cost polynomial in \(n,m,D\) finds a matching
whenever \(\mathcal F\ne\varnothing\) and \(v\le D\). Every matching it
returns is valid without the promise. Failure certifies emptiness
under the promise.
\end{proposition}

\begin{proof}
For ordered distinct real numbers \(x_1<\cdots<x_t\), \(t>0\),
and nonzero real coefficients \(c_i\), let \(v\) count changes of
sign of the \(c_i\). In each gap with a sign change place one simple
root. The product of the resulting \(v\) linear factors, with an
appropriate overall sign, gives a polynomial \(P\) satisfying
\(c_iP(x_i)>0\) for every \(i\). If all moments through order \(v\)
vanished, linearity would give \(\sum_i c_iP(x_i)=0\), a contradiction.
The proof needs neither the gaps nor the roots as input to an algorithm.

To compute the moments work modulo \(t^{D+1}\) over \(\mathbb Q[z]\).
Define
\[
 E_D(w,t)=\sum_{j=0}^D\frac{w^jt^j}{j!},\qquad
 A_{uv}=s(e)z^{\rho(e)}E_D(w(e),t)\quad(e=uv)
\]
with zero entries for nonedges. The binomial theorem gives
\(E_D(a,t)E_D(b,t)=E_D(a+b,t)\) in this ring. Hence
\begin{equation}
\label{sys:momidentity}
 j!\,[z^k t^j]\det A=\sum_{M\in\mathcal F}\epsilon(M)x(M)^j
 \qquad(0\le j\le D).
\end{equation}
The constant monomial is one. The sign-change argument gives
detection. In particular the algorithm stores \(m\)-bit codes
without constructing a polynomial of degree \(2^m\).

For an explicit bit bound handle an empty graph and targets outside
\([0,n]\) directly. Use the displayed polynomial entries without
truncating intermediate products, multiply the whole matrix by
\(D!\), and evaluate its determinant on the integer grid
\(\{0,\ldots,n\}\times\{0,\ldots,nD\}\).
These ranges suffice by the two degree bounds. Each entry has
\[
 O\big(1+\log(n+2)+D(m+\log(D+1)+\log(nD+2))\big)
\]
bits, including the factorial. Every minor is a sum of at most
\(n!\) products of at most \(n\) entries. Exact elimination with
pivoting and ratios of minors therefore uses polynomial bit cost.
In each variable, Lagrange denominators on a grid \(0,\ldots,b\)
divide \(b!\), and the numerator polynomials are products of at most
\(b\) factors with coefficients bounded by \(b+1\). Interpolate and
divide by \((D!)^n\). All terms through degree \(D\) in \(t\)
agree with the truncated calculation. When \(D=0\) the second grid
has a single point.

Finally fix one order \(j\) at which \eqref{sys:momidentity} is
nonzero. Partition the current family by the edge chosen in the next
row. The signed moment sums of the classes add to the previous
nonzero sum, so at least one is nonzero. Test a class by zeroing
the other entries of that row while maintaining all earlier row
restrictions. Retain a nonzero class and continue. Use the original
weights, row and column labels, signs and order \(j\) throughout.
After all rows are fixed the surviving family contains one matching.
Checking its incidences and red count is immediate. At most \(m\)
additional determinant tests are needed. The search did not need
a fresh promise on any subinstance.
\end{proof}

The parameter \(D\) is numeric. The bound may be exponential in
the bit length of \(D\) when this parameter is given in binary.
A polynomial list of orderings and signings can be tried at the
corresponding multiplicative cost. One successful member suffices.
More generally an additive coding with collisions first combines
coefficients at equal nodes. The argument then applies to the
remaining nonzero masses. If they all disappear, it is silent.

\subsection{Combining a partial sign correction with the moment test}

Suppose a known quadratic \(q_0\) in the edge bits has polar rank
\(\ell\) on a supplied affine space containing all matchings.
It may agree with the inversion parity on only some matchings.
For the fixed target define
\[
 \delta(M)=\epsilon(M)(-1)^{q_0(\mathbf 1_M)},
\]
where \(\mathbf 1_M\) is the incidence vector. If the sequence of
\(\delta(M)\) has at most \(D\) transitions in code order, then
a witness can be recovered deterministically in time
\(2^\ell\operatorname{poly}(n,m,D)\) for a nonempty family.

Indeed, expand the correction on the translated affine space in
the \(2^\ell\) characters calculated earlier. For each character
perform the moment calculation with its edge signs. The corrected
moment at any order is the corresponding linear combination of
the resulting signed moments. The separation argument guarantees
some nonzero corrected moment through order \(D\). At least one
character in that combination must therefore have a nonzero
individual moment at the same order. The row restriction algorithm
can use that character alone from then on. In particular there is
no need to compute the Fourier coefficients themselves if the only
objective is to find a matching. Enumerating the active characters
and trying each one suffices.

This separates the cost of an explicitly described part of the
sign pattern from the complexity of the remainder in a chosen order.
For example, a correction with at most \(s\) residual negative
matchings gives at most \(2s\) transitions, by charging each change
to the adjacent negative term. If the two signs occur with unequal
frequencies, even the corrected zeroth moment is nonzero.
The useful case for positive orders is a balanced family with a
small number of long runs. No efficient procedure for finding an
appropriate correction or ordering in all instances is assumed.

\subsection{How to test whether the promise is useful}

Take all-blue disjoint cycles, all edge signs positive and target zero.
Each cycle has two local matchings. A switch on a cycle of length
\(2a\) has permutation sign \((-1)^{a-1}\). With one four-cycle
and \(h\) six-cycles, place the four-cycle edges last in the coding
order. The highest differing bit between its two choices dominates
every lower bit. The codes form two blocks, each of size \(2^h\),
with constant opposite signs. Order zero vanishes and order one
succeeds. Placing the four-cycle edges first makes each six-cycle
configuration give a consecutive pair of opposite signs. The
number of changes can then be large, even though the first moment
still detects the family.

With \(h\) four-cycles the exponential generating function of the
moments is, up to an overall sign,
\[
 \prod_{i=1}^h\big(\exp(a_i t)-\exp(b_i t)\big),
\]
where \(a_i,b_i\) are the different code sums on cycle \(i\).
Each factor has a simple zero at the origin, so the first nonzero
moment has order exactly \(h\) for every ordering with those signs.
This gives a failure for any fixed truncation depth. Changing the
edge signs can remove this particular obstruction.

With independent indeterminates $w(e)$, each matching $M$ contributes
a unique monomial $\prod_{e\in M}w(e)$ of coefficient $\epsilon(M)n!$
to moment $n$. Can a short explicit list of numerical substitutions
preserve nonvanishing? Compare deterministic isolation for ordinary
bipartite perfect matching \cite{MatchIsolation}. Distinct codes
ensure eventual separation. A polynomial moment bound for a
deterministic polynomial list would suffice for unrestricted bipartite
Exact Matching by Proposition~\ref{sys:moment}.

\division{V}{Arithmetic and geometry}{One argument extracts independent digits from a group tiling. Another turns a single length bound into a family of simultaneous budget constraints. Each relies on a different way of preserving information across scales.}

\section{When a partition can change direction}\label{sec:tiles}

A global product identity can force a local dichotomy. A second
argument is usually needed to stop the two alternatives from
coexisting in different places. Integer tiling (Atlas 404) supplies an especially
sharp illustration. It also shows why the date of a problem list is
a poor proxy for the date of a solution.

For a finite nonempty $A\subset\mathbb Z$, translated to have minimum
zero, put $A(X)=\sum_{a\in A} X^a$. Condition (T2) says that if
$\Phi_{s_i}\mid A(X)$ for positive powers $s_i$ of distinct primes,
then $\Phi_{\prod_i s_i}\mid A(X)$. Here $\Phi_d$ is the $d$th
cyclotomic polynomial. The necessity for translational tiles appears
in two September 2026 preprints, Li et al.\ \cite[Theorem 1.1]{LiTile}
and Prajapati \cite[Theorem 1]{Praja}. The reduction of a prime digit
and the convolution argument below have direct precedents in those
works. We present a simultaneous form, with relabeling, to expose
what one might transport to another problem. No first-solution claim
for the integer question is intended.

\subsection{Turn a Fourier zero into a private choice}

Write a unique sum in a finite abelian group as
\[
 A_1\oplus\cdots\oplus A_h=G=P\times H,\qquad
 P=\prod_{p} C_{p^{a_p}},\quad (|P|,|H|)=1 .
\]
Here $C_q=\mathbb Z/q\mathbb Z$. Represent a cyclic coordinate by
its least nonnegative integer. A factor owns level $(p,k)$, for
$1\le k\le a_p$, if its sum at the character
$\exp(2\pi\mathrm i x_p/p^k)$ is zero. This is independent of the
choice of primitive character of the same level by cyclotomic
irreducibility. Each level has at least one owner by Fourier
transformation of the tiling identity. A factor owning $t$ levels
for $p$ has size divisible by $p^t$, since the product of the
corresponding distinct monic cyclotomic polynomials divides its
coordinate counting polynomial and each evaluates to $p$ at one.
The total valuation of $\prod_i|A_i|$ is exactly $a_p$. Consequently
ownership is unique.

\begin{theorem}[Simultaneous digit recording]\label{thm:digits}
At each level record the digit of its owner. One may first permute
the digit labels separately for each factor and level, depending on
the original lower digits of that prime coordinate in the same factor.
The recorded labels together with the total $H$-coordinate give a
bijection of the tuples onto the product of the digit alphabets and $H$.
\end{theorem}

The main difficulty is the carry. Simply declaring digits independent
because each individual digit is balanced would make the theorem false
for general random variables.

\begin{lemma}\label{lem:stripe}
Suppose $A\oplus B=C_{p^a}\times K$, where $p\nmid |K|$,
and $B$ owns the lowest level. The first digit of the $A$-summand
depends only on the $K$-coordinate of the total.
\end{lemma}
\begin{proof}
Split $A$ into slices $A_i$ by sending $(i+pu,y)$ to $(u,y)$,
and likewise form $B_j$. On $C_{p^{a-1}}\times K$ let
$F_{ij}=1_{A_i}*1_{B_j}$. Each coefficient is zero or one, by
uniqueness with those two digits fixed.

\emph{Erase the upper coordinate.} Take any nontrivial character of
$C_{p^{a-1}}$ with value $\alpha$ on one, and any character $\eta$
of $K$. Choose $\xi^p=\alpha$. If $\alpha$ has order $p^s$, $s\ge1$,
then $\xi$ has order $p^{s+1}$. The cyclotomic degree formula and
coprimality give
$[\mathbb Q(\xi,\eta):\mathbb Q(\alpha,\eta)]=p$, adjoining all
character values. At the lifted character one of the sums
\[
 \sum_i \xi^i\widehat{1_{A_i}}(\alpha,\eta),\qquad
 \sum_j \xi^j\widehat{1_{B_j}}(\alpha,\eta)
\]
vanishes. The powers $1,\xi,\ldots,\xi^{p-1}$ are independent over
the smaller field. All coefficients on that side therefore vanish,
and all $F_{ij}$ have zero Fourier coefficient there. Inversion shows
that $F_{ij}(u,y)=f_{ij}(y)$, also immediate if $a=1$.
At a fixed $y$ exactly one occupied pair has each residue $i+j$.
Indeed the carry only shifts $u$, which has disappeared.

\emph{Obtain a local dichotomy.} Multiplying just the cyclic
coordinate of $A$ by a unit preserves tiling. At each character,
choose a cyclotomic automorphism with exponent that unit modulo
$p^a$ and one modulo $|K|$. It preserves vanishing of the factor,
and Fourier inversion gives the assertion. At fixed $y$ the occupied
pairs are exactly those realized by some tuple there. Thus $vi+j$
separates them for every nonzero $v$ modulo $p$. Two pairs differing
in both coordinates would coincide for one such $v$. All $p$
occupied cells therefore lie on a single row or a single column.

\emph{Make the direction global.} Write $f_{ij}=X_i+Y_j$, where
$X_i$ indicates the points of $K$ using row $i$ and $Y_j$ those
using column $j$. They partition $K$. Commutativity gives
$F_{ij}*F_{kl}=F_{il}*F_{kj}$. For lifted functions the convolution
has a common factor $p^{a-1}$, which we cancel over the integers.
Expansion gives
\[
 (X_i-X_k)*(Y_j-Y_l)=0.
\]
Set $X=\sum_i X_i$, $Y=\sum_j Y_j$. Summing over $k,l$ and reducing
modulo $p$ gives $X*Y=0$. As $X+Y$ is the constant one function,
$X*X$ is constant, hence so is $X^{*p}$. In the group algebra in
characteristic $p$ this last power places the value $X(y)$ at $py$.
The map $y\mapsto py$ is a permutation, forcing the Boolean $X$
to be constant. If all columns were used in the sense that the
direction was always a column, $|A_i||B_j|$ would be independent
of $i$ for any fixed nonempty $B_j$, by summing $F_{ij}$.
Then $A$ too would own the lowest level. Thus the direction is
everywhere a row and the row depends only on $y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:digits}]
First use unpermuted digits. Choose a lowest level with owner $s$,
and group the other prime coordinates with $H$ into $K$.
For each nonowner $i$, combine all other summands into one set.
Partial sums are unique by fixing the omitted summand. The combined
set owns the level by the product formula. Lemma~\ref{lem:stripe}
gives the nonowner digit $d_i(y)$ as a function of the total
$K$-coordinate.

Fix digit $j$ in the owner and keep every nonowner. Erase the lowest
digit from all retained elements. This is injective within each
factor. For a nonowner a collision would give two digits at the
same $y$ after fixing all other entries. The reduced factors tile
the smaller group. Indeed the representations of $(u,y)$ there are
in bijection with the representations upstairs of
\[
 \left(j+\sum_{i\ne s}d_i(y)+pu \pmod {p^a},\ y\right).
\]
The nonowner digits are forced and the owner digit follows by
reduction modulo $p$. Using the full sum in this formula accounts
for every carry.

At another prime all nonowner sums for its levels are unchanged, so
uniqueness determines the owners. At a higher $p$-level the original
zero splits into zeros on each first-digit slice by the degree-$p$
independence just proved. They persist upon retaining one slice or
summing over slices. Induct on the total number of levels, starting
with the given tiling when there are none.

Finally apply the proposed digit permutations to the actual factors.
They preserve the first differing digit of two elements. Thus in
each cyclic coordinate each transformed difference is a unit
multiple of the original difference, including the zero case. If two
transformed tuples have equal sums, choose these units for this
pair, separately by factor and prime. Independent dilations preserve
tiling by the character argument. Equality after those dilations
forces equality of the tuples. Cardinalities give a tiling again.
Ownership is unchanged because vanishing at level $k$ says that
above each prefix of length $k-1$ the counts of the $p$ children
are equal. This follows by dividing the count polynomial reduced to
degree below $p^k$ by $\sum_{j=0}^{p-1}X^{jp^{k-1}}$.
Relabeling permutes the prefixes and their children. Apply the
unpermuted conclusion to the new factors.
\end{proof}

\subsection{Recovering mixed zeros from independent labels}

A character of order $p^k$ has value
$\exp(2\pi\mathrm i c u/p^k)\omega^{cd}$, where $u$ is the lower
prefix, $d$ the current digit, $\omega=\exp(2\pi\mathrm i/p)$ and
$p\nmid c$. For each prefix $v$,
\[
 1_{\{u=v\}}\omega^{cd}
 =\frac{\omega^{c(d+1_{\{u=v\}})}-\omega^{cd}}{\omega^c-1}.
\]
This expresses the character as a linear combination of mean-zero
functions of relabeled digits. For distinct primes with the same
owner the relabelings can be prescribed simultaneously. The digit
bijection makes the average of each such product over all tuples
zero. Since the product depends only on that owner, its character
sum vanishes.

For an integer tile normalize its extremes to $0,L$. Unless $L=0$,
the complementary indicator $b$ satisfies
$\sum_{a\in A}b(t-a)=1$. Each block of $L$ bits determines its
successor and predecessor. There are finitely many blocks, so
the complement is periodic. Take a multiple of the period larger
than $L$ and divisible by every chosen $s_i$. The resulting cyclic
tiling has the same tile. Split off the corresponding Sylow factors
by the Chinese remainder theorem and apply the mixed-zero conclusion.
Cyclotomic irreducibility proves (T2). For $L=0$ the condition is
vacuous.

\lesson{What to export}{Try this on a tiling with several local
orientations. Seek a low-rank identity in a convolution algebra
before reducing coefficients. The reduction can destroy a common
factor. Cancel it first. The last step also needs multiplication by
$p$ to permute the residual group. If the residual group has
$p$-torsion, that step has lost its force.}

\section{How to spend one inequality many times}\label{sec:metric}

Consider a finite set of terminals in a metric space. Extra points
are allowed in a connecting tree. Suppose that every such tree for
every finite terminal set costs at least $\alpha$ times the terminal
minimum spanning tree length, for some $\alpha>0$. In the Euclidean
plane the sharp value $\sqrt{3}/2$ is the subject of the
Gilbert--Pollak problem (Atlas 490). Bardamov's December preprint
\cite[Theorems 1.1 and 2.1]{Bard} presents the planar result and
a stronger marked statement. We first derive the ordinary inequality, then use it as the sole geometric
hypothesis. This lets us separate the purely metric argument below
from the geometric input and its review.

A lower bound on total cost looks much too weak to allocate individual
edges. The missing trick is to apply the very same theorem to pieces
of the input at every possible cut level. We include a finite proof
of the resulting coupling, related to the supermartingale criterion
in \cite[Proposition 2.1]{Nutz}.

\subsection{Why the planar constant appears}

Here is a derivation of the geometric input, adapting the marked
argument of Bardamov \cite{Bard}. We allow the heights of the
hierarchy to move independently of the sites until a distance
constraint becomes active. The subsequent allocation proof can be
read separately, using the scalar bound as its only geometric input.

Give finitely many distinct planar sites an ultrametric $u$ dominated
by Euclidean distance. Thus
$u(p,r)\le\max\{u(p,q),u(q,r)\}$. Draw each pair $pq$ with
$u(p,q)=|p-q|$ as a straight \emph{contact}. No third site is closer
than $|p-q|$ to both ends of a contact. This excludes sites in open
edges and overlapping edges. At a crossing, an angle of at least
$90^\circ$ of the convex quadrilateral gives a third site closer to
both ends of one diagonal. Thus contacts form a plane graph.

A mark is a site or an interior point of a contact. A site mark
reaches its site at time zero. An interior mark reaches each endpoint
at the time equal to its distance from that endpoint. For a finite
nonempty set $X$ of marks let $n_X(t)$ count the classes of $u\le t$
reached by time $t$. Put
\[
             G(X)=\int_0^\infty(n_X(t)-1)\,dt,\qquad
             \sigma=\sqrt3/2 .
\]
The integrand vanishes after the largest height. Write $S(X)$ for
minimum connecting length allowing extra vertices.

\begin{theorem}[Marked planar bound, after \cite{Bard}]\label{thm:planar}
One has $\sigma G(X)\le S(X)$. In particular a network connecting
all the sites has length at least $\sigma$ times their minimum
spanning length.
\end{theorem}
\begin{proof}
A single mark has $G=0$. For an interior point at distances $s,a-s$
from the ends of a contact of length $a$, the ends are distinct
classes below $a$ and their reached durations there sum to $a$.
Since reached classes are unions, $G$ is monotone and
$G(X\cup Y)\le G(X)+G(Y)$ when $X,Y$ share a mark, by subtracting
at least its contribution. Restriction to sites used as marks or
as endpoints of marked contacts preserves $G$ by the ultrametric
inequality. With at most two sites the assertion follows directly.
On a contact segment the integral equals the distance between the
extreme marks. Without a contact two site marks give the height
between them, bounded by their distance.

Let $W$ be minimum spanning length for the weights $u$ and $W^+$
the corresponding minimum after adjoining one vertex linked to the
reached endpoints at their individual reach times. A minimum tree
connects each threshold component internally, by replacing a more
expensive edge if necessary. Integrating the number of components
minus one gives the sum of tree weights. Adjoining the vertex changes
the count by $1-n_X$, so $G=W-W^+$. With fixed height order and
affine variation of heights and link costs, $W$ is affine and $W^+$
a minimum of affine functions. Hence $G$ is convex along that motion.

\smallskip\noindent\textbf{A maximizer with no free motion.}
Suppose there is a violation. Minimize first the number $m$ of marks
and then the number $N$ of sites. Take $\gamma>1/\sigma$ sufficiently
close that $G-\gamma S$ can be positive. Translate the first site to
zero and rescale the maximum height to one. Among configurations
with these counts maximize $G-\gamma S$, with maximum $\epsilon$,
and secondarily maximize the sum of squares of the site and mark
coordinates and pair heights.

To verify attainment, every site of a violating configuration is
used. Since $G\le N-1$, positive objective bounds $S$ and therefore
the diameter of the marks. Every site is within one of a mark.
Pass to the compact closure with fixed endpoint choices along a
subsequence, allowing zero heights and repeated labels. The tree
formula gives continuity of $G$ and joining displaced marks by short
segments gives continuity of $S$. A link from a mark arriving at
an endpoint to the other endpoint is redundant. A collapsed contact
gives a site mark. Coincident sites have mutual height zero and the
same heights to every other site, so may be identified. The plane
graph argument still applies to positive contacts between distinct
sites with a pseudoultrametric. Duplicate marks may therefore be
identified as well.

If distinct sites still have mutual height zero, replace $u(p,q)$
by the minimum over site paths from $p$ to $q$ of the largest
Euclidean step, capped at one. This is a genuine ultrametric. It
dominates $u$ by the path inequality, retains the maximum and every
contact, and refining the classes cannot decrease $G$. Thus any
identification contradicts minimality, and residual zero heights
at a secondary maximum contradict maximality of the sum of squares.
One may take both maxima on the compact closure before this argument.
The coordinate bound can be taken strictly larger than needed, so
it imposes no local constraint.

Fix a minimum tree on the marks. Existence follows by pruning extra
leaves and suppressing unmarked degree-two vertices. At most $m-2$
extra vertices remain. For each of finitely many topologies place
them in the compact convex hull by nearest-point projection and
contract zero edges. Intersections away from shared vertices would
give a cycle after identification, saving positive length. Incident
angles are at least $120^\circ$ since moving the joint of two branches
a distance $s$ along their bisector and adding the connection back
has length derivative $1-2\cos(\theta/2)$ at zero. Thus every unmarked
vertex is trivalent. An internal mark would split the tree into
two smaller marked problems sharing it, proving the inequality by
subadditivity. All marks are leaves.

Preserving the directions of tree edges imposes at most one linear
constraint on the velocities of these $m$ leaves. Indeed there are
$2m-2$ vertices and $2m-3$ edges, each edge giving one scalar equation
on the velocities. Projection of the solution space to leaf velocities
is injective. If the leaves are fixed, an internal vertex adjacent to
two leaves must be fixed, by the distinct directions. Such a vertex
exists by counting for $m>2$. Remove the two leaves and repeat down
to one edge. The dimension is therefore at least $2m-1$.

For either sign of a small linear motion satisfying these conditions,
the chosen tree length is affine and bounds $S$ above with equality
at zero. If the height order is fixed and heights and link costs are
affine, $G$ minus $\gamma$ times that tree length is convex with an
interior maximum $\epsilon$. It is locally constant. This gives
maximizers in both directions and contradicts strict convexity of
the secondary objective along any nonzero motion of the recorded
data. In particular there cannot be two interior marks, since sliding
both along their contacts gives two parameters with at most one
linear constraint.

\smallskip\noindent\textbf{Counting contacts.}
Every site is incident to one common face of the contact graph.
For two marks there are at most three sites by the preceding paragraph,
and the assertion is immediate. Otherwise suppose the tree away from
its leaves meets the graph. Cut there into two nonempty groups of
branches, adding the cut point as a common mark. Both mark counts
are at most $m$ and at least one is smaller. On the smaller side
$G_1\le S_1/\sigma<\gamma S_1$ since its marks are distinct. On the
other $G_2\le\gamma S_2+\epsilon$ by minimality or maximality on the
same normalized sites. Here the $S_i$ are shortest lengths for the
two sets and sum to at most the original tree length. Subadditivity
contradicts maximality. Hence the tree without leaves lies in one
face. Its closure contains all marks and both endpoints of any
edge with an interior mark, accounting for all sites.

Add a vertex in this face joined to every site. The star can be
drawn by choosing a tree inside the face reaching the sites and
drawing its routes side by side in a thin neighborhood, in their
planar order. The planar edge bound gives $h\le2N-3$ for the number
of contacts. Let $c$ be the number of distinct positive heights.
Allow $2N-2$ site velocity coordinates and $c-1$ height velocities,
fixing the first site and largest height. Ties move together. For
each contact of height $a$ impose
\[
                  \langle(q-p)/a,v_q-v_p\rangle=\dot a .
\]
Projection on the old direction gives the required lower bound on
distance for both signs of time. Noncontacts have slack. If there
is an interior mark add its two velocity coordinates and require
both the relative endpoint velocity and the relative mark velocity
from the first endpoint to be parallel to the contact. These two
equations keep that contact exact with affine link lengths. Other
contacts may disappear. The tree costs at most one further equation.
Absence of any nonzero motion thus gives
\[
               2N-3\ge h\ge(2N-2)+(c-1)-1=2N+c-4 .
\]
Consequently $c=1$ and $h=2N-3$.

\smallskip\noindent\textbf{A final change of coordinates.}
With the extra vertex the graph is maximal planar. The neighbors
of the added vertex form a cycle through the sites. The complementary
triangulated disk consists of unit equilateral triangles. Propagating
across shared sides puts every site in the same unit triangular lattice.
For each lattice vertex $i$ let $f_i$ be its continuous piecewise
affine hat function on the elementary triangles, one at $i$ and zero
at other vertices. On one triangle the three coordinate changes
sum to zero, so their positive parts sum to the largest absolute
change. Each gradient has norm $1/\sigma$ by the altitude.
Subdivision of a segment gives
\[
            \sum_i(f_i(y)-f_i(x))_+\le |y-x|/\sigma .
\]
Below height one every site is separate, and its total reached
duration is $\max_X f_i$ because a unit contact is an elementary
edge. All other lattice vertices have zero values at the marks.
Thus $G=\sum_i\max_X f_i-1$. Visit the tree vertices with parents
before children. The sum of running coordinate maxima starts at
one and grows at most by each incoming length divided by $\sigma$.
This proves $G\le S/\sigma$, a contradiction.

Finally take all sites as marks and use the uncapped minimum of the
largest step over site paths. Its classes at each threshold are exactly
the Euclidean threshold components. Thus $G$ equals minimum spanning
length by the same integral formula. The single-site case is immediate.
\end{proof}

\lesson{Where to use this motion}{If an optimizer changes combinatorial
type under perturbation, introduce the quantities determining that
type as variables. Preserve their order and impose equalities only
at active contacts. Check the sign of the resulting envelope. A
minimum of affine functions is concave, so subtracting it helps when
ruling out an interior maximum.}

\subsection{A simultaneous allocation}

Let $P$ have at least two terminals. Write $d_j$ for the lengths of
the edges in a minimum spanning tree on $P$. For $t\ge0$ connect all
terminal pairs at distance at most $t$ and let $k(t)$ count components.
Take a finite family of trees $T$ with weights $w_T\ge0$, each carrying
a nonempty set of terminals $P_T\subset P$. Write $k_T(t)$ for the
number of ambient components hit by $P_T$. Assume
\[
        \sum_T w_T(k_T(t)-1)\ge k(t)-1\qquad(t\ge0).
\]
Use $i$ to index all tree-edge copies, $b_i$ for their lengths and
$w_i$ for their tree weights.

\begin{theorem}\label{thm:budget}
Under the scalar metric hypothesis there are $z_{ij}\ge0$ satisfying
\[
 \sum_i z_{ij}=1,\qquad \sum_j z_{ij}\le w_i,\qquad
                   \sum_j\alpha d_j z_{ij}\le w_i b_i .
\]
Conversely, existence in every such instance implies the scalar
hypothesis.
\end{theorem}
\begin{proof}
Kruskal's algorithm leaves $k(t)-1$ selected edges longer than $t$,
even with ties. Fix $s>0$ and delete the $r_T$ edges of $T$ longer
than $s$. In each component with carried terminals $Q$, the ambient
number of classes hit by $Q$ is at most the number computed using
only paths through $Q$. Integrating the latter number minus one from
zero to infinity gives its minimum spanning length. The scalar
hypothesis bounds this by the surviving component length divided by
$\alpha$. Combining the counts for $T$ costs at most $r_T$ additional
units at each level, since at most $r_T+1$ components carry terminals.
Integrating just to $s/\alpha$, multiplying by $\alpha$ and using
the weighted hypothesis gives
\[
 \sum_j\min(\alpha d_j,s)
 =\alpha\int_0^{s/\alpha}(k(t)-1)\,dt
 \le\sum_i w_i\min(b_i,s).
\]
Taking $s$ down to zero after division by $s$ bounds the number of
demands by $\sum_i w_i$. On the finite set of lengths the same
comparison follows for every nonnegative increasing concave function
$f$. Its piecewise linear interpolant through these arguments and zero,
extended constantly after the last point, is a nonnegative constant
plus a nonnegative combination of the truncations. Their coefficients
are the drops in slope.

For the finite allocation problem, linear separation says it suffices
that
\[
  \sum_j p_j\le\sum_i w_i(q_i+r_i b_i)
\]
whenever $p_j$ are real, $q_i,r_i\ge0$, and
$p_j\le q_i+r_i\alpha d_j$ for all $i,j$. Indeed these multipliers
come from the demand equalities and the two resource bounds. The
inequality follows by applying the comparison to the lower envelope
$f(x)=\min_i(q_i+r_i x)$. For the reverse implication use one tree
with all terminals and weight one, then sum the length bounds.
\end{proof}

\begin{example}
The regular triangle of side one has three radii of length
$1/\sqrt3$ from its centre, against two unit spanning edges.
For $\alpha=\sqrt3/2$ put $z_{ij}=1/3$ for each of the six pairs.
Each radius spends only $2/3$ of its mass budget and exactly its
length budget. A rule insisting on integral assignment would already
fail on this example.
\end{example}

\subsection{Recognizing when an apparent extension is equivalent}

On a finite site set define $u_*(x,y)$ by minimizing the largest
step of a site path between $x$ and $y$. Concatenation proves the
ultrametric inequality. Every ultrametric $u$ below the original
distances satisfies $u\le u_*$ by following a path. A pair with
$u(x,y)=d(x,y)$ remains an equality pair for $u_*$. The equality
pairs for $u_*$ are exactly the edges occurring in at least one
minimum spanning tree. A strictly cheaper path rules out an edge by
exchange, and otherwise it can be processed first in its tie class.

Thus one may introduce variable ultrametric heights to gain freedom
in an extremal argument. When the objective increases under refinement
of threshold classes, maximizing over these heights for fixed sites
and fixed equality constraints simply chooses $u_*$. This explains
why the extra variables may change how a proof is found without
strengthening the conclusion. For a new application, check whether
the partial order on relaxations has a greatest element preserving
the contacts. If it does, identify it before claiming a new result.

\section{Which losses disappear under powers?}\label{sec:limit}

Repeated products serve two quite different purposes. A polynomial
loss per block becomes negligible on a logarithmic scale as the block
length grows. An exponential loss per block survives. Before invoking
asymptotics, divide the logarithm of every cost by the length of the
object it measures.

\subsection{A capacity oracle on symmetric instances}

For a nonempty finite simple graph $G$, let $\alpha$ denote the
independence number. In a strong power $G^{\boxtimes k}$ two words
are distinct and nonadjacent precisely when at some position the
letters are distinct and nonadjacent. Define
\[
 \Theta(G)=\lim_{k\to\infty}\alpha(G^{\boxtimes k})^{1/k}
           =\sup_{k\ge1}\alpha(G^{\boxtimes k})^{1/k}.
\]
Concatenation proves supermultiplicativity. To see the asserted limit,
repeat any fixed block and pad the bounded remainder with a single
word. Take lower limits and then the supremum over blocks.
The asymptotic spectrum gives a complementary way to study this
quantity \cite{GraphCap,Shannon}. The following reduction for
Atlas 275 uses only counts of letters. Compare the related use
of types for tensors in \cite{Vrana}.

\begin{proposition}\label{prop:capacity}
Computing graph Shannon capacity to arbitrary prescribed positive
rational absolute error is equivalent, as a computability question,
to giving a rational factor-two estimate on Cayley graphs of symmetric
groups.
\end{proposition}
\begin{proof}
The forward implication uses $\Theta\ge1$. Conversely let $v$ be
the number of vertices, fix $n\ge1$ and put $m=n+v$. For each vector
$t$ of nonnegative letter counts summing to $m$, take the induced
graph $H_t$ on words with these counts in $G^{\boxtimes m}$. We claim
\begin{equation}\label{eq:type}
 \frac{\Theta(G)^n}{(m+1)^v}\le T:=\max_t\Theta(H_t)
                  \le\Theta(G)^m .
\end{equation}
Inclusion gives the upper bound. Take a maximum independent code of
length $nk$. At least a fraction $(nk+1)^{-v}$ has common counts
$c_i$. Choose $t_i\ge\lceil c_i/k\rceil$ summing to $m$, possible
because of the extra $v$ positions. Append the same suffix to
every retained word to give total counts $kt$.

Permute all $mk$ coordinates by the same random permutation.
The probability that a given padded word has counts $t$ in each of
$k$ consecutive blocks is
\[
 \frac{\binom{m}{t_1,\ldots,t_v}^{k}}{\binom{mk}{kt_1,\ldots,kt_v}}
 \ge (m+1)^{-vk}.
\]
To verify the inequality, draw letters independently with probabilities
$t_i/m$. Divide the probability of getting the prescribed counts in
all blocks by that of getting the prescribed total. In a single block
$t$ is a most probable count vector. Moving a letter from a surplus
$i$ to a deficit $j$ in a positive-probability vector $a$ increases
the mass by the factor $a_it_j/((a_j+1)t_i)>1$. There are at most
$(m+1)^v$ count vectors. This proves the bound, including zero counts.
Some permutation achieves at least the expected retained size.
These words form a code in $H_t^{\boxtimes k}$. Its size is at most
$T^k$ even when $t$ depends on $k$. Taking $k$th roots and letting
$k$ grow proves \eqref{eq:type}.

The symmetric group $S_m$ acts transitively on each type. Pull back
$H_t$ along the orbit map $\sigma\mapsto\sigma w$ of one fixed word
and make each fibre a clique. Adjacency is invariant under left
translation, hence this is a Cayley graph. In every strong power an
independent set projects injectively to an independent set, because
any nonadjacent distinct pair has a separating position. A section
gives the reverse inequality. The capacities are equal.

Let $Z$ be the maximum of the oracle's estimates on these graphs.
Then $T/2\le Z\le2T$ and
\[
 (Z/2)^{1/m}\le\Theta(G)\le(2Z(m+1)^v)^{1/n}.
\]
The logarithm of the ratio is at most
\[
 \frac{\log 2+v\log(m+1)}{n}+\frac{\log 2}{m}
       +\frac{v}{nm}(\log 2+m\log v),
\]
using $Z\le2v^m$. This tends to zero and the lower endpoint is at
most $v$. Enclose the two radicals by rational bisection to precision
$1/n$ and increase $n$ until the outer interval is short enough.
\end{proof}

Had we taken a different permutation for each word, the argument
would have lost every distance constraint. Had we selected a type
only in the first power, the largest independent set there might
have had exponentially smaller size than the capacity prediction.
The two orders of limits are doing mathematical work. The oracle
reduction has factorial-size queries. It supplies neither a practical
algorithm nor an algorithm for the restricted inputs.

\subsection{A coordinate with low degree}

The analogue of a cheap type in a polynomial can be a block of
variables of low degree. Consider two models of this move.

\paragraph{Directions in a finite field.}
Suppose $K\subseteq\mathbb F_q^d$ contains a full affine line in each
direction. Then $|K|\ge\binom{q-1+d}{d}$ by the polynomial method
of Dvir \cite{Dvir}. Otherwise there is a nonzero polynomial of total
degree at most $q-1$ vanishing on $K$, by counting coefficients.
Restricting it to a line gives a univariate polynomial of degree
below $q$ with $q$ roots. Its highest possible coefficient is the
top homogeneous part evaluated on the direction. This part thus
vanishes everywhere, including zero since the original degree is
positive. A polynomial of individual degrees below $q$ vanishing
on the grid is zero, by successive univariate interpolation. This is
a contradiction. For tubes in Euclidean space one must estimate the
effect of thickness and concentration. The work of Wang and Zahl
\cite{WangZ} provides a comparison in dimension three. Exact vanishing
on a line cannot simply be assumed at a positive scale.

\paragraph{Progressions in characteristic three.}
Suppose $A\subseteq\mathbb F_3^n$ has no nonconstant three-term
progression. The following is the symmetric proof of the cap set
bound \cite{Cap,TaoSlice}. On $A^3$ the polynomial
\[
                 \prod_{i=1}^n (1-(x_i+y_i+z_i)^2)
\]
is the diagonal tensor of ones. Each monomial has degree at most
$2n/3$ in at least one of the three blocks. Assign it to one such
block and collect equal monomials in that block. This writes the
tensor as a sum of at most $3M$ slices, where a slice is a function
of one block times a function of the other two, and $M$ counts
vectors in $\{0,1,2\}^n$ of sum at most $2n/3$.

For a diagonal tensor of length $N$ with nonzero diagonal, any such
expression with $a,b,c$ slices in the three directions satisfies
$N\le a+b+c$. Contract in the first direction against a vector
annihilating the first $a$ functions with at least $N-a$ nonzero
coordinates. Such a vector exists by setting the free coordinates
of the homogeneous system to one. The resulting matrix has rank
at least $N-a$ and at most $b+c$. Consequently, for $0<t<1$,
\[
       |A|\le 3M\le3\left(\frac{1+t+t^2}{t^{2/3}}\right)^n .
\]
Already $t=1/2$ gives an exponential base below three. The tensor is
unchanged throughout. The two proofs of its cost use different features,
one its support on a restricted set, the other its low degree before
restriction. For a new forbidden pattern, try to write the indicator
before choosing the subsets on which its restriction has high cost.

\subsection{A quantitative test for exceptional inputs}

Suppose a nonnegative error on a finite probability space has mean
at most $\delta$. One value at least $u$ can only be excluded if it
forces a set of measure at least $\eta$ where the error is at least
$v$ and $\eta v>\delta$, or if some other additional information is
available. The criterion follows by integration. For instance, on
a metric space with ball masses at least $c r^d$ up to radius one,
an $L$-Lipschitz error reaching $u>0$ has mean at least
\[
            \tfrac12 u c\min\{1,u/(2L)\}^{d}
\]
for $L>0$. With $L=0$ use the constant value. Tracking $L$ is
essential if the space changes with the problem size.

For a binary additive representation problem let
$R(s)=\sum_x f(x)f(s-x)$ on a finite abelian group. Translation by
$h$ changes it by at most $\|f\|_2\|f(\cdot+h)-f\|_2$ with counting
norms, by Cauchy--Schwarz. If this bound is below half a proposed
uniform main term on a large set of shifts, one zero forces many
large deficits. An upper bound on their mean square can then exclude
the zero. This is a test to apply to a proposed weight. A sparse
indicator may change almost completely under shifting. Smoothing
the indicator obliges one to prove that a positive smoothed count
returns an exact representation. Results on progressions in the
primes \cite{Green} illustrate the care required in transferring
from dense models. The elementary test above proves no binary
prime conjecture.

\division{VI}{Discovery with machines}{Read a release for the mathematical change that made a proof possible. Then ask who found the change, what was checked, and which step a new application would have to replace.}

\section{How to extract a lemma from a machine solution}
\label{lab:geometry}

A long proof trace can answer a question that is difficult to pose to a search program directly. Which two triangles should one compare? In an unfamiliar area the analogue might be which two norms to compare, or which two graphs should carry the same labeling. One productive reading order is to start at the conclusion, locate the first surprising identification and try to establish it independently. The new proof may use very little of the trace. Its value is that it tells us what to ask for on a nearby problem.

\subsection{An auxiliary point and a pair of similar triangles}

Consider Problem 4 of the 2024 International Mathematical Olympiad (IMO). We follow the notation of the published AlphaGeometry 2 solution \cite{L08}. Write
\[
 a=BC,\qquad b=CA,\qquad c=AB,\qquad c<b<a,
\]
and use \(A,B,C\) also for the angles of the triangle. Let \(I\) be its incenter, \(r\) its inradius and \(s\) its semiperimeter. Draw both tangents to the incircle parallel to \(AC\). One meets the line \(BC\) at \(C\), the other at \(X\). The analogous construction with \(AB\) gives \(B\) and \(Y\). Let \(K,L\) bisect \(AC,AB\), respectively. The ray \(AI\) meets the circumcircle again at \(P\). We want to show that
\[
                        \angle KIL+\angle YPX=\pi .
\]

The archive describes a language model introducing a point \(E\) on \(BI\) with \(LE=LB\). What can this buy? The circle with center \(L\) and radius \(LB\) has diameter \(AB\). Its second intersection with \(BI\) gives \(AE\perp BI\). It exists and differs from \(B\) because the angle between \(BA\) and \(BI\) is \(B/2<\pi/2\). With directed lengths on that line we also have
\[
                   \overline{IB}\,\overline{IE}=IL^2-LB^2 .
\]
The midpoint constraint has become a relation involving the angle bisector. For a solver implementing this construction, the bare equations of incidence and equal radii admit the useless choice \(E=B\). An audit must examine how the branch is selected.

There is a second clue. Step 92 of the reverse trace compares the triangles \(BPY\) and \(AKI\) by side--angle--side. The archive uses directed angles modulo \(\pi\), a manually prepared approximate diagram and orientation checks \cite{L08}. Can we recover the two side ratios, discard the auxiliary construction and prove the claim for ordinary angles? Here is a reconstruction using areas.

\begin{proof}
Let \(\Delta=rs\) be the area of \(ABC\). The distance between either pair of parallel tangents is \(2r\). The second tangent is on the same side of the first as the incenter, so \(Y\) lies on the ray \(BC\) and \(X\) on the ray \(CB\). Thus
\[
 BY=\frac{2r}{\sin B}=\frac{ac}{s},
 \qquad
 CX=\frac{2r}{\sin C}=\frac{ab}{s}.
\]
Both lengths are less than \(a\), and their sum exceeds \(a\) because \(b+c>s\). In particular the order is \(B,X,Y,C\).

The two arcs from \(P\) to \(B,C\) on the arc \(BC\) avoiding \(A\) are equal, since \(AP\) bisects the angle at \(A\). Hence
\[
  BP=CP=\frac{a}{2\cos(A/2)},\qquad
  \angle PBY=\angle PCX=A/2 .
\]
We also have \(AI=r/\sin(A/2)\). Substitute
\(rs=bc\sin(A/2)\cos(A/2)\) to obtain
\[
 \frac{BY}{BP}=\frac{2c\cos(A/2)}{s}=\frac{AI}{AK},
 \qquad
 \frac{CX}{CP}=\frac{2b\cos(A/2)}{s}=\frac{AI}{AL}.
\]
The included angles at \(B\) and \(C\) are both equal to the corresponding angles at \(A\). The two similarities give
\[
                \angle BPY=\angle AKI,\qquad
                \angle CPX=\angle ALI .
\]

It remains to settle the ordinary angles. The height \(h\) of \(A\) above \(BC\) satisfies \(r/h=a/(2s)<1/2\). Thus \(I\) lies on the side of the midline \(KL\) opposite \(A\). Since \(I\) is strictly inside the angle at \(A\), the diagonals \(AI\) and \(LK\) meet in both their interiors. The quadrilateral \(ALIK\) is convex. Consequently
\[
                 \angle KIL=2\pi-A-\angle AKI-\angle ALI.
\]
At \(P\) the two angles \(BPY\) and \(CPX\) cover \(BPC\) and overlap exactly in \(YPX\), by the order on the line. Since \(\angle BPC=\pi-A\), addition yields the result.
\end{proof}

There are two reusable steps here. First, each tangent constraint enters the final ratios only through a length divided by a sine. This suggests trying the same calculation for two other parallel offsets. If their distances from the original sides are \(u,v>0\), then the two ratios on the left acquire factors \(u/(2r),v/(2r)\). To preserve the particular similarities with fixed \(K,L\) one needs \(u=v=2r\). This explains why a proposed extension by arbitrary parallel lines would require another idea. Second, the order check is an independent lemma. Changing an offset could reverse the order even when a directed-angle identity survived. These are useful places to spend mathematical effort before searching for further auxiliary points.

\subsection{Which part of the problem did the system solve?}

In AlphaGeometry a learned model can enlarge the diagram when symbolic deduction stalls. Its training included synthetic geometric problems. Trinh and colleagues reported solutions to 25 of 30 selected geometry questions \cite{L02}. The later AlphaGeometry 2 paper reports both the fraction of historical geometry questions expressible in the language and the overall fraction solved \cite{L03}. On its 2000--2024 comparison these figures rose from \(66\%\) to \(88\%\) for coverage and from \(54\%\) to \(84\%\) for solutions. Assuming the solved items were covered, the approximate conditional rates are \(54/66\) and \(84/88\). The second fraction conditions on a different set of problems. To measure the contribution of the proof search itself, rerun the two policies on the intersection of the two languages, using translations checked to have the same meaning.

In the 2024 competition evaluation, AlphaProof supplied solutions of Problems 1, 2 and 6 and AlphaGeometry 2 supplied the solution above. The combined score was 28 out of 42. Timothy Gowers and Joseph Myers assessed the solutions. The problems were manually formalized. The reported 19 seconds for geometry starts after this step, and other solutions took up to three days \cite{L05,L06}. AlphaProof used reinforcement learning with formal verification, including further training on variants of the target problems \cite{L04}. An analogous intervention for an open problem would be to generate tractable neighboring lemmas and learn from successful proofs. A failed attempt is weak evidence here. An explicit counterexample to a neighboring lemma can be much more useful.

In 2025, Google DeepMind reported that an advanced version of Gemini with Deep Think worked directly with the natural-language questions and produced five full-credit solutions under the stated contest time limits, scoring 35 out of 42 under IMO coordinator grading \cite{L09,L10}. OpenAI separately reports a score of 35 that year \cite{L11}. A score alone says little about how to use these systems in research. An author interested in reusing a construction should ask to see the successful argument, the exact input and the assumptions checked outside that argument. The 2024 geometry archive makes a particularly good teaching example precisely because it reveals these details.

\subsection{Answer synthesis and a strict endpoint}

For a quick check on the difference between finding and verifying an answer, consider the first problem of 2024 \cite{L07}. Determine the real \(\alpha\) for which \(n\) divides
\[
                           \sum_{j=1}^n\lfloor j\alpha\rfloor
\]
for every positive integer \(n\). The displayed formal goal in the solution archive is an equality of sets, with the even integers on the right. A reader testing a solver on this goal would already have given it the classification. The following independent proof highlights an endpoint a verifier should check.

Subtract \(2\lfloor\alpha/2\rfloor\) from \(\alpha\), leaving \(t\in[0,2)\). The sum changes by an integer multiple of \(n(n+1)\), so this normalization includes negative inputs. If \(0<t<1\), let \(m\) be the smallest positive integer with \(mt\ge1\). Then \(m>1\), \(mt<2\), and the sum through \(m\) equals one. If \(1\le t<2\), put \(u=2-t\) and take the first \(m\) with \(mu>1\). This time \(m>1\) and the first \(m-1\) ceilings of \(ju\) equal one while the last equals two. Therefore
\[
             \sum_{j=1}^m\lfloor jt\rfloor
              =m(m+1)-\sum_{j=1}^m\lceil ju\rceil
              =m(m+1)-(m+1).
\]
Again divisibility fails. Only \(t=0\) remains, and it works. The strict inequality in the second stopping rule is essential when \(u=1\). A useful test of the proof is to ask for the first violating index as a function of the input. This forces the solver to distinguish the two stopping rules.

\subsection{A classification reduced to its unknown parameter}

Problem 1 in the 2025 Gemini collection \cite[pp.~1--3]{L10} offers a different kind of reusable clue. Suppose \(n\ge3\) and \(n\) distinct lines cover
\[
                P_n=\{(a,b)\in\mathbb Z_{>0}^2:a+b\le n+1\}.
\]
Call a line sunny when it is parallel to none of the three sides of the triangular hull. What numbers \(k\) of sunny lines can occur? The interesting move in the published solution is to pass from \(P_n\) to \(P_k\), even though \(k\) is the unknown. The following version gives a short boundary count after this reduction.

Suppose there are \(v\) vertical lines in the cover. Column \(a\) contains \(n+1-a\) points. Unless the column itself is chosen, only the \(n-v\) nonvertical lines can cover its points, one per line. Thus every column with \(a\le v\) must be chosen. This exhausts the vertical lines, including any that might initially have seemed free to miss the grid. With \(h\) horizontal lines we obtain the first \(h\) rows by the same reasoning. The line \(x+y=t\) contains \(t-1\) grid points for \(2\le t\le n+1\). If there are \(d\) lines parallel to this direction, the \(d\) largest such levels must all be chosen.

After removing the covered points of these three families, the residual points satisfy
\[
              a\ge v+1,\qquad b\ge h+1,\qquad a+b\le n+1-d .
\]
Subtracting \((v,h)\) leaves \(P_k\) because \(k=n-v-h-d\). We use \(P_0=\varnothing\). The translated sunny lines cover this residual triangle. Conversely, from any cover of \(P_k\) by \(k\) distinct sunny lines we may add the \(n-k\) outermost diagonal levels to cover \(P_n\).

For \(k\ge2\), each side of the hull of \(P_k\) contains \(k\) grid points. Since a sunny line covers at most one per side, every line has to meet all three sides at grid points, with no duplication on any side. A line in a direction different from the sides meets the boundary of a triangle in at most two points. It must therefore pass through a vertex to hit all three sides. It cannot pass through two vertices, and two chosen lines cannot use the same vertex. All three vertices have to be covered. Hence \(k=3\). The three medians of the hull of \(P_3\) work, since every other point is a side midpoint. A single sunny line through \((1,1)\) works for \(P_1\), and the empty family works for \(P_0\). This gives precisely \(0,1,3\).

The reduction has a useful diagnostic for harder covering problems. Look for parallel classes whose incidence counts decrease in steps of one. If using \(v\) members of a class forces all \(v\) of them, remove several such families simultaneously and try to identify the remainder. In the present example one extra covering line would change the cutoff. With \(n+1\) lines only columns \(a<v\) would be forced by the same count, leaving one unaccounted vertical. This calculation identifies why a superficially minor relaxation disrupts the entire proof.

\section{Turning program search into a construction}
\label{lab:construction}

\subsection{Separate the ordering rule from the feasibility test}

In FunSearch, Romera-Paredes and collaborators, including Jordan Ellenberg, used language models to modify programs and evaluated the resulting programs on mathematical problems \cite{L21,L22}. A particularly useful division of labor appears in their cap set experiment. The model can alter a priority function, which can be much shorter than the set it produces. A fixed routine uses the priorities to choose among feasible extensions. It can evaluate new versions, keep several promising lineages and supply successful examples for further modification. To see exactly where the mathematical guarantee enters, consider the following simplified version.

A cap in \(V=\mathbb F_3^d\) contains no three distinct points with sum zero. Suppose a growing cap is \(C\). A point \(z\notin C\) can be accepted exactly when
\[
                            (-z-C)\cap C=\varnothing.
\]
Indeed, a point of intersection means \(x+y+z=0\) for \(x,y\in C\). If \(x=y\), the characteristic forces \(z=x\), which was excluded. Conversely any forbidden triple created by inserting \(z\) supplies a point of intersection. Testing membership for each \(x\in C\) suffices. A verifier working independently of the growth history can scan the unordered pairs of the returned set and look for their unique completions.

If the search scans every vector once and accepts every feasible candidate, the output is inclusion-maximal. Once a vector is refused, the pair that excluded it survives. This certifies a local property. Maximizing cardinality is a different task. One way to see why a local optimum can be misleading is to count witnesses for the refusals. For a maximal cap of size \(M\) we must have
\[
                            3^d-M\le \binom M2.
\]
Many pairs can have the same completion. A search that minimizes the number of \emph{distinct} blocked points for the first few steps might leave more room for growth. It could also concentrate early choices inside an unhelpful subspace. Both tendencies can be measured directly, and neither can corrupt the test of a returned cap.

\begin{lemma}[What one finite witness buys]
\label{lab:cap}
If \(M_d\) is the largest cap size in dimension \(d\), then
\[
              \lim_{n\to\infty} M_n^{1/n}
                  =\sup_{d\ge1} M_d^{1/d}.
\]
\end{lemma}
\begin{proof}
In a zero-sum triple of elements of a cap, equality of two entries forces equality of all three. Thus a zero-sum triple in the product of two caps is constant in each projection, hence constant. Taking products gives \(M_{d+e}\ge M_dM_e\). For fixed \(d\) write \(n=qd+r\) with \(0\le r<d\). Use a single point for the last \(r\) coordinates to get \(M_n\ge M_d^q\). The lower limit of the \(n\)th roots is at least \(M_d^{1/d}\) for every \(d\). The upper limit is bounded by the indicated supremum, which is at most three.
\end{proof}

For example, \(\{0,1\}^d\) is a cap by the same projection argument. A new set of size \(M\) improves the resulting exponential base only when \(M>2^d\). A gain of a factor \(1+\varepsilon\) at dimension \(d\) multiplies the base by \((1+\varepsilon)^{1/d}\). Thus a search scored on the raw cardinality across several dimensions is optimizing the wrong quantity for this purpose. The FunSearch paper also studies more elaborate constructions through admissible sets \cite{L21}. The product lemma is a baseline against which to measure the extra combinatorics in any such argument.

Here is a small exact witness that illustrates how one might compress the result of a search. Consider the nine points
\[
             C=\{(x,y,x^2+y^2):x,y\in\mathbb F_3\}.
\]
If three points of the graph have sum zero, their first two coordinates can be written as \(u,u+w,u-w\) with \(u,w\in\mathbb F_3^2\). Their last coordinates add to \(2Q(w)\), where \(Q(x,y)=x^2+y^2\), since the constant term \(3Q(u)\) vanishes and the mixed terms cancel. Each nonzero square in \(\mathbb F_3\) is one. Thus \(Q(w)=0\) implies \(w=0\). This proves that \(C\) is a cap and gives the base \(9^{1/3}>2\) by Lemma~\ref{lab:cap}.

This example suggests a transfer test for any proposed graph construction \(C_F=\{(u,F(u))\}\) over \(\mathbb F_3\), with vector-valued \(F\) allowed. The necessary and sufficient condition is
\[
               F(u+w)+F(u-w)-2F(u)\ne0
                   \qquad\text{for every }u\text{ and every }w\ne0
\]
for maps on the full input space. The left side is a second difference because \(-2=1\) in this field. For a homogeneous quadratic map the condition reduces to \(F(w)\ne0\) for nonzero \(w\). This supplies both a construction principle and a rejection test. Simply adding another square to the displayed scalar form fails, since \(1^2+1^2+1^2=0\). Taking several output coordinates, one per pair of input coordinates, works but recovers the product example. A search for a better base must account for the extra output dimensions it uses.

\subsection{Three kinds of verifier}

AlphaEvolve enlarged the scope of editable programs. The report by Georgiev, G\'omez-Serrano, Tao and Wagner distinguishes experiments with explicit evaluators from subsequent work to turn observed patterns into general claims \cite{L23,L24}. The following tests illustrate how to choose an evaluator before investing effort in search.

\paragraph{Exact contact geometry.}
For congruent unit balls touching the unit ball at the origin in dimension \(d\), write the outer centers as \(2u_i\), with \(\|u_i\|=1\). Nonoverlap is equivalent to
\[
      8(1-u_i\cdot u_j)=\|2u_i-2u_j\|^2\ge4\quad(i\ne j).
\]
Suppose the search returns nonzero integer vectors \(v_i\) to be normalized. A verifier can avoid square roots. If \(v_i\cdot v_j\le0\), the pair passes immediately. Otherwise check
\[
               4(v_i\cdot v_j)^2\le \|v_i\|^2\|v_j\|^2 .
\]
Squaring without the sign test would reject antipodal points, which are especially easy to accommodate. Rounding decimal coordinates to integers and then running this exact check is a possible reconstruction procedure. Rounding by itself provides no guarantee at contact. In dimension eleven the original lab report lists 593 neighbors \cite{L23}. A separate project by Chung, Du and Wesley subsequently reports exact configurations of size 604 \cite{L25}. These are reported lower bounds. The test describes how to check an instance independently.

\paragraph{Absence of a forbidden subgraph.}
Nagda, Raghavan and Thakurta report nine improved two-color Ramsey lower bounds, including \(R(3,13)\ge61\) \cite{L26}. Here a witness is a 60-vertex simple graph with no triangle and no independent set of size 13. For an exact verifier let \(F(G,t)\) assert existence of a \(t\)-clique. For a vertex \(v\) and \(t>0\) we have
\[
 F(G,t)\iff F(G-v,t)\ \lor\ F(G[N_G(v)],t-1).
\]
The two cases split on whether the clique contains \(v\). Accept at \(t=0\), reject on fewer than \(t\) vertices and use the complement for independent sets. A proper coloring with fewer than \(t\) colors justifies an additional rejection because every pair in a clique needs different colors. This last shortcut is safe only if each claimed color class is checked. A bad vertex ordering can make a verifier slow. An invalid pruning bound can make it wrong.

\paragraph{An objective evaluated on samples.}
For online bin packing, another FunSearch example, the score of a rule on a finite set of arrival sequences can be computed exactly. Even integer arithmetic throughout this evaluation leaves open how the rule behaves on the next sequence. A research team seeking a worst-case bound could ask for a potential attached to open bins, prove an inequality for every admissible arrival and telescope. For a lower bound on performance it could search for a family of bad sequences and compare with explicit offline packings. Making this choice early determines whether to ask a model for a program, a counterexample or an invariant.

\section{From hat guessing to Ramsey numbers and communication}
\label{lab:ramsey}

The two-color examples above use one large finite graph. For the next problem, the number of colors grows. Write \(R_k(3)\) for the smallest \(N\) such that every coloring of the edges of \(K_N\) with at most \(k\) colors has a monochromatic triangle. The elementary product of two good colorings makes a block for every vertex of the first and copies the second inside each block, using disjoint color sets. Iterating a fixed \(q\)-color example on \(M\) vertices gives \(M^r\) vertices with \(rq\) colors. To beat every fixed exponential base, some feature of the construction must grow.

Chapter 9 of the August collection attributed by OpenAI to an internal version of Astra supplies just such a feature \cite{L39,L40}. We reconstruct the argument with a coarser packing estimate, keeping a free parameter for the cost of one ingredient. All logarithms here are natural. The important question for a future search is which improvement to a local rule would survive propagation through the entire recursion.

\subsection{Work backward from a triangle using two blocks}

Give each block a set of \emph{missing} colors, which are forbidden on edges inside the block. Call the other colors active. Require the color of each crossing edge to be missing at exactly one of its two blocks. This already prevents a monochromatic triangle across three blocks. For a fixed color its missing status would have to alternate three times.

The difficult case consists of vertices \(u,u'\) in one block and \(v\) in another. Suppose color \(a\) is active in the first block and missing in the second. A sufficient condition is that for fixed \(v\), its neighbors of color \(a\) in the first block form an independent set in the internal graph of color \(a\). We may achieve this by equipping that graph with a proper vertex labeling and making \(v\) predict one label. Allow a crossing edge of color \(a\) only when the prediction is correct. A second prediction in the opposite direction, with a different color, gives us another chance. How many chances suffice to guarantee a correct prediction?

\begin{definition}
For positive integers \(H,s\), a pair of maps \(f,g:[H]^s\to[H]^s\), where \([H]=\{1,\ldots,H\}\), is a coordinate cover if, for every pair \(x,y\) of input words, some \(d\in[s]\) satisfies
\[
                         x_d=f(y)_d\quad\text{or}\quad y_d=g(x)_d .
\]
\end{definition}

This is a hat guessing game on a complete bipartite graph. Each player sees the word on the opposite side, and the team wins when at least one player guesses its own symbol correctly. The following argument uses the construction of Alon, Ben-Eliezer, Shangguan and Tamo as adapted in \cite[Ch.~9, Lemmas 2.1--2.2]{L40}. See also \cite{L60}.

\begin{lemma}
\label{lab:hat}
For \(H\ge3\) there is a coordinate cover with
\[
                m=\lceil2H\log H\rceil,\qquad s=m(m+1)+1 .
\]
\end{lemma}
\begin{proof}
Make a random matrix with \(s\) rows and a column \(A_z\) for each \(z\in[H]^m\), filling entries independently and uniformly from \([H]\). In fixed \(m+1\) columns the probability that one given row omits some symbol is at most
\[
                   H(1-1/H)^{m+1}\le H e^{-(m+1)/H}\le H^{-1}.
\]
There are at most \(H^{m(m+1)}\) choices of columns. Independence across rows and a union bound show that the probability of any choice with no row containing all symbols is at most \(H^{m(m+1)-s}<1\). Fix a successful matrix.

Set \(g(x)=A_{(x_1,\ldots,x_m)}\). Given \(y\), list the column indices \(z\) such that \(A_z\) differs from \(y\) in every position. There are at most \(m\), since among \(m+1\) such columns some row would contain every symbol, including the entry of \(y\) in that row. In a fixed order write the exceptional indices as \(z^{(1)},\ldots,z^{(r)}\). Set \(f(y)_d=z^{(d)}_d\) for \(1\le d\le r\) and fill the other entries arbitrarily. If \(g(x)\) misses \(y\) everywhere, the prefix of \(x\) is one of the listed indices, say the \(d\)th. Then \(x_d=f(y)_d\).
\end{proof}

The last step encodes a list of possible failures, one per predictor. Merely showing that the exceptional columns have small relative frequency would be inadequate. The length of the prefix used for indexing has to dominate the \emph{absolute} size of that list.

\subsection{How many blocks can be connected?}

Fix a cover of length \(s\) and an integer \(t\ge s\). At stage \(j\) use \(jt\) colors and let the missing set of each block be a \(t\)-subset of \([jt]\). Take a maximal family of such sets with \(|P\setminus Q|\ge s\) for distinct members. Since both have size \(t\), the other difference is equally large. Denote the family size by \(B_j\). Each unselected set lies within fewer than \(s\) exchanges of a selected one. Hence
\[
 B_j\ge
 \frac{\binom{jt}{t}}{\displaystyle\sum_{i=0}^{s-1}
                 \binom ti\binom{(j-1)t}{i}}
 \ \ge\ \frac{j^t}{s(jt^2)^s}.
\]
For the second inequality, each factor \((jt-i)/(t-i)\) in the numerator is at least \(j\). For the denominator we can simply specify the elements to delete and insert in order. This loses constants but will suffice.

\begin{proposition}
\label{lab:propagate}
For \(0\le j\le H\) there is a coloring on \(\prod_{i=1}^j B_i\) vertices with \(jt\) available colors, no monochromatic triangle and a proper vertex labeling by \([j+1]\) for each individual color graph.
\end{proposition}
\begin{proof}
Begin with a single vertex. At stage \(j\), make one block for every selected missing set \(P\). Inside it copy the coloring at stage \(j-1\), renaming its available colors by a bijection onto \([jt]\setminus P\). For each active color \(a\) write \(\ell_a(u)\in[j]\) for the old proper label of \(u\) in its block.

Order the blocks. For a pair \(P<Q\), fix distinct colors \(a_1,\ldots,a_s\) from \(Q\setminus P\) and distinct colors \(b_1,\ldots,b_s\) from \(P\setminus Q\). Make these choices once for the block pair. For \(u\) in block \(P\) and \(v\) in block \(Q\), form the words
\[
                  x_d=\ell_{a_d}(u),\qquad y_d=\ell_{b_d}(v).
\]
They use symbols in \([H]\). Color \(uv\) by any \(a_d\) with \(x_d=f(y)_d\) or any \(b_d\) with \(y_d=g(x)_d\). A choice exists by the cover property.

A triangle inside a block is safe by induction. Three blocks are safe by alternation. For two blocks, if \(uu'\) has color \(a\) and both edges from \(v\) also have that color, then \(a\) must be active at \(u,u'\). In the displayed ordering it must equal \(a_d\) for a single index \(d\). Both labels equal \(f(y)_d\), contradicting properness. When the doubled block is \(Q\) the identical reasoning uses \(g\). Finally, for each color retain the old labels in active blocks and give every vertex of every missing block label \(j+1\). Every crossing edge of that color has exactly one endpoint with the new label. This restores the invariant.
\end{proof}

If we had chosen the lists of \(a_d,b_d\) independently for every edge, the same color might have used different prediction coordinates at \(u\) and \(u'\). This is a useful stress test for suggested variations. Freeze everything except the two vertices in the active block and ask which quantities really stay fixed.

\subsection{Track the exponent through the reduction}

Assume \(s\log H\le t\le H^D\) for a fixed \(D\) and let \(k_0=Ht\). With \(N=\prod_{j=1}^H B_j\), the packing estimate gives
\[
 \log N\ge t\log(H!)-O_D(Hs\log H)
           \ge k_0(\log H-O_D(1)).
\]
The second step uses \(\log(H!)\ge H\log H-H\). Given large \(k\), take
\[
       H=\left\lfloor c\,k^{1/3}/\log k\right\rfloor,\qquad
       t=\lfloor k/H\rfloor
\]
for a small absolute constant \(c>0\). Lemma~\ref{lab:hat} gives \(s\log H=O(H^2\log^3 H)\), so the choice of \(c\) ensures the lower constraint on \(t\). The upper constraint holds, for example, with \(D=4\). Since \(0\le k-k_0<H\), the loss \(H\log H\) is \(o(k)\). We obtain the Chapter 9 lower bound for a constant \(c'>0\),
\[
                     R_k(3)>\!N\ge
                     (c' k^{1/3}/\log k)^k .
\]
For comparison, at a vertex of a good \(k\)-coloring all neighbors in any one color induce a good coloring using the remaining colors. Thus \(R_k(3)\le 2+k(R_{k-1}(3)-1)\) for \(k\ge2\). Dividing by \(k!\) and summing gives \(R_k(3)=O(k!)\). The two estimates identify the scale of \(\log R_k(3)\) as \(k\log k\), leaving the leading constant open in this argument.

\begin{corollary}[A conditional target for improving the construction]
If for every large \(H\) there are covers of length \(s\le H^{\rho+o(1)}\) for a fixed \(\rho\ge0\), then
\[
           \liminf_{k\to\infty}\frac{\log R_k(3)}{k\log k}
                         \ge \frac{1}{1+\rho}.
\]
\end{corollary}
\begin{proof}
Fix \(\varepsilon>0\) and use \(H=\lfloor k^{1/(1+\rho+\varepsilon)}\rfloor\), \(t=\lfloor k/H\rfloor\). Then \(t\) has order \(H^{\rho+\varepsilon}\) and absorbs \(s\log H\). Apply the preceding estimate and finally let \(\varepsilon\) tend to zero.
\end{proof}

A simple obstruction limits this route. For independent uniform \(x,y\), each of the \(2s\) predictions is correct with probability \(1/H\). A union bound forces \(s\ge H/2\). Even a linear-length cover would therefore give only \(1/2\) as the coefficient certified by this corollary. To get more from the same recipe, one might weaken the requirement that the rule cover all pairs of words. That would require a theorem restricting the tuples of labels that occur simultaneously in the recursive coloring.

There is a more informative obstruction. Allow the two words to have lengths \(a\) and \(b\), respectively. Conditional on the second word, all guesses of the first are fixed, so the probability that they all fail is exactly \((1-1/H)^a\). In the reverse direction the corresponding probability is \((1-1/H)^b\). These failure events must be disjoint for a successful cover. Therefore
\[
                  (1-1/H)^a+(1-1/H)^b\le1 .
\]
In the symmetric case this yields
\[
               s\ge \frac{\log 2}{-\log(1-1/H)}
                         = H\log 2+O(1).
\]
This necessary condition is also useful when the two blocks have different numbers of available predictions. It uses independence of the symbols within one word, conditional on the other word. Assuming independence of the two failure events themselves would falsely rule out every finite cover, including the one constructed above.

\subsection{A second transfer with no loss in the base}

Let \(G_i\) be the graph on the \(N\) vertices carrying color \(i\), and form \(G\) by taking disjoint copies of the complements \(\overline{G_i}\) and adding all edges between different copies. For \(N\ge2\), the independence number of \(G\) is exactly two. Independent sets lie in a single copy and are cliques of the corresponding triangle-free graph, and some color occurs.

Regard adjacency as possible confusion between different symbols in a channel. In the strong product \(G^{\boxtimes k}\) two distinct words are adjacent if every coordinate is equal or adjacent. Give each original vertex \(u\) a word whose \(i\)th coordinate is the copy of \(u\) in \(\overline{G_i}\). For \(u\ne v\), the color of \(uv\) supplies a coordinate where the two symbols are different and nonadjacent. Thus these \(N\) words are independent. The Shannon capacity
\[
             \Theta(G)=\sup_{r\ge1}\alpha(G^{\boxtimes r})^{1/r}
                      \ge N^{1/k}
\]
can be arbitrarily large even at independence number two \cite[Ch.~9, \S1]{L40}. The graph varies with \(k\). The order of the two graph operations is essential, since the original edge must become a nonedge in one coordinate.

A further test is to exclude every monochromatic odd cycle up to a prescribed odd length. The two-block argument above uses a single internal edge. A longer cycle may have a whole path in a block, whose endpoints can share a proper label. This identifies where a direct reuse of the triangle proof would fail. Steiner's Theorem 1.7 gives a superexponential bound for the enlarged family \cite{L61}. The earlier standalone note was withdrawn upon incorporation into this paper \cite{L41}. The later disclosure credits ChatGPT 5.6 Pro for the idea and initial draft of the proof of Theorem 1.7 and describes substantial rewriting and verification by Steiner. Those roles matter when assessing how much of the finished argument came from the model.

\section{Many planar unit distances from a single split prime}
\label{lab:unit}

For \(n\) points in the real plane let \(\nu(n)\) denote the maximum possible number of unordered pairs at distance exactly one. The question is about the multiplicity of a prescribed distance. The near-linear conjecture of Erd\H{o}s predicts \(\nu(n)=n^{1+o(1)}\). The May 2026 OpenAI manuscript gives a fixed \(\delta>0\) and arbitrarily large \(n\) with \(\nu(n)\ge n^{1+\delta}\) \cite[Theorem 1.1]{L34}.

There is unusually helpful evidence for assessing the mathematical content. Alon and eight coauthors published a human-verified reconstruction \cite{L35}. They describe a single initial mathematical generation by an internal model, followed by human interaction to refine the presentation. Sawin records the roles of Lijie Chen in running the model and Mark Sellke and Mehtaab Sawhney in verification \cite{L36}. The lab describes it as a general-purpose reasoning model \cite{L33}. It is safest to retain the designation in the original sources. A later name attached to another set of results need not identify the system used in May.

\subsection{Find a space where many translations are cheap}

Suppose a finite set \(S\) in an additive group contains \(x+u\) for every \(x\) in a large core \(S_0\subset S\) and every \(u\) in a large set \(U\). Suppose an additive map to \(\mathbb C\) is injective on \(S\) and takes every \(u\) to a unit vector. For fixed \(x\) all these endpoints are distinct, since the translated points are distinct in \(S\). Counting the two possible orientations gives
\[
                         \nu(|S|)\ge \tfrac12|S_0||U|.
\]
In a high-dimensional grid, pushing a point one step in many coordinates can lose an exponential fraction of the grid to boundary effects. We need the number of allowed translations to beat the loss. We also need an upper bound on \(|S|\) itself to turn an exponential gain in the dimension into a power gain in the size of the set.

The next argument is a version of the transfer in \cite{L34,L35}. We separate out the tower of number fields as an external input. A field embedding will serve as the injective map to the plane. The other embeddings control how far a translation can move a point inside a finite region.

\begin{proposition}
\label{lab:split}
Suppose there are totally real fields \(F\) of unbounded degree \(d\) such that \(K=F(i)\) has bounded root discriminant and a fixed rational prime \(p\) splits completely in every \(K\). Then for some \(\delta>0\), arbitrarily large planar sets of size \(n\) determine at least \(n^{1+\delta}\) unit distances.
\end{proposition}

\paragraph{The external existence theorem.}
Section 2 of \cite{L35} supplies these fields using a pro-\(2\) tower. To see the role of the hypotheses, impose complete splitting at infinity and at \(101\), and permit ramification at \(3,5,7,11,13,17\). In the construction there, the maximal totally real multiquadratic field for these ramification conditions is
\[
       \mathbb Q(\sqrt5,\sqrt{13},\sqrt{17},\sqrt{21},\sqrt{33}).
\]
The prime \(101\) splits there and in \(\mathbb Q(i)\). For instance \(5,13,17,21,33\) are squares modulo \(101\), and \(101\equiv1\pmod 4\). The splitting relation therefore preserves the generator count detected in the elementary abelian quotient. The cited relation bound gives at most six relations for five generators, with \(6<5^2/4\). The Golod--Shafarevich criterion gives an infinite tower. Ramification at the allowed odd primes is tame, bounding the root discriminants, and adjoining \(i\) preserves a uniform bound. This account specifies where the deep existence input is used. The original manuscript works with a pro-\(3\) construction \cite{L34,L35}.

\begin{proof}[Proof of Proposition~\ref{lab:split}]
Write \(\mathcal O_K\) for the ring of integers, \(\mathcal N\) for absolute ideal norm and a bar for conjugation fixing \(F\) and sending \(i\) to \(-i\). There are \(d\) pairs of conjugate embeddings. Each embedding carries the bar to ordinary complex conjugation because its restriction to \(F\) is real.

\emph{Bound the number of ideal classes.}
Suppose \(|\operatorname{disc} K|^{1/(2d)}\le D\) uniformly. By Minkowski's ideal class bound each ideal class has an integral representative of norm at most
\[
  (4/\pi)^d\frac{(2d)!}{(2d)^{2d}}\sqrt{|\operatorname{disc} K|}
     \le C_0^d,\qquad C_0=(4/\pi)D.
\]
The number of nonzero integral ideals of norm at most \(C_0^d\) is bounded by
\[
     C_0^{2d}\sum_{\mathfrak a\ne0}(\mathcal N\mathfrak a)^{-2}
           =C_0^{2d}\zeta_K(2)\le (C_0\zeta(2))^{2d}.
\]
In the sum the ideals are integral. For the final comparison, at most \(2d\) prime ideals lie over each rational prime \(\ell\), and each of their norms is at least \(\ell\). Comparing Euler factors proves the inequality. Thus a constant \(H\) independent of \(d\) satisfies \(h_K\le H^d\).

\emph{Count directions before paying for denominators.}
The \(2d\) prime ideals over \(p\) occur in conjugate pairs \(P_j,\overline P_j\). Indeed their residue fields are \(\mathbb F_p\), and the two roots of \(X^2+1\) modulo the split prime are distinct and interchanged by the bar. Fix a positive integer \(e\) with \(e+1>H\). Form the ideals
\[
               J=\prod_{j=1}^d P_j^{a_j}\overline P_j^{\,e-a_j},
                        \qquad 0\le a_j\le e .
\]
They are distinct by factorization into prime ideals and satisfy \(J\overline J=(p^e)\). At least \(b^d\) lie in a single ideal class, where \(b=(e+1)/H>1\). Fix one \(J_0\) in that class. For each selected \(J\) choose a generator \(\alpha\) of the principal fractional ideal \(J/J_0\) and put \(u=\alpha/\bar\alpha\). Then
\[
            |\sigma(u)|=1\quad\text{for every embedding }\sigma,
        \qquad (u)=(J/J_0)^2,\qquad p^{2e}u\in\mathcal O_K.
\]
The ideal identity follows because \(\overline J/\overline J_0=J_0/J\). Every prime exponent in \((u)\) is at least \(-2e\) and only primes over \(p\) occur. Distinct \(J\)'s yield distinct ideals \((u)\), hence distinct elements. Write \(U\) for these directions and \(A=p^{2e}\). The constant \(A\) may be very large, but was fixed independently of \(d\).

\emph{Choose the radius after seeing the denominator.}
Take one embedding from each conjugate pair and view \(A^{-1}\mathcal O_K\) inside \(\mathbb C^d\) using these embeddings. Let \(S_R\) be its points in the product of the \(d\) closed disks of radius \(R\) centered at zero. Write \(M(R)=|S_R|\). Two distinct points have maximum-norm separation at least \(1/A\). Otherwise multiplying their difference by \(A\) gives a nonzero algebraic integer whose field norm has absolute value less than one. Packing disjoint products of open disks of radius \(1/(2A)\) around the points and comparing \(2d\)-dimensional volumes gives
\[
                            M(R)\le(1+2AR)^{2d}.
\]
Choose a fixed positive integer \(R\) so large that \(C=(1+2AR)^2<b^{R/2}\). Since \(M(0)=1\),
\[
               \prod_{j=1}^R\frac{M(j)}{M(j-1)}
                      =M(R)\le C^d<b^{dR/2}.
\]
For some \(j\) we have \(M(j)/M(j-1)\le b^{d/2}\). The index may depend on the field.

\emph{Return to the plane.}
Use \(S=S_j\) and \(S_0=S_{j-1}\). Because every conjugate of a direction has modulus one, \(S_0+U\subseteq S\). Projection to the first coordinate is a field embedding on the underlying field and hence injective. Every direction yields a planar unit vector. For \(n=M(j)\) we obtain
\[
      \nu(n)\ge\tfrac12 M(j-1)b^d\ge\tfrac12 n b^{d/2},
                   \qquad b^d\le n\le C^d .
\]
The lower bound on \(n\) follows from \(U\subseteq S_1\). Thus \(n\) tends to infinity, and any fixed \(0<\delta<\log b/(2\log C)\) works for sufficiently large \(d\).
\end{proof}

\subsection{What can be changed without repeating the whole proof?}

The order of choices explains why one split prime suffices. The tower first bounds the class number exponentially. Increasing \(e\) gives a larger exponential base for the directions, at a price in the denominator. Only then do we choose the search interval of radii. Taking a huge denominator that grew with \(d\) would break this last step, since a fixed \(C\) might no longer bound \(n^{1/d}\). Similarly, an arbitrary linear projection of a high-dimensional grid can be injective on its points while distorting all the prescribed lengths. The complex embedding simultaneously supplies both properties.

Three subsequent results suggest different directions for reuse. Sawin quantifies the losses and obtains more than \(n^{1.014}\) unit distances for arbitrarily large \(n\) \cite{L36}. That numerical exponent requires sharper estimates than the ones above. Lee, Pohoata and Zhu ask for robustness under deletion \cite{L38}. In their construction every subset \(T\) of size at least two has some positive distance of ordered multiplicity at least a constant times \(|T|^2/n^{1-\delta}\), where \(n\) is the ambient size. The distance may depend on \(T\). Interchanging these quantifiers would demand that even every two-point subset realize the same distance.

Bloom, Sawin, Schildkraut and Zhelezov use number fields to construct arbitrarily large real sets \(B\) for which both \(|B+B|\) and \(|BB|\) are at most \(|B|^{2-c}\) for an absolute \(c>0\) \cite{L37}. One can see why the geometry suggests this question. In embedding coordinates, addition of two radius-\(R\) elements has radius at most \(2R\), while multiplication has radius at most \(R^2\). But multiplying two elements of \(A^{-1}\mathcal O_K\) introduces \(A^{-2}\mathcal O_K\), and the selected embedding above is complex. A proof for real sumsets and product sets needs fresh control of the field, the ambient region and its multiplicative expansion. Writing down these three obstacles distinguishes an actual transfer from a suggestive analogy.

\section{Where a useful algorithm outlives a faulty estimate}
\label{lab:fp}

A research problem often asks for several things at once. In the First Proof pilot, Problem 10 asked for an efficient preconditioned conjugate gradient method for a tensor fitting problem with missing data. The proposed OpenAI solution gives an instructive example of three separable obligations. One must apply an operator cheaply, solve a well-defined system and justify any claims about convergence. A defect in the third step need not affect the first two. The analysis here concerns the published attempt \cite[Problem 10, equations (95)--(103)]{L12}. The organizers' solution and assessment criteria give an independent comparison \cite[Problem 10]{L14}.

\subsection{Recover the useful calculation first}

Unfold the tensor along one mode into an \(n\times M\) matrix \(T\), putting zeros in the unobserved entries. Let \(N=nM\) and let \(D\) denote the \(N\times N\) diagonal mask of the \(q\) observed positions under column-major vectorization. Assume \(0<q<N\). The design is \(J=Z\otimes K\), where \(Z\in\mathbb R^{M\times r}\) is the columnwise Kronecker product of the fixed factors in the other modes and \(K\in\mathbb R^{n\times n}\) is symmetric positive semidefinite. With regularization parameter \(\lambda>0\), write the equation as
\[
    A\operatorname{vec}(X)=\operatorname{vec}(KTZ),\qquad
    A=J^\top DJ+\lambda(I_r\otimes K),\qquad
    X\in\mathbb R^{n\times r}.
\]
The product \(J\operatorname{vec}(X)\) would materialize \(N\) entries. Isolate one row before doing any large multiplication.

Index the observations by \((i_\ell,j_\ell)\) and write \(z_\ell^\top\) for row \(j_\ell\) of \(Z\). The sampled row of \(J\) is \(z_\ell^\top\otimes e_{i_\ell}^\top K\). Form
\[
        Y=KX,\qquad
        s_\ell=e_{i_\ell}^{\top}Yz_\ell,\qquad
        W=\sum_{\ell=1}^q s_\ell e_{i_\ell}z_\ell^\top .
\]
Transposing the sampled row sends the scalar \(s_\ell\) to
\(\operatorname{vec}(K e_{i_\ell}s_\ell z_\ell^\top)\). Therefore
\[
             A\operatorname{vec}(X)=\operatorname{vec}(KW+\lambda Y).
\]
Replacing \(s_\ell\) by the observed entries of \(T\) in \(W\) gives \(TZ\). The matrix multiplications by a dense \(K\) cost \(O(n^2r)\), and the row operations cost \(O(qr)\) per application after the sampled rows have been prepared. With \(d-1\) fixed factors, generating those rows by componentwise multiplication costs \(O(dqr)\) once and takes \(O(qr)\) storage. This is an arithmetic count. Input storage and reading the factors remain separate expenses.

If \(K\) is singular, adding a positive multiple of the identity to \(K\) changes the specified equation. The attempt mentions restricting to its range. To justify this option, let \(\mathcal V\) consist of vectorized matrices with columns in \(\operatorname{ran} K\). Both terms of \(A\) map into \(\mathcal V\) and annihilate its orthogonal complement. The right side belongs to \(\mathcal V\). On \(\mathcal V\), the regularization term is positive definite, so the restricted system has a unique solution. It is the minimum Euclidean norm solution of the original equation. If \(K=0\), return zero. Otherwise we may perform all subsequent operations on \(\mathcal V\).

\subsection{The mean operator and the actual error}

Write \(\rho=q/N\) and \(\Gamma=Z^\top Z\). Replacing the mask by its mean under uniform sampling gives
\[
               P=\rho\,\Gamma\otimes K^2+\lambda(I_r\otimes K).
\]
The \(a,b\) entry of \(\Gamma\) is a product of inner products of columns \(a,b\) of the individual factors. This follows by summing the product of their entries over all mode indices independently. Thus if the other mode sizes are \(n_j\), forming \(\Gamma\) costs \(O(r^2\sum_j n_j)\) without forming \(Z\). Diagonalize \(\Gamma\) and \(K\), at cost \(O(r^3+n^3)\). For a pair of eigenvalues \(\gamma\ge0\), \(\sigma>0\), inversion of \(P\) in the product basis divides by
\[
                             \rho\gamma\sigma^2+\lambda\sigma.
\]
Transforming an \(n\times r\) matrix to that basis and back costs \(O(n^2r+nr^2)\). This verifies a practical preconditioner and explains its setup cost. The diagonal preconditioner in the organizers' treatment \cite{L14} makes a different tradeoff.

After equation (103) the attempt motivates fast convergence by spectral proximity of the mask to \(\rho I\) for approximately uniform random observations \cite{L12}. For any nontrivial mask of exactly \(q\) observations,
\[
       \|D-\rho I\|_2=\max\{\rho,1-\rho\},\qquad
       \lambda_{\min}(D)=0 .
\]
These identities hold for every sample. Uniform selection gives the correct expectation but no positive relative lower bound for the mask on the full space. The relevant error operator is
\[
             E=P^{-1/2}J^\top(D-\rho I)JP^{-1/2}
                      \quad\text{on }\mathcal V .
\]
Since \(P^{-1/2}AP^{-1/2}=I+E\), a bound \(\|E\|_2\le\eta<1\) places every eigenvalue between \(1-\eta\) and \(1+\eta\). This controls the condition number by \((1+\eta)/(1-\eta)\). No parameter-independent iteration bound follows merely from the inexpensive application of \(P^{-1}\).

\begin{example}[The role of the design]
Take \(K=I_n\), \(r=1\) and \(Z\) the first standard basis vector of \(\mathbb R^M\). Such a vector is itself a product of standard basis vectors. Only the first column of observations contributes. If it contains both observed and unobserved positions, the preconditioned matrix has eigenvalues
\[
              \frac{1+\lambda}{\rho+\lambda}
                   \quad\text{and}\quad\frac{\lambda}{\rho+\lambda}.
\]
Its condition number diverges as \(\lambda\) decreases to zero. Yet this example has only two distinct eigenvalues, so in exact arithmetic conjugate gradients takes at most two iterations. It refutes a uniform conditioning claim. A genuine lower bound on iteration counts would require further work.
\end{example}

\subsection{A replacement estimate with a testable hypothesis}

Here is an elementary sufficient condition derived for this discussion. It is intentionally conservative. Let \(w_i=P^{-1/2}J^\top e_i\) in \(\mathcal V\), for all \(N\) possible observations. These are deterministic when the design and sample size are fixed in advance. Their squared lengths measure the possible effects of individual observations after rescaling.

\begin{proposition}
\label{lab:mask}
For a uniformly chosen subset of exactly \(q\) positions and \(0<\eta<1\),
\[
      \Pr\{\|E\|_2>\eta\}\le
         \frac{\rho(1-\rho)}{\eta^2}\sum_{i=1}^{N}\|w_i\|^4 .
\]
\end{proposition}
\begin{proof}
Let \(\xi_i=D_{ii}\). Then \(E=\sum_i(\xi_i-\rho)w_iw_i^\top\). Each indicator has variance \(\rho(1-\rho)\). The pairwise covariances for distinct indices are equal by symmetry and sum with the variances to zero because the sample size is fixed. Hence each off-diagonal covariance is \(-\rho(1-\rho)/(N-1)\). Expanding the squared Frobenius norm gives
\[
       \mathbb E\|E\|_F^2
            =\sum_{i,j}\operatorname{Cov}(\xi_i,\xi_j)(w_i^\top w_j)^2
            \le\rho(1-\rho)\sum_i\|w_i\|^4.
\]
Apply \(\|E\|_2\le\|E\|_F\) and Markov's inequality.
\end{proof}

For instance let \(h=\dim\mathcal V\). Since \(\rho\sum_i w_iw_i^\top\preceq I\), taking traces gives \(\sum_i\|w_i\|^2\le h/\rho\). If the design guarantees \(\max_i\|w_i\|^2\le Lh/q\), the failure probability is at most \(L(1-\rho)h^2/(q\eta^2)\). This can be useful when the sample is large compared with \(h^2\). In a regime where the right side exceeds one it says nothing. A structure theorem bounding the largest row norm, or a sharper concentration argument, is now a precise target. Computing all \(N\) row norms as part of the proposed solver would undermine its purpose.

\subsection{Keep the grade attached to the submission}

OpenAI's assessment of the pilot identified Problems 4, 5, 6, 9 and 10 as likely correct and withdrew an initially favorable judgment on Problem 2. The team describes selection among attempts and follow-up requests for clarification \cite{L11}. The observations above are a reading of the mathematical argument in Problem 10, independent of any official grade. Aletheia's study used two Gemini variants, a predetermined process for extracting and checking proposals and human review. The reported six successes under the authors' standard include Problem 2, which refers to a different submission. Table 2 distinguishes the two variants and their abstentions \cite{L15}.

A later First Proof exercise makes attribution measurable. In the third batch the organizers report seven correctness passes in ten for GPT-6 Astra and adequate citations in four of ten. The corresponding counts for the multi-model ProofCouncil system were nine and seven \cite{L17}. The public Astra prompt explicitly requested proofs or precise citations of intermediate statements, with web access enabled \cite{L19}. Giving that instruction left a substantial checking task. These are system-level results with different budgets and procedures. They do not isolate the benefit of any one model in the combination.

For a collaborator reading a proposed proof, an effective next request is to identify the smallest proposition whose failure would invalidate the claimed conclusion. In the matrix problem the useful calculation survived because it could be checked one row at a time. The questionable estimate could be localized to a specified norm, and its repair required a hypothesis on a different object. That is also a practical way to report partial progress on an open problem. Preserve the exact identities, name the missing hypothesis, and give an example distinguishing what is already proved from what still needs to be established.

\section{Turning a count of zeros into a matrix inequality}
\label{sys:zeros}

A proposed change of domain is easiest to evaluate by working backwards.
Suppose an analytic estimate were available tomorrow. Which algebraic
inequality would turn it into the desired count? Could a family of objects
with the wrong count satisfy the same estimate? These questions can expose
a missing invariant before one starts the expensive part of a search.

Consider zeros of the Riemann zeta function at heights between \(T\) and
\(2T\). Count the nontrivial zeros with multiplicity, and call the result
\(N\). Two statistics of the same multiset are
\[
 s=\#\{\text{simple zeros on the critical line}\},\qquad
 d=\#\{\text{distinct zeros}\}.
\]
In August 2026 Anthropic announced an improvement in a lower bound for
the proportion on the line \cite{S01}. The stronger formulation in the
technical paper attributed to Claude, Theorem A of \cite{S02}, is
particularly instructive. For a basic choice of test function it gives
\[
 s\ge(2/3-o(1))N,\qquad d\ge(5/6-o(1))N .
\]
Changing the window raises the limiting lower bounds to approximately
\(0.67250\) and \(0.83625\). The paper credits Jarred Sumner with
posing and guiding the investigation, Ralph Furman and Levent
Alp\"oge with a rederivation, and Eric Easley with organizing the
formalization. A proof that every zero lies on the line
would still allow each zero to have multiplicity two. The word
\emph{simple} identifies a separate problem.

\subsection{Which property survives off the line?}

In the explicit formula the spectral coordinate
\(z_\rho=(\rho-1/2)/i\) is real precisely on the critical line. Reflection
\(\rho\mapsto1-\overline\rho\) sends \(z_\rho\) to its complex conjugate.
Evaluate a family of test functions at these coordinates. In a matrix
representing the corresponding Hermitian form, a real coordinate gives
a positive outer product \(muu^*\), with multiplicity \(m\). A pair of
nonreal coordinates gives a contribution of the form
\[
 m(uv^*+vu^*)=
 m\begin{pmatrix}u&v\end{pmatrix}
 \begin{pmatrix}0&1\\1&0\end{pmatrix}
 \begin{pmatrix}u&v\end{pmatrix}^{*}.
\]
The middle matrix has one positive eigenvalue. Its pullback has at most
one. Even if the two evaluation vectors are nearly parallel, or one
vanishes, this upper bound persists.

Write \(n_+(H)\) for the number of positive eigenvalues of a Hermitian
matrix, with multiplicities. The sum of contributions from \(b\) such
pairs satisfies \(n_+\le b\). Indeed, each summand is nonpositive on a
subspace of codimension at most one, and the intersection of these
subspaces has codimension at most \(b\). A positive subspace for the sum
intersects that intersection trivially. Thus an indefinite matrix still
records a useful count. Replacing it by a positive majorant term by term
could alter the second moment that the analytic argument controls.

\begin{lemma}[Rank and positive index]
\label{sys:rank}
Let \(G=P+Q\) be Hermitian, with \(P\) positive semidefinite of rank
\(r\) and \(n_+(Q)\le b\). Then
\[
 r\ \ge\ 4\operatorname{tr}G-2\operatorname{tr}P-4b-\|G\|_{\rm HS}^2 .
\]
\end{lemma}

\begin{proof}
Let \(E\) be the positive spectral subspace of \(Q\), and let
\(F=E+\operatorname{ran}P\). Write \(\Pi\) for orthogonal projection
with the subspace indicated by a subscript. Test \(G\) against
\(H=\Pi_F+\Pi_E\). The eigenvalues of \(H\) are two on \(E\), one on
\(F\cap E^\perp\), and zero on \(F^\perp\). Thus
\(\operatorname{tr}H^2\le4b+r\).
The inclusion of the range of \(P\) gives
\(\operatorname{tr}(HP)\ge\operatorname{tr}P\).
On the positive part of \(Q\), the multiplier is exactly two.
On the negative part, \(H\le2I\) implies that the trace contribution
is at least twice the negative trace. Hence
\(\operatorname{tr}(HQ)\ge2\operatorname{tr}Q\).
Expand \(0\le\|G-H\|_{\rm HS}^2\) and substitute these three inequalities.
\end{proof}

This proof of the estimate in \cite[Lemma 3.2]{S02} also tells us how
to tolerate approximation. If the measured matrix is \(G=P+Q+R\),
the same test gives the displayed lower bound with the extra term
\(-4\|R\|_1\) on its right, where \(\|\cdot\|_1\) is the trace norm.
Indeed the additional trace is
\(2\operatorname{tr}((H-2I)R)\), whose absolute value is at most
\(4\|R\|_1\).
Putting the error directly into \(Q\) could destroy the bound on
\(n_+\). A positive multiple of the identity has full positive index,
however small its trace norm may be.

\subsection{Deriving two statistics from one estimate}

Here is the point at which the finite-dimensional argument has to meet
analytic number theory. Count the multiple points on the line by \(u\)
and the reflected pairs off the line by \(v\). Then
\[
 s+2u+2v\le N,\qquad d=s+u+2v.
\]
The simple points supply \(P\). Each multiple point costs one positive
direction in the rest of the matrix, irrespective of the multiplicity.
The proofs in \cite[Propositions 4.1--4.3 and Theorem 5.7]{S02} use a
slightly enlarged height interval and control the resulting end effects.
After absorbing these errors at scale \(o(N)\), the inputs used in
the calculation are
\begin{align*}
 \operatorname{rank}P&\le s+o(N),&
 \operatorname{tr}P&\le s+o(N),&
 b&\le u+v+o(N),\\
 \operatorname{tr}G&=N+o(N),&
 \|G\|_{\rm HS}^2&=R(\psi)N+o(N),&
 \|R\|_1&=o(N).
\end{align*}
Here \(\psi\) is a window defining the test functions. The scalar
\(R(\psi)\) comes from an unconditional second moment on the prime side
of the explicit formula. Evaluating that moment and controlling the
edges of the interval are substantive analytic inputs.

Substitution in Lemma~\ref{sys:rank} gives
\[
 3s+4(u+v)\ \ge\ (4-R(\psi))N-o(N).
\]
Subtract twice the inequality \(s+2u+2v\le N\) to isolate \(s\).
Subtract it only once to bound \(s+u+v\), a lower bound for \(d\).
This yields
\[
 s\ge(2-R(\psi))N-o(N),\qquad
 d\ge\tfrac12(3-R(\psi))N-o(N).
\]
Putting \(R(\psi)=4/3\) gives the two basic fractions. The second
conclusion illustrates the value of delaying elimination. If one kept
only the final estimate on \(s\), a single point of very large
multiplicity could account for the remaining mass.

\begin{example}[Designing the test before computing the moment]
\label{sys:weights}
In the proof of Lemma~\ref{sys:rank} replace the two nonzero eigenvalues
of \(H\) by \(a\) on \(E\) and \(c\) on \(F\cap E^\perp\), with
\(a\ge c>0\). The same calculation gives
\[
 c^2 r+a^2 b\ge 2a\operatorname{tr}G
     -2(a-c)\operatorname{tr}P-\|G\|_{\rm HS}^2.
\]
For the zero count this implies, up to \(o(N)\),
\[
 \big(c^2+2(a-c)-a^2/2\big)s
 \ge (2a-R(\psi)-a^2/2)N.
\]
The right-hand coefficient is largest at \(a=2\).
With that choice the left coefficient is \(1+(c-1)^2\).
The values \(a=2,c=1\) therefore have an elementary explanation.
This calculation does not optimize the ratio over every possible
test or window. It gives a direct way to find a useful certificate
when a search begins with only an index bound and two moments.
\end{example}

\subsection{From a one-sided prime sum to a zero-free region}

The November work of Alp\"oge with Claude \cite{S03} addresses the
location of every zero for the Riemann zeta function and Dirichlet
\(L\)-functions. Its formal verification record \cite{S04} and
Rubinstein's outline \cite{S05} serve different purposes. The former
documents machine checks and theorem statements. The latter explains
how estimates in arithmetic geometry enter an analytic argument. We
isolate two transitions from the outline.

\paragraph{Recovering a sign.}
Suppose a real error function \(e(y)\) satisfies
\(e(y)\le C y^\beta\) for \(y\ge Y\ge1\). Assume its Mellin transform
\(\Phi(s)=\int_Y^\infty e(y)y^{-s-1}\,dy\), initially absolutely
convergent sufficiently far to the right, continues meromorphically to
\(\operatorname{Re}s>\beta\). Suppose also that its only possible
singularities on the real interval \((\beta,\infty)\) are simple poles
of positive residue. Then \(\Phi\) has no poles in that open half-plane.

To see this, the difference
\[
 F(s)=\frac{C Y^{\beta-s}}{s-\beta}-\Phi(s)
\]
is initially the Mellin transform of a nonnegative function. If its
abscissa of convergence \(\sigma_c\) exceeded \(\beta\), it would have
a singularity at the real point \(\sigma_c\). Here is the elementary
argument. If it were analytic there, choose a real
\(s_0>\sigma_c\) close enough that the Taylor series at \(s_0\)
extends to some \(s_0-h<\sigma_c\), \(h>0\). Its terms at that point
are the integrals of
\[
 (Cy^\beta-e(y))y^{-s_0-1}\frac{(h\log y)^j}{j!}.
\]
Monotone convergence would imply convergence of the defining integral
at \(s_0-h\), a contradiction. By the meromorphic continuation
assumption, the real singularity would be a simple pole of negative
residue for \(F\). This contradicts \(F(s)\ge0\) as \(s\) decreases to
\(\sigma_c\) from the right. Absolute convergence of the nonnegative
transform now gives analyticity throughout the desired half-plane.

The analytic application in \cite[steps 1--4]{S05} has its own
normalization and pole bookkeeping. A weighted sum selects odd powers
of inert primes in a progression. Expanding the selection brings in
quadratic twists, whose zeros enter with the opposite sign. To investigate
one candidate zero, the proof chooses an auxiliary discriminant so the
relevant twists are zero-free in a particular box. This both protects
the residue test on the real axis and prevents cancellation of the
target pole inside the box. Requiring a single discriminant to work
for every height would change the quantifiers and discard much of
the advantage of the density argument.

\paragraph{Producing the one-sided estimate.}
For a positive integer \(A\), divisibility by \(p^{a_p}\) at prescribed
primes implies \(\sum a_p\log p\le\log A\). Rubinstein's steps 5--10
explain a much richer version of this observation. Derivatives at
points with complex multiplication give forced divisibility at inert
primes. A Gaussian norm in which \(z^j\) has squared norm \(j!\)
measures archimedean size. A period comparison is needed even after
the highest-order terms agree. A Gram determinant lets the argument
compare many vectors at once.

A useful model for the last cancellation is
\[
 M+mE(x)-B m^2\le \log D\le M+A x ,
 \qquad E(x)\le Ax/m+Bm .
\]
This schematic calculation assumes \(A,B>0\). With \(m\) near
\(\sqrt{Ax/B}\) it gives \(E(x)=O(\sqrt{x})\).
It explains why the scale of the number of iterated lifts matters,
and why evaluating \(M\) separately can be wasteful. The actual bounds
have weights and further errors. Theorems A--C in the outline supply
the arithmetic comparison. Before applying such a cancellation in
another problem, check positivity of the determinant, identical
normalizations of \(M\), and uniformity of the error estimates for
the growing value of \(m\). An estimate obtained for each fixed \(m\)
with an uncontrolled implicit constant would give no square-root gain.

\subsection{Which theorem did the checks cover?}

Rubinstein \cite{S04} reports checks of the original development on
21 November and of a much shorter version on 26 November. For the
original, all \(175{,}187\) modules compiled and replayed, the five
endpoints had only the three standard axioms in their dependencies,
and an independently written kernel checked their dependency closure.
For the compact version he reports statement comparison and acceptance
by six kernel modes or implementations, and discloses the sandbox
conditions. The two releases count as two opportunities to audit the
same endpoints. An unfinished human-readable exposition is a separate
matter from an open assumption in a machine proof.

Axiom Math's subsequent report \cite[Theorems 1.1, 1.3 and 1.4]{S07}
moves to totally real fields, specified twists and CM fields.
Uniform sign at the real places matters for the finite-order Hecke
characters of Theorem 1.3. For instance, an everywhere even character
leads to a totally real extension, whereas mixed signs can take the
argument outside that class. The change of base field also changes
the arithmetic estimates. The averaged Colmez formula evaluates a
period, and strong Brumer--Stark inputs away from and at \(2\)
control Selmer-group terms. The report specifies that its formalized
deduction takes these three results as inputs. Its contributor record
describes partial human review \cite{S08}. The letters A--C refer to
different statements here and in Rubinstein's outline. When reusing a
formal proof across domains, the first comparison to make is between
the precise imported statements, including the exceptional primes and
the type of character, on the two sides.

\section{Making a nonlinear function into a coordinate}
\label{sys:kls}

The Kannan--Lov\'asz--Simonovits conjecture asks for a dimension-free
bound. In one formulation, every isotropic log-concave probability
measure \(\mu\) on \(\mathbb R^n\) should satisfy
\begin{equation}
\label{sys:poincare}
 \operatorname{Var}_{\mu} f
 \le C_P\int |\nabla f|^2\,d\mu
\end{equation}
with a common finite \(C_P\), for locally Lipschitz functions of finite
energy. Isotropy means mean zero and covariance \(I\). A linear
functional of unit slope has variance and energy both equal to one.
Thus the right scale of a uniform bound is already visible in a
one-dimensional test. What justification could there be for recovering
the general statement from a test involving linear functions?

Two distinct uses of extra dimensions occur in the work on this
problem. Independent copies reduce a curvature cost without reducing
the correlation one wants to bound. One further coordinate then
represents a nonlinear function, at the cost of a small amount of
noise. Both steps use the fact that the desired estimate is uniform in
dimension. We give the calculation because its quantifiers are useful
in other settings.

\subsection{A linear estimate and its exact cost}

For a centered log-concave random vector \(Y\) with positive definite
covariance \(\Sigma\), consider the estimate
\begin{equation}
\label{sys:negative}
 \big|\mathbb E[(\theta\cdot Y)G(Y)]\big|
 \le L\left((\theta^\top\Sigma\theta)
      \mathbb E[\nabla G(Y)^\top\Sigma\nabla G(Y)]\right)^{1/2}.
\end{equation}
The constant \(L\) is to be uniform over dimensions, laws and
directions. Applying the isotropic version to
\(\Sigma^{-1/2}Y\) gives this formula by the chain rule.
Cauchy--Schwarz and a universal Poincar\'e inequality give
\eqref{sys:negative} with \(L=\sqrt{C_P}\).
The converse on smooth, strictly curved examples is a particularly
clean instance of the tensorization and suspension arguments of
Bizeul, Klartag and Lehec \cite[Lemmas 5.1--5.2]{S29}.

\begin{proposition}
\label{sys:suspension}
Suppose \eqref{sys:negative} holds in every dimension for all such
laws and smooth tests of finite second moment and energy.
Let \(X\) have isotropic law with density proportional to \(e^{-V}\),
where \(V\) is twice continuously differentiable and
\(\nabla^2 V\ge\alpha I\) for some \(\alpha>0\).
For any smooth \(f\) with bounded Hessian,
\[
 \operatorname{Var} f(X)\le L^2\mathbb E|\nabla f(X)|^2 .
\]
\end{proposition}

\begin{proof}
A bounded Hessian gives at most quadratic growth. The lower curvature
bound on \(V\) gives Gaussian tail control, so the integrals in the
argument exist. Discard constant functions and center and scale \(f\)
to variance one. Write \(B=\sup_x\|\nabla^2 f(x)\|_{\rm op}\).

First try \(T=f(X)+Z\), with \(Z\) independent and density
\((\lambda/2)e^{-\lambda|z|}\). The density of \((X,T)\) has negative
logarithm, up to a constant,
\[
 V(x)+\lambda|t-f(x)|
 =\max_{\sigma=\pm1}\{V(x)+\sigma\lambda(t-f(x))\}.
\]
Both functions inside the maximum are convex if \(\lambda B\le\alpha\).
Large \(\lambda\) makes the variance \(2/\lambda^2\) of \(Z\) small,
but threatens this condition.

For any fixed \(\lambda>0\), take \(m\) independent copies of \(X\)
and set
\[
 U=(X_1,\ldots,X_m),\qquad
 F(U)=m^{-1/2}\sum_{j=1}^m f(X_j).
\]
The joint potential retains the lower curvature bound \(\alpha I\).
Independence gives \(\mathbb EF=0\) and \(\mathbb EF^2=1\).
The blocks of the Hessian of \(F\) are \(m^{-1/2}\nabla^2 f(X_j)\).
Consequently \(\|\nabla^2 F\|_{\rm op}\le B/\sqrt m\).
Choose \(m\ge1\) with \(\sqrt m\ge\lambda B/\alpha\).

Now \(Y=(U,F(U)+Z)\) is centered and log-concave. The independent
noise gives positive variance in any direction with a nonzero final
coordinate, so the covariance is positive definite. Its upper left
block is \(I\), and its final diagonal entry is \(1+2/\lambda^2\).
Take \(\theta\) to be the final coordinate vector and
\(G(U,t)=F(U)\). The left side of \eqref{sys:negative} is one.
The last component of the gradient is zero, so the off-diagonal
blocks of \(\Sigma\) disappear from the energy. In fact
\[
 \mathbb E[\nabla G^\top\Sigma\nabla G]
 =m^{-1}\sum_{j=1}^m\mathbb E|\nabla f(X_j)|^2
 =\mathbb E|\nabla f(X)|^2.
\]
We obtain \(1\le L^2(1+2/\lambda^2)\mathbb E|\nabla f(X)|^2\).
The right side contains no \(m\). Let \(\lambda\) tend to infinity
and undo the normalization.
\end{proof}

There are three useful tests of this construction. First, replacing
the Laplace noise by Gaussian noise gives a term proportional to
\((t-f(x))^2\) in the potential. Its \(x\)-Hessian contains a multiple
of \(-(t-f(x))\nabla^2 f(x)\). As \(t\) ranges over the real line,
no fixed curvature bound absorbs that term at a point with a nonzero
Hessian. The absolute value in the actual proof is doing geometric
work. Second, using the arithmetic average in place of the normalized
sum would also reduce the variance, changing the signal relative to
the noise. Third, the possibility of taking \(m\) arbitrarily large
depends on uniformity of \(L\). A logarithmic dependence on dimension
would break the final limit.

This proves a transfer on a regular class. The analytic task of
establishing the uniform estimate \eqref{sys:negative} remains outside
the proposition. In \cite{S29} it involves cumulant bounds, a dual
Sobolev norm and localization. The authors credit an AI agent with
many proofs and ideas and identify suspension as a suggestion from the
authors. The small proof above helps distinguish the mathematical
contributions without assigning individual lines of a finished proof
to a model.

\subsection{Changing the measure to access high degrees}

A second route illuminates where the estimates needed for such
transfers come from. In the revised paper of Song and Zhang
\cite[Sections 2 and 4]{S27}, let \(\mu\) initially have compact
support and write
\[
 d\mu_z(x)=\frac{e^{z\cdot x}d\mu(x)}{\int e^{z\cdot y}\,d\mu(y)},
 \qquad F_f(z)=\int f\,d\mu_z .
\]
For integrable \(f\), differentiation at zero gives
\(DF_f(0)=\operatorname{Cov}_\mu(f,X)\), interpreted as a vector.
The \(k\)-th derivative of the normalized exponential at zero is a
symmetric tensor \(A_k^\mu(x)\) of polynomials. Define
\(Q_k^\mu f=\int f A_k^\mu\,d\mu\).
For a centered isotropic law, for instance,
\[
 A_1^\mu(x)=x,\qquad A_2^\mu(x)=xx^\top-I.
\]
Since tilting by \(z\) and then \(w\) is tilting by \(z+w\),
\[
 Q_k^{\mu_z} f=D^kF_f(z),\qquad
 D_z(Q_k^{\mu_z} f)[h]=Q_{k+1}^{\mu_z} f(\,\cdot\,,h).
\]
A derivative with respect to the law has raised the degree of the
quantity available for estimation. Differentiating a polynomial
directly in its argument would lower its degree.

The following duality explains why this is useful. For \(k>0\), every
component of \(A_k^\mu\) has mean zero, by differentiating the integral
of the normalized exponential. With the tensor Hilbert--Schmidt norm,
\[
 \sup_{\|T\|_{\rm HS}=1}
   \operatorname{Var}_\mu\langle T,A_k^\mu\rangle
 =
 \sup_{\operatorname{Var}_\mu f=1}\|Q_k^\mu f\|_{\rm HS}^2 .
\]
Indeed both sides are the supremum over \(T,f\) of
\(|\int f\langle T,A_k^\mu\rangle\,d\mu|^2\).
For fixed \(T\) equality follows from Cauchy--Schwarz by choosing
\(f\) proportional to the centered polynomial whenever it is nonzero.
For fixed \(f\) it follows from finite-dimensional duality. A bound
on random fluctuations of the pairing now has a route back to a
deterministic inequality for polynomials.

\paragraph{The two quantities needed for induction.}
Song and Zhang use stochastic localization with noise scaled by the
inverse square root of the evolving covariance. In their notation
\(G_k(0)\) is the initial squared norm for a normalized test,
\(I_j\) integrates the expected squared norm of the corresponding
normalized pairing along the process, and \(K_j\) is a supremum of
initial squared norms. The differentiation identity above explains
the appearance of degree \(k+1\) in the noise term. Its quadratic
variation supplies a nonnegative contribution. Controlling the drift,
changes of covariance and the terminal term is the further content of
the stochastic argument.

To see how the signs are used, equation (6) of \cite{S27} has the form
\[
 G_k(0)+\tfrac12 I_{k+1}
 \le (12k^2+k)I_k
   +2\sqrt{I_k}\sum_{a=2}^{k-1}\binom{k}{a}\sqrt{K_a I_{k-a+1}}
   +2\sqrt{K_k I_k}.
\]
Suppose \(I_j\le J_j\) is already known up to \(k\), and \(K_a\)
is controlled up to \(k-1\). Bound the first two terms on the right
by \(B_k\). Dropping the integrated term on the left and taking a
supremum gives
\[
 K_k\le B_k+2\sqrt{K_k J_k},
 \qquad
 \sqrt{K_k}\le\sqrt{J_k}+\sqrt{J_k+B_k}.
\]
This manipulation needs prior finiteness of the supremum in fixed
dimension. The proof of Lemma 4.20 invokes Lemma 4.10 for exactly
this purpose. With the new estimate inserted, drop \(G_k(0)\)
instead to control \(I_{k+1}\). The resulting bounds advance two
interdependent estimates by one degree.

Merely showing that each fixed degree has some finite constant
would leave the next transfer unjustified. The factor
\(\binom{k}{a}\) suggests dividing by factorials, since
\(\binom{k}{a}a!(k-a)!=k!\).
The precise induction, including the extra offset of one in the
integrated term, yields \(\sqrt{K_k}/k!\le16^k/(8k)\) for \(k\ge2\).
The curvature argument in Sections 5--6 of \cite{S27} uses the
growth rate. For a regular isotropic law with lower curvature \(a>0\)
the final estimate reads
\[
 C_P(\mu)\le 2^{85}\max\{1,a^{-1/(d+1)}\}
 \qquad(d\ge2\ \text{dyadic}).
\]
First let \(d\) grow for fixed \(a\). The bound becomes independent of
curvature. The approximation argument can then remove regularity.
Reversing these limits would permit an unbounded right side.

\subsection{Priority when several proofs share an intermediate result}

Letwin's July result \cite{S23} gave a dimension-free quadratic-form
estimate and a global bound \(O((\log n)^{1/4})\) for the KLS constant.
The 1 October version of Song and Zhang \cite{S24} obtained
\(O(4^{\log^*(n+2)})\). This still grows. Their 4 October revision
\cite{S25} closed the estimate. Microsoft Research describes a
human-directed search over more than a hundred candidates and
repeated refinement with summable losses \cite{S22}. The detailed
theorem in that revision is numbered 9.1. The calculation above uses
the 27 November revision, whose endpoint is Theorem 6.1.

The public timestamps put the first dimension-free submission of
Bizeul, Klartag and Lehec at 19:30 UTC on 4 October and the second
Song--Zhang submission at 21:21 UTC the same day
\cite{S28,S26}. The former credits the earlier Song--Zhang criterion.
Balasubramanian and Kasiviswanathan posted another proof on 6 October
and discuss concurrency in their November revision \cite{S30,S31}.
Their route uses estimates for repeated integration and transfers those
estimates to polynomial norms. The December revision of Bizeul,
Klartag and Lehec \cite{S29} records its own dependence on the prior
ideas. Submission times cannot tell us when each argument was found.
A useful account tracks the first quantitative improvement, the
criterion that others could reuse, and the separate proofs of the
uniform endpoint. Counting only the final theorem loses the very step
that enabled several groups to proceed at once.

\section{Finding a tractable sufficient condition}
\label{sys:sufficient}

It is tempting to demand an equivalence at every step of a reduction.
An existence proof can afford to discard candidates. An upper bound on
the number of possibilities can afford to introduce extra ones. The
direction of implication decides which simplifications are safe.
The following examples work out both possibilities and a third one,
where a universal assertion is attacked through the properties it
would force on quotients.

\subsection{Factorial divisibility through the digits of one integer}

Sothanaphan's account \cite{S33} of Erd\H{o}s problem 728 credits
Kevin Barreto's use of GPT-5.2 Pro and Harmonic's Aristotle. The
mathematical proof can be studied separately from the history of the
formal artifact. Aristotle's technical report \cite{S32} describes
informal lemma generation and Lean search. Here one can identify a
particularly effective intermediate lemma and verify it with
elementary estimates. We give a direct proof using the carry strategy
of \cite{S33}.

\begin{proposition}[Logarithmic gap, {\cite[Theorem 1]{S33}}]
\label{sys:factorials}
Fix \(0<C_1<C_2\) and \(0<\varepsilon<1/2\). There are infinitely
many triples of positive integers \(a,b,n\) satisfying
\[
 \varepsilon n\le a,b\le(1-\varepsilon)n,\qquad
 a!\,b!\mid n!\,(a+b-n)!,
 \qquad C_1\log n<a+b-n<C_2\log n .
\]
\end{proposition}

\begin{proof}
Choose \(C\) strictly between \(C_1\) and \(C_2\). For a large integer
\(M\), put \(k=\lfloor C\log M\rfloor\) and seek
\(M\le m<2M\). The choices
\[
 n=2m,\qquad a=m+k,\qquad b=m
\]
satisfy the size restrictions for all sufficiently large \(M\), since
\(\log n=\log M+O(1)\) uniformly in this range and \(k/m=o(1)\).
The quotient to be made integral is
\[
 \frac{(2m)!k!}{(m+k)!m!}
 =\binom{2m}{m}\bigg/\binom{m+k}{k}.
\]

For each prime \(p\), let \(V_p=\max_{1\le i\le k}v_p(m+i)\).
The valuation of the denominator in the last expression is
\[
 \sum_{j\ge1}\left(
 \left\lfloor\frac{m+k}{p^j}\right\rfloor
 -\left\lfloor\frac m{p^j}\right\rfloor
 -\left\lfloor\frac k{p^j}\right\rfloor\right).
\]
Each summand is zero or one. A one requires a multiple of \(p^j\)
in \((m,m+k]\). Thus the sum is at most \(V_p\).
For the numerator the same formula counts levels \(j\ge1\) with
\(m\bmod p^j\ge p^j/2\), precisely the carries across the corresponding
positions on doubling \(m\) in base \(p\). Denote this count by
\(\kappa_p\).

For \(p>2k\) choose \(i\) attaining \(V_p\). At every level
\(1\le j\le V_p\) the residue of \(m\) is \(p^j-i>p^j/2\).
All these levels give carries. Only \(p\le2k\) require a choice of
\(m\).

Fix one such prime. Let
\[
 J=\left\lfloor\frac{\log M}{2\log p}\right\rfloor,\qquad
 q=p^J,\qquad h=\lfloor J/6\rfloor .
\]
These quantities depend on \(p\). Uniformly in the primes under
consideration, \(J\) tends to infinity. Over a full system of residues
modulo \(q\), the \(J\) low digits are independent and uniform.
A digit at least \(\lceil p/2\rceil\) forces a carry out of its
position regardless of the incoming carry. Each digit qualifies with
probability at least \(1/3\), including at \(p=2\). If \(X\) counts
the qualifying digits, then
\[
 \mathbb E\,2^{-X}\le(5/6)^J,\qquad
 \mathbb P(X\le h)\le \big(2^{1/6}5/6\big)^J.
\]
The last base \(\eta=2^{1/6}5/6\) is strictly less than one.
Each residue occurs at most \(M/q+1\) times in our interval.
The fraction with fewer than \(h\) carries is consequently at most
\((1+q/M)\eta^J\).

For each \(1\le i\le k\) the condition \(p^{h+1}\mid m+i\)
specifies a single residue. The fraction with \(V_p>h\) is at most
\(k(p^{-h-1}+1/M)\). Since \(p^J>\sqrt M/p\), we have
\[
 p^{-h-1}\le p^{-J/6}<p^{1/6}M^{-1/12}.
\]
Writing \(J_*=\lfloor\log M/(2\log(2k))\rfloor\), the fraction of
all candidates excluded by any small prime is bounded above by
\[
 2k\left[(1+M^{-1/2})\eta^{J_*}
       +k\left((2k)^{1/6}M^{-1/12}+M^{-1}\right)\right].
\]
This tends to zero, since \(k=O(\log M)\) and \(J_*\) grows faster
than \(\log\log M\). There is therefore an \(m\) for which
\(\kappa_p\ge V_p\) for every prime. Letting \(M\) tend to infinity
gives unbounded \(n\).
\end{proof}

Two checks on the direction of the reduction are worthwhile. When
\(m=2,k=2,p=2\), the valuation of \(\binom{m+k}{k}=6\) is one
and \(V_2=2\). Thus the sufficient valuation bound can be strict.
Also, independence was used only among the digits for a single
prime in a complete residue system. The estimates for distinct
primes were combined by a union bound. Requiring joint uniformity
modulo the product of their powers would demand much longer intervals.
A useful habit when constructing a witness subject to many constraints
is to label the precise place where independence is used and compute
the size of its sample space.

\subsection{Plane lines and the price of allowing extra designs}

Let \(P\) be a set of \(n\) points of the real plane. Record the set
\(A(P)\) of sizes at least two of intersections of \(P\) with lines.
There may be many lines with a given size. Their frequency is discarded.
Let \(F(n)\) count the possible sets \(A(P)\).

A note by Ducay \cite{S53,S54} reports drafting assistance from a
locally hosted Qwen model. Its main reduction is an especially short
example of a useful literature search. Take one block for each line
determined by a pair of points, consisting of all the points on it.
Every pair lies in exactly one block. This is the defining property of
a pairwise balanced design. Its set of block sizes is precisely
\(A(P)\). Colbourn, Phelps and R\"odl \cite[Theorem 2.4]{S55} proved
in 1984 that the number \(g(n)\) of possible block-size sets of
such designs satisfies \(g(n)\le\exp(C\sqrt n)\). Consequently
\(F(n)\le\exp(C\sqrt n)\).

The direction \(F(n)\le g(n)\) is automatic. Reversing it would
require a geometric realization theorem. One can instead construct
a lower bound in the original domain. We give a direct argument to
make the independence of the choices explicit.

\begin{lemma}
For all sufficiently large \(n\),
\(F(n)\ge 2^{\lfloor\sqrt n\rfloor-2}\).
\end{lemma}

\begin{proof}
Put \(r=\lfloor\sqrt n\rfloor\) and choose any subset
\(S\subseteq\{3,\ldots,r\}\). Allocate one distinct parallel line
to each \(s\in S\) and put \(s\) points on it. Insert the points
successively. On the intended line exclude the previous points and
intersections with all lines determined by previous pairs, except
the intended line itself. Only finitely many locations are forbidden.
Thus any triple on a common line lies on one of the appointed lines.
The number allocated is at most \(r(r+1)/2\), leaving at least two
points for large \(n\). Add the remaining points one at a time outside
all appointed lines and all earlier pair lines. This is possible
because a finite union of lines cannot cover the plane. The final
two points determine an ordinary line, and the set of multiplicities
is exactly \(S\cup\{2\}\).
\end{proof}

In this example even a correct proof should trigger a priority check.
An independent index \cite{S56} reports that the problem was listed
as proved in 2025, before the 2026 deposit. That index alone does
not establish original authorship. The 1984 input and the direction of
the implication are verifiable directly. The note documents a use of
Qwen, while any claim about a first discovery by the model developer
would require separate evidence.

\subsection{Reading a partition index from a polynomial degree}

The preceding examples changed the class of objects being counted.
Sometimes one can change the observable itself. The partition function
\(p(n)\) is an integer, and its parity is a bit. Given a rule for
calculating that bit at a particular index one could simply test
indices in turn. A more informative question asks for the first
index with each parity in a specified family, using only data attached
to that family.

Ono's 15 December preprint \cite[Theorem 1]{S20} answers this question
for an arithmetic family. We discuss the prime case. Choose a prime
\(D\equiv23\pmod{24}\) and let \(m\) run through the positive integers
coprime to six. Then \(m^2\equiv1\pmod{24}\), so
\[
 N_D(m)=\frac{Dm^2+1}{24}
\]
is an integer. Let \(C_D\) be the Hilbert class polynomial of
discriminant \(-D\) reduced modulo two and \(h\) its degree. In
\(\mathbb F_2[X]\) form
\begin{align*}
 V(X)&=X^h C_D((X+1)^4/X),&
 V^\vee(X)&=X^{4h}V(1/X),\\
 G(X)&=\gcd(V,V^\vee),&
 L(X)&=XG'(X).
\end{align*}
The polynomial \(L\) retains exactly the odd powers of \(G\), because
formal differentiation multiplies a coefficient by its exponent.
The theorem gives the least multipliers for an odd and an even
partition value respectively as
\[
 m_{\rm o}=2h-\deg L,\qquad
 m_{\rm e}=2h+1-\deg\big((X+1)L+G\big).
\]
The bridge from \(p\) to these formulas is substantial. Sections 2
and 3 of \cite{S20} use cyclic \(3\)-isogenies to recover the mod-two
class polynomial needed for the trace formulas of Lee and Zamorzaev,
then represent two Lambert series in the same modular coordinate.
The advantage of the final representation is that the first surviving
term can be extracted by degrees. The two degree computations may
behave quite differently because cancellation in the second one
changes the leading term.

For example, \(C_{23}=X^3+X+1\). Put \(A=(X+1)^4=X^4+1\).
Then
\[
 V=A^3+X^2A+X^3
   =(1+X+\cdots+X^6)(1+X+X^2+X^5+X^6).
\]
To certify the greatest common divisor, call the second factor \(B\).
The first factor is reciprocal, whereas
\(B+X^6 B(1/X)=X^2(X+1)^2\).
Neither zero nor one is a root of \(B\), so \(B\) and its reciprocal
are coprime. It follows that \(G=1+X+\cdots+X^6\). Thus
\[
 L=X+X^3+X^5,\qquad (X+1)L+G=1 .
\]
The multipliers are \(1\) and \(7\), giving indices \(1\) and \(47\).
If the degree of the sum had been replaced by the larger of the two
degrees before addition, the predicted even multiplier would have
been one as well.

As the prime varies, two selected indices coming from distinct primes
cannot coincide. The square-free part of \(24N_D(m)-1\) recovers
\(D\). Consequently the infinitely many primes in this progression
give two infinite sets of prescribed parity. To list all the selected
indices up to \(Y\), one need consider only \(D\le24Y-1\).
This last bound is what makes sorting an infinite family effective.
It gives no estimate for the relative density of the two parities.

The provenance of such a reduction also matters. Axiom Math indexes
this paper and a formal artifact \cite{S21}. The preprint names Ono.
A listing of an associated verification artifact by itself cannot
identify who first found the polynomial transformation.

\subsection{A local ring whose quotient reveals the obstruction}

The problem attributed to D.\ D.\ Anderson in the report of Ju and
collaborators \cite[Section 4]{S45} asks whether weak
quasi-completeness forces quasi-completeness for a Noetherian local
ring \((A,\mathfrak m)\). For decreasing ideals \(I_j\), the full
property requires that for every \(k\ge1\) some \(j\) satisfy
\[
 I_j\subseteq\bigcap_{\ell\ge1}I_\ell+\mathfrak m^k.
\]
The weak property tests only sequences with zero intersection.

Suppose \(A\) has the full property. For a quotient map
\(\pi:A\to A/J\), pull a decreasing sequence of quotient ideals
back under \(\pi\). Inverse images commute with intersections, and
\(\pi(\mathfrak m^k)=\pi(\mathfrak m)^k\). Applying the full property
upstairs and projecting proves it in \(A/J\). The same reasoning
for the weak property breaks at a specific point. The lifted
intersection can be \(J\). A weakly quasi-complete ring admitting a
quotient that fails even the weak property would therefore settle
the question negatively.

The key change of domain in \cite[Appendix A]{S45} is to search among
\emph{completions}. Two criteria quoted there as Cited Results 7
and 8 explain what to request. By Farley's criterion for a Noetherian
local domain, the weak property holds when every nonzero prime of
\(\widehat A\) contracts nontrivially to \(A\), and conversely.
In dimension one, Anderson's criterion identifies the weak property
for a local domain with its completion being a domain. The target
is thus a completion with a good generic fiber and a bad quotient.

Consider
\[
 T=\mathbb C[[x,y,z]]/(x^2-yz),\qquad Q=(x,y)T .
\]
The first ring is a complete two-dimensional Cohen--Macaulay local
domain. For a direct check of the domain assertion map \(y,z,x\)
to \(u^2,v^2,uv\) in \(\mathbb C[[u,v]]\). Reduction by the monic
relation writes every class as \(f(y,z)+xg(y,z)\). In its image the
two summands have disjoint exponent parities, and each vanishes only
when its coefficient series is zero. The dimension and depth assertions
also follow from the hypersurface presentation. The quotient by
\(Q\) is \(\mathbb C[[z]]\), so \(Q\) has height one. If
\(\mathfrak n\) denotes the maximal ideal of \(T\), the classes of
\(x,y\) in \(\mathfrak n/\mathfrak n^2\) are independent because the
relation is quadratic. A principal proper ideal has image of dimension
at most one. Thus \(Q\) is nonprincipal.

At this stage one needs a realization theorem with control over
contraction. Jensen's Corollary 2.4, reproduced as Cited Result 11
in the proof of Lemma 10 of \cite{S45}, produces a local unique
factorization domain \(A\) with completion \(T\) and generic formal
fiber local with maximal ideal zero. To check this application, take
the prescribed prime to be zero. The ring and its residue field have
the same cardinality, since a series is specified by countably many
complex coefficients. The depth is two, the zero prime is nonmaximal
and contains every associated prime, and its intersection with the
prime subring is zero. The extra restriction on primes of height
greater than their local depth one is vacuous by the Cohen--Macaulay
property.

Now \(A\) is weakly quasi-complete. The prime \(Q\) contracts to
a nonzero prime \(\mathfrak q\) of \(A\). Flatness and going down
give \(\operatorname{ht}\mathfrak q\le1\), so
\(\mathfrak q=(a)\) for a prime element \(a\).
If \(aT\) were prime, the inclusions \(0\subsetneq aT\subseteq Q\)
would force \(aT=Q\), contradicting nonprincipality. Hence
\[
 \widehat{A/(a)}\simeq T/aT
\]
has zero divisors. The quotient \(A/(a)\) is a one-dimensional local
domain, so Anderson's criterion shows that the weak property fails
there. This is the required obstruction.

The report credits the Rethlas agent and Matlas retrieval system
with locating the relevant completion theory and Archon with formal
verification. It describes model use across providers, including
GPT-5.4, and acknowledges human provision of otherwise inaccessible
literature. The reusable search step was to ask for a ring with a
prescribed completion and a prescribed generic formal fiber. A search
over sequences of ideals alone would have supplied very few of those
keywords. This is a practical reason to derive the desired intermediate
statement before searching by topic.

\section{Testing a proof as it moves between representations}
\label{sys:testing}

Formalization creates a second mathematical object. It contains a
statement with explicit definitions, a proof, and a list of
dependencies. The original object may be a theorem in a paper,
a research question, or an informal claim about a whole class of
examples. A useful audit can fail at the correspondence between those
two objects even when the proof checker succeeds. It can also reveal
mathematics that is genuinely missing from an existing proof.

\subsection{Check closure under the operation used in the proof}

Axiom Math's October report on formalizing the classification of
finite simple groups \cite{S13} describes deviations from the published
arguments. A particularly useful example has its own mathematical
report \cite{S14}. Theorem 1.2 there concerns a nonabelian simple
group under the inductive \(K\)-proper hypothesis. It says that a
nontrivial normal subgroup of odd order in the centralizer of some
involution forces odd Lie type or an alternating group \(A_{4a+3}\)
with \(a>0\). Its use in a minimal-counterexample argument is clear.
The inductive hypothesis holds for the smaller groups in question,
so a smallest simple group outside the proposed classification must
have trivial odd core in every involution centralizer.

Why would a normal odd subgroup arise in a centralizer of a simple
group? In \(A_7\) take \(t=(12)(34)\). Every element commuting with
\(t\) preserves its fixed set \(\{5,6,7\}\). It therefore normalizes
the cyclic group generated by \((567)\). The odd normal subgroup lives
in the centralizer, exactly where the theorem requires it. An argument
using simplicity of \(A_7\) to rule it out would be applying the
normality assertion to the wrong ambient group.

A subtler problem arises when one passes from a simple group in an
allowed family to a component of a centralizer. We spell out the
calculation of \cite[Proposition 1.7]{S14}. For an odd prime power
\(r\ge5\), put \(k=\mathbb F_r,\ K=\mathbb F_{r^2}\), and let
\(\sigma\) act on matrix entries by the \(r\)-power map. In
\(\mathrm{PGL}_2(K)\), a fixed projective class satisfies
\(A^\sigma=\lambda A\). Divide the matrix by any nonzero entry \(a\).
Since \(a^\sigma=\lambda a\), the resulting matrix is defined over
\(k\). Conversely all such matrices define fixed classes. Moreover,
if \(g\) generates \(K^\times\), the subgroup \(k^\times\) is generated
by \(g^{r+1}\). Its elements are squares in \(K^\times\). Hence any
invertible matrix over \(k\) can be scaled over \(K\) to determinant
one. We have proved
\[
 C_{\mathrm{PSL}_2(r^2)}(\sigma)\simeq \mathrm{PGL}_2(r).
\]
Its simple normal subgroup \(\mathrm{PSL}_2(r)\) has index two.
At \(r=7\) the starting group at \(49\) belongs to the family used
in the disputed step. The component at \(7\) is excluded because
\(7\) is a Mersenne prime.

The change from \(r^2\) to \(r\) is small in notation and decisive
for the induction. Remark 1.8 in \cite{S14} confines the failure to a
closure assertion used in Walter's argument. It leaves the proposition
that argument was supporting and the Unbalanced Group Theorem intact.
The authors give an alternative route using maximal \(2\)-components.
When an inductive proof appeals to an earlier lemma for an object
built by a closure operation, one should test membership after
\emph{each} operation. In this case testing only that the centralizer
is a familiar group would miss the issue.

\subsection{Check the category of the conclusion}

Anosov diffeomorphisms have a splitting into contracting and expanding
directions. In the holomorphic setting the dimensions in this
splitting are complex dimensions. Jiesong Zhang \cite{S42} proves a
classification for a compact connected complex manifold when one
invariant bundle has complex rank one. Inverting the map interchanges
the bundles. In complex dimension three, a nontrivial splitting has
ranks one and two, so the result applies. A split into two rank-two
bundles in dimension four escapes the argument. A complex line has
real dimension two, so one also cannot appeal directly to a theorem
whose hypothesis is real codimension one.

The mathematical structure is unusually transparent when the
intermediate statements are read in dependency order. Theorem 1.1
gives a topological torus and a topological conjugacy. Theorem 1.3
supplies holomorphicity of both invariant distributions. Theorem 1.2
uses these conclusions to identify the complex torus and obtain a
biholomorphic conjugacy. On the universal cover, the latter argument
decomposes deck transformations into stable and unstable parts.
A topological classification alone would still leave the complex
structure to determine.

One can test the strength of the middle statement directly against
Section 5 of the same paper. It gives a higher-codimension example
where both invariant distributions are smooth but fail to be
holomorphic. Thus improving a regularity estimate up to smoothness
would still leave an actual obstruction to that route in higher
codimension. The example says less about other possible approaches
to Ghys's general conjecture.

The declaration in Zhang's paper and the account by Shanghai AI
Laboratory \cite{S42,S44} distinguish iterative work with Intern-S2
from formalization by the Peking University team using SHEAF. The
paper names Jiedong Jiang and Bin Wu for formalization and human
checking of the final theorem. Its statement about the formalized
results explicitly covers Theorem A, Theorems 1.1--1.3 and the cited
Ghys inputs used in the paper. Including the example from Section 5
in that list would require further evidence.

A similar care with the domain is necessary for the Nankai
University and ByteDance Seed collaboration \cite{S46}. The September
announcement identifies the three-dimensional \emph{sticky} Kakeya
theorem. Wang and Zahl \cite{S47} obtain full Hausdorff and Minkowski
dimension for sets with the additional multiscale structure of that
theorem. An application to arbitrary Kakeya sets requires a further
argument removing that restriction. The identification of a major
input is useful in its own right, particularly when deciding which
piece of an existing proof to reuse.

\subsection{Check the exact inequality and its quantifiers}

\paragraph{A stronger constant in a newer version.}
For a graph \(G\), the cochromatic number \(\zeta(G)\) is the minimum
number of parts in a partition into independent sets or cliques.
For \(G_n\sim G(n,1/2)\), Petkov's November deposit \cite{S34} gives
a lower bound
\[
 \chi(G_n)-\zeta(G_n)\ge 0.063\,n/(\log n)^3
\]
with summable failure probabilities. The contributor specifies that
the formal development covers an earlier result with coefficient
\(((\log2)^2/4)\log(200/153)\), about \(0.032\). A larger coefficient
strengthens a lower bound, so the earlier verification does not extend
by monotonicity.

There is, however, an implication available free of any model of
dependence. If \(E_n\) is failure of the stated bound, then under
any coupling
\[
 \mathbb P\Big(\bigcup_{n\ge m}E_n\Big)
 \le\sum_{n\ge m}\mathbb P(E_n)\longrightarrow0 .
\]
The estimate therefore holds eventually almost surely under every
coupling. If the input had said only that the failure probability
tends to zero, this inference would be unjustified. Separating these
two questions permits a reviewer to accept the probabilistic transfer
while declining to transfer a verification claim between constants.

\paragraph{A bounded interval behind a universal question.}
For the divisor-count function \(\tau\), Erd\H{o}s problem 647 asks
about \(n>24\) with
\(\max_{m<n}(m+\tau(m))\le n+2\), where \(m\) ranges over positive
integers. A single witness \(m\) excludes the interval
\[
 m+1\le n\le m+\tau(m)-3 .
\]
The subtraction of three follows from the strict inequality required
to refute the condition. Mian and Siddique \cite[Theorem 1.1]{S57}
report checking a chain of \(6{,}685{,}922\) factorization witnesses
up to \(10^9\). Their account includes Claude assistance, independent
checks and a description of an asymptotic gap in an earlier withdrawn
claim. Once each witness has a certified divisor lower bound, the
remaining finite task is interval coverage. For an unbounded theorem
one would additionally need a mechanism that keeps extending the
covered interval. An exhaustive list cannot supply that mechanism
on its own.

\paragraph{A numerical constant suggested by a simulation.}
Coste \cite{S40} credits Grok 4.7 with implementing numerical
experiments and contributing to a mixed-model formal development.
The proof ideas, numerical design and implementation have separate
credits. Theorems 1.1 and 1.2 of the paper linked there bound a
Wasserstein distance on continuous paths at order
\((\log n)^{-1/2}\) almost surely for each fixed \(p\ge1\).
In the diffusion case the empirical measure used is
\[
 \frac{\sum_{j=1}^n Z_j\delta_{W_j}}{\sum_{j=1}^n Z_j},
\]
where \(W_j\) are Brownian samples and \(Z_j\) the corresponding
Girsanov weights under the stated drift assumptions.
The denominator enforces unit mass for each realization. The identity
\(\mathbb E[Z_j\varphi(W_j)]=\int\varphi\,dQ\) identifies the target
diffusion law \(Q\). Obtaining the metric rate is an additional
argument, and the upper and lower constants still differ by a factor
of four. The simulations concern a proposed limit beyond these bounds.

\subsection{What a search score can certify}

Separate the question of finding a candidate from the question of
checking a given candidate. DeepSeek-Prover-V2 \cite{S49} reports
MiniF2F-test success rates of \(82.4\%\) with 32 samples and
\(88.9\%\) with \(8{,}192\). A budget increase by a factor of 256
added 6.5 percentage points on that evaluation. Even if samples
were independent on a given problem with success probability \(p_i\),
the average success probability over \(m\) problems at budget \(k\)
would be
\[
 \frac1m\sum_{i=1}^m\big(1-(1-p_i)^k\big).
\]
For \(k>1\) the summand is concave in \(p_i\). Substituting a
single average probability generally overestimates coverage. The
observed rates alone supply neither the distribution of difficulties
nor the independence assumption.

DeepSeekMath-V2 \cite[Section 2.1.2]{S50} trains a second evaluator
to examine the quality of the first verifier's analysis. This can
help identify an unsupported inference in prose. The two evaluators
may share a misconception. To test a suspected error, isolate the
contested implication and seek a counterexample satisfying precisely
its hypotheses. The centralizer calculation above illustrates the
kind of short mathematical evidence that can resolve such a dispute.

\subsection{A compact audit for reuse}

Meta's AutoformBot paper \cite{S38} describes matching informal
targets with formal declarations and evaluating faithfulness
separately from mechanical acceptance. Its concern about inadvertently
introducing a hypothesis through a typeclass is relevant to any long
chain of reductions. A condition that is obvious at the beginning
of a proof can become false after taking a quotient or changing
the field. The preceding examples suggest the following order for
an audit, complementing the account in \cite{S12}.

\begin{enumerate}
\item Write the desired conclusion with its domain, constants and
quantifier order. Record whether the estimate is uniform in every
parameter that will later tend to infinity.
\item For each transformation give the actual implication. Try one
case in which the reverse implication fails. The strict valuation
bound in Proposition~\ref{sys:factorials} and the enlarged family of
designs show why failure of a converse can be harmless.
\item Identify every external theorem and reconstruct its hypotheses
on the transformed object. Test fields, primes, connectedness,
regularity and the ambient category before counting the result as an
available input.
\item Match the formal endpoint to a dated statement. Inspect the
definitions and axiom dependencies, then seek a reproducible build
and a separate check of the proof object. Give changes of constants
and newly imported inputs their own entries.
\item Attribute problem selection, mathematical discovery,
implementation, checking and exposition separately. A single project
can contain contributions from multiple systems and mathematicians,
and one mathematical discovery can underlie several verified versions.
\end{enumerate}

These tests can also direct further research. In the factorial example,
the only costly estimates concern small primes. In the suspension
argument, dimension uniformity is what makes a nonlinear coordinate
affordable. In the field-extension example, the remaining work for a
formal proof from foundations is concentrated in identifiable imported
results. Writing out the implication that still needs proof often gives
a much smaller and more precise search problem than the original
question.

\section{Measuring a change in mathematical practice}\label{sec:study}

A mathematician who previously spent days looking for a useful
representation can now request many candidate ones before lunch.
A reader still has to establish that the successful representation
expresses the right problem. A sensible unit of observation is a
\emph{checked implication} with a known dependency and a possible
second use. Here are ways to measure what changes under this view.

\subsection{Separate construction, checking and interpretation}

Long before language models, extensive division of mathematical work
appeared in the collaborative development of sieve weights
\cite{Poly}, the search and certificate for Boolean Pythagorean
triples \cite{Triples} and the formal proof of the Kepler conjecture
\cite{Kepler}. Each suggests a different comparison. For a proposed
inequality, release the successive improvements and identify the
parameter that moved. For exhaustive search, publish a checkable
partition of the cases and the contradiction on each. For a long
argument, isolate which dependencies have been checked together.
A system that generates translations and auxiliary lemmas can
participate in all three activities. Its contribution can differ
substantially between them.

Consider a proof about a partial differential equation. Make a table
with one row for each of the domain, initial data, forcing, solution
class, time interval, norms and meaning of breakdown. Fill the two
columns independently from the prose and from the formal statement.
Ask a third reader for a function satisfying exactly one column.
For example the function $\exp(-1/(1-t)^2)$ for $t<1$, extended by
zero for $t\ge1$, has every derivative zero at one. Derivatives on the
left are polynomials in $(1-t)^{-1}$ times the exponential, so every
such limit is zero. Yet it supplies a nonzero forcing profile before
one. Flatness at the endpoint is compatible with significant work
done at earlier times.

The critique of autoformalization in \cite{Nav} and the separate
smooth-forcing proof in \cite{Lei} pose different questions. One can
query whether a translation warrants a stated inference and also
examine a new proof of the mathematical conclusion. The toy function
above illustrates a distinction to check. It is no diagnosis of a
specific line in either manuscript. Conversely a theorem with a
forcing term can be significant in its own right. Compare the separate
formulations in the official problem statement \cite{Clay} before
drawing any conclusion about an unforced evolution or about acceptance.

\subsection{Two calculations about evidence}

Jin, Ke and Sui \cite{Jin} consider 32,944 arXiv submissions carrying a
mathematics category from March 1 through August 20, 2026. They report
3,575 explicit disclosures and classify 1,712 as involving substantive
use. The fraction is about $5.20\%$ of submissions, or $47.9\%$ of
disclosures. Their substantive proportion rises from $1.39\%$ in March
to $14.09\%$ in the observed part of August. A disclosure series measures
a joint event. If $p$ denotes substantive use, $s$ the conditional
probability of detecting it and $f$ the false positive probability,
the observed proportion is
\[
                         a=sp+f(1-p).
\]
Under the hypothetical restrictions $f=0$ and $1/2\le s\le1$,
the aggregate would place $p$ between about $5.2\%$ and $10.4\%$.
Dropping the sensitivity restriction, both endpoint observations
are compatible with the same $p=0.15$ at $f=0$ and sensitivities
about $0.093$ and $0.939$. The data alone do not identify these
sensitivities. A controlled formalization comparison such as
\cite{Collins} studies a different outcome again.

Return to the two third-batch scores of nine and seven out of ten
\cite{FP,L17}. Even if only these margins were available, the overlap
would have to be six or seven. The discordant counts could therefore
be $(3,1)$ or $(2,0)$. Under an illustrative model of independent
fair signs on discordant tasks, the respective one-sided tails are
$5/16$ and $1/4$. Actual comparisons should use the individual
judgments, budgets and shared model dependencies. A ten-point
percentage change here can be one disputed proof.

\subsection{Why four reviews can be one review}

A reviewer who rereads a beautiful argument is likely to inherit
its choice of variables. Give another reviewer only the target
statement and ask for a proof of the converse. One can quantify this
advice in a deliberately simple model.

\begin{proposition}[Coverage of possible faults]\label{prop:review}
Let $H$ be a finite nonempty list of possible defects. Each of a finite
family of checks $a$ would detect precisely the defects in $E_a$ if
present singly. Suppose they cover $H$ and put
\[
 \tau=\min\left\{\sum_a w_a:w_a\ge0,\quad
               \sum_{a:h\in E_a}w_a\ge1\ \ (h\in H)\right\}.
\]
The best worst-case detection probability for a single random check
against a single defect fixed before the draw is $1/\tau$. Independent
repetition of this strategy $b$ times has worst miss probability
$(1-1/\tau)^b$.
\end{proposition}
\begin{proof}
The minimum is attained by compactness after bounding the cost by
that of a feasible cover. Normalize its weights to sum to one.
Conversely a distribution detecting each fault with probability at
least $p>0$ becomes a feasible cover after division by $p$. Equality
holds for some least-covered defect, and repeated independent misses
multiply.
\end{proof}

For three checks each detecting a different two of three defects,
summing constraints gives $\tau\ge3/2$ and weights $1/2$ suffice.
Repeating a single check leaves an uncovered defect despite an
arbitrarily large budget. Real reviewers have unknown detection sets
and dependent errors. The proposition gives a reason to change their
assignments. It gives no numerical confidence level for this paper.

For Theorem~\ref{thm:retract}, for example, assign one reader the
test of killing the anchor, one the normalization over rings with
nilpotents, one the gluing on intersections, and one the comparison
with earlier encodings. Require each to submit a counterexample to
a weakened version. Four summaries of the same proof would supply no
evidence about the last task.

\subsection{How to run a prospective comparison}

Freeze the statement, aliases and permitted dependencies with a time
stamp. Separate known results held out for rediscovery, unpublished
problems with escrowed solutions, genuinely unsettled questions and
deliberately flawed statements. Hold out entire families of related
lemmas. Assign families at random to comparable teams with literature
access, with general assistance, with added proof checking, or with
an explicit requirement to state the forward and recovery maps.
Keep separate accounts of active human time, search time and review
time. Record abstentions and failed suggestions as well as successes.

Use blinded specialist decisions on the frozen specification by a
fixed date. Give pending reviews both their best and their worst
possible outcomes in a sensitivity analysis. Randomization inference
should respect the family assignments. Run a separate comparison of
versions and equivalent statements before crediting a discovery.
At six and twelve months look for an independently documented use of
the crucial implication in a different family. Require an explanation
of the obstacle it removed there. This last observation gets closer
to the question of whether a research strategy travels than the
length of its first proof.

\division{VII}{A research programme}{Each route below has a first test and a way to fail. Use the directory to find a related obstruction even when the subject names look unrelated.}

\section{Where to try a transfer next}\label{sec:projects}

A project can start with a much smaller question than the public
conjecture. Look for a class on which the proposed reduction could
already fail, then ask for the first result that would survive such
a failure. The research questions in this section are proposals.
For the named Millennium problems we use the formulations in
\cite{Clay}. We make no assessment of prize status.

\subsection{Circuit lower bounds and the cost of sharing}

Suppose a measure of complexity satisfies $M(x_i)\le1$ for inputs
and $M(g(u,v))\le M(u)+M(v)$ for each allowed gate. Then $M$ of the
output is at most the number of leaves of a formula computing it.
A circuit can reuse the same predecessor. The one-input sequence
$x,x^2,x^4,\ldots,x^{2^k}$ has degree $2^k$ after just $k$ product
gates. Degree satisfies the stated inequalities. Even a perfect
exponential separation in this measure may miss circuit size.

\paragraph{First test.}
Associate a space $V_h$ to each gate $h$, and for a processed set of
gates $S$ consider $\dim\sum_{h\in S} V_h$. If every next gate adds
at most $b$ dimensions modulo the span already present, a final
required space of dimension $D$ forces at least $(D-D_0)/b$ gates
for $b>0$ and initial dimension $D_0$. This follows by telescoping,
even with sharing. Try the rule first on circuits computing all
partial products, and on a squaring chain with an affine change of
coordinates at every stage. It fails if one product can generate
the entire target modulo the previous span.

\paragraph{What would matter.}
Specify a space determined by the function that must occur in every
successful computation. Prove the increment estimate for \emph{every}
allowed gate on \emph{every} reachable span, including cancellations.
For background compare the analysis of lower-bound methods in
\cite{AlgMeta} and proof degree in \cite{SOS}. A lower bound in a
restricted algebraic model still needs a simulation or a separate
Boolean argument to bear on $\mathrm P$ versus $\mathrm{NP}$.
No transfer from the hardness of optimizing tensor rank supplies
that simulation by itself.

\subsection{When an analytic observable hides a discrete answer}

One proposed route from geometric decision problems uses an observable
such as a heat trace that mixes contributions of many lengths. An
inverse formula using the entire function can be useless with
finite-precision samples. A preliminary lemma locates the missing
quantitative estimate.

\begin{lemma}\label{lem:heat}
Suppose $F(t)=\sum_j c_j e^{-\lambda_j t}$ with real coefficients
and nonnegative exponents. Subtract a known initial segment. Suppose
the residual has a possible coefficient $a$ at a known $\lambda$,
all remaining exponents at least $\lambda+\gamma$ for known
$\gamma>0$, and
$\sum_{\rm remaining}|c_j|e^{-(\lambda_j-\lambda)t_0}\le B$
for $t_0>0$. If $a=0$ or $|a|\ge\eta>0$, one sample with absolute
error at most $\eta e^{-\lambda t}/8$ of the residual suffices to
distinguish the two, provided $t\ge t_0$ and
$Be^{-\gamma(t-t_0)}\le\eta/8$.
\end{lemma}
\begin{proof}
Multiply by $e^{\lambda t}$. Each remaining term shrinks from its
normalized value at $t_0$ by at least the displayed exponential
factor in the sense of an upper bound on its absolute value.
The normalized error including the tail is at most $\eta/4$.
Compare the absolute value with $\eta/2$.
\end{proof}

An equally important negative test uses the pair of exponentials
$e^{-\lambda t}-e^{-(\lambda+\epsilon)t}$. On $[0,T]$ its absolute
value is at most $\epsilon T$ by the mean value theorem although
the first coefficient is one. Thus a bound on the interrogation
time and an error tolerance without a separation bound can destroy
uniform recovery. For an intended geometric application, specify
a discrete witness, a family of spaces realizing it, an identity for
the observable, computable tail and gap estimates and a procedure to
obtain the sample. Verify that the construction stays in the promised
class of spaces. An encoding in an inaccessible coefficient is useful
for a uniqueness theorem but leaves a decision problem unfinished.

\subsection{Hodge classes and the return from a family}

For a smooth complex projective variety the rational Hodge conjecture
asks for rational combinations of algebraic cycles representing the
rational classes of type $(p,p)$ in degree $2p$. One might embed the
variety in a family, understand where a transported class remains
Hodge and construct cycles on a better fibre. The arithmetic of Hodge
loci is itself a deep subject \cite{Hodge}. Having a locus does not
supply a family of cycles.

Here is a usable local calculation. In a local system of rational
vector spaces on a connected manifold, two parallel sections agreeing
at one point agree everywhere by transport along paths. Thus if a
relative cycle produces a parallel section and it agrees with a
specified parallel class on one fibre, it suffices on the whole
connected base. Even a finite cover of degree $d$ can suffice if
each sheet over a fibre supplies a cycle representing the transported
target there. Summing their classes and dividing by $d$ recovers
the rational class. The same argument with integral coefficients
would need divisibility.

\paragraph{A project with a stopping rule.}
Start with a pencil and a prescribed primitive class. Compute the
monodromy orbit, identify a cover on which the desired section is
defined, and try to extend an explicit cycle along it. If a loop sends
the class to its negative, averaging along that orbit gives zero.
If a special fibre has extra cycles, test the restriction of their
classes to the invariant subspace before attempting deformation.
A positive result must include the cycle and a return to the given
fibre. A monodromy calculation alone locates the obstruction.

\subsection{Elliptic curves and two independent inequalities}

For an elliptic curve over $\mathbb Q$, let $r$ denote the rank of
the rational points and $s$ the order of vanishing at one of its
$L$-function. The rank part of Birch and Swinnerton-Dyer asks for
$r=s$ \cite{Clay,BSD}. Split a proposed transfer into a lower
certificate for $r$, an upper certificate for $r$ and a separate
certificate for $s$.

Indeed, if a finitely generated abelian group $A$ has rank $r$ and
torsion subgroup $T$, then for a prime $\ell$,
\[
      \dim_{\mathbb F_\ell}A/\ell A
       =r+\dim_{\mathbb F_\ell} T[\ell].
\]
Split off the free part and check each cyclic torsion summand.
If a descent injects this quotient into a space of dimension $d$,
we obtain $r\le d-\dim T[\ell]$. A nonsingular Gram matrix of $u$
rational points for a bilinear height pairing on $A\otimes\mathbb R$
gives $r\ge u$. A gap between these bounds can come from the target
of descent being too large. On the analytic side a rigorous interval
excluding zero for the $u$th derivative gives $s\le u$. Even extremely
small intervals containing zero for lower derivatives do not prove
$s\ge u$. Seek exact vanishing by a symmetry or an identity. A
functional equation of fixed sign forces only the wrong-parity
coefficients to vanish after centering and completion.

As a first experiment, specify a family where one of the three
certificates is already available. Write precisely which local
classes have no global lift. Then try changing the auxiliary prime
or the representation of the local obstruction. A comparison with
the period-map proof of finiteness for high-genus curves
\cite{Period} is instructive. Finiteness of the preimage of the
permitted data and exact control of its rank are different goals.

\subsection{How to recognize a useful auxiliary object}

\paragraph{Packing and interpolation.}
In the linear-programming approach to packing, equality can force a
function and its Fourier transform to vanish on prescribed shells.
At an interior zero of a differentiable function constrained to one
sign the derivative also vanishes. At a boundary contact it need
not. Thus writing equations for a candidate extremizer already gives
information about multiplicity. Viazovska's dimension-eight result
\cite{Via} and the interpolation formulas in \cite{Interp} illustrate
the strength of simultaneously controlling a function and its
transform. For another dimension, specify shell radii and multiplicities,
try finite interpolation, then seek uniform growth and sign control
between shells. A polynomial perturbation divisible by the product
of the squared distances to the finitely many nodes preserves
values and derivatives there while changing sign elsewhere. Any
finite test needs a separate global inequality.

\paragraph{Additive structure.}
For nonempty finite $A,B$ in an abelian group, with independent
uniform $X,Y$ on them, the largest mass of $X+Y$ is at most
$1/\max(|A|,|B|)$. Its entropy therefore satisfies
\[
 \log\max(|A|,|B|)\le H(X+Y)\le\log|A+B|.
\]
The first bound follows by averaging negative log mass and the second
by concavity of the logarithm. Small doubling gives a small entropy
increment. Reversing a statement about entropy into a covering by
structured sets requires further work. For instance a distribution
with mass $1-\epsilon$ at a point and the rest spread uniformly over
$N$ others has entropy
$H_{\rm binary}(\epsilon)+\epsilon\log N$. Its support grows without
bound at bounded entropy if $\epsilon=1/\log N$ and $N$ is large.
The characteristic-two proof of Marton's conjecture \cite{Marton}
offers a model for exploiting structure beyond the entropy estimate.
Try replacing an assumed uniform distribution by the actual marginal
after conditioning. If the proof then fails, identify a step where
a new uniform subset can be extracted at an affordable loss.

\paragraph{Changing the ambient category.}
Perfectoid spaces \cite{Perfect} and the construction of the
geometric Langlands functor in \cite{Lang} exemplify settings where
the transfer itself is a major theorem. A useful elementary rehearsal
is to ask exactly what a proposed functor must detect. If a fully
faithful functor sends two objects to isomorphic objects, lift the
isomorphism and its inverse by fullness and compare both composites
by faithfulness. This reflects isomorphism. Existence of a preimage
for a specified target object is an additional obligation. Passing
from finite sets to their cardinalities, for example, classifies
objects up to bijection while saying nothing about a chosen map.
In a large research programme, keep a separate list of objects that
must be lifted and morphisms that must be recovered.

\subsection{Five smaller projects with a decisive test}

\begin{enumerate}
\item \textbf{Sparse tensor rank.} Try to use three entries per
third slice in Theorem~\ref{thm:gate}. A pair of support $2+1$ has
only one output coordinate. Replace the copy test first and check
whether a nonzero value can still be forced to agree on two independent
axes. A successful design needs a new proof at dead anchors.
\item \textbf{Exact matching.} For a graph family with many independent
alternating switches, seek an efficiently computed ordering bounding
the first nonzero signed moment in Section~\ref{sec:moment}. Give
the ordering before seeing a matching of the desired weight. A
counterfamily to one rule can guide a search for another.
\item \textbf{Additive EFX.} For the uncovered states of
Section~\ref{sec:descent}, retain the set of agents able to accept
a spare and the bundles that then become objectionable to outsiders.
Prove a strictly decreasing potential on a closed family of moves or
give a reachable state in which those moves fail. An unrealizable
pattern of complaints cannot disprove the rule.
\item \textbf{Capacity.} Bound the loss from replacing $S_m$ in
Proposition~\ref{prop:capacity} by a smaller action. Exact transitivity
on a type of size $M$ already requires a group of order at least $M$
by orbit counting. Try a collection of orbits and prove the loss
over all powers before invoking a capacity oracle.
\item \textbf{Universal decision rules.} Pick a problem in which
each input admits a short witness and no small constant list covers
all inputs. Seek low-degree local formulas with polynomial fillings
as in Section~\ref{sec:fill}. Count the intersecting families and
the cost of evaluating a local formula. Reject a construction that
stores a separate formula for each input.
\end{enumerate}

\section{Seven transfers to try by hand}\label{sec:routes}

The following examples use the numbers of \cite{Atlas}. They develop
one move at a time. In particular a result for a specified boundary,
a promised instance or a finite construction should be used with
that restriction. For worked treatments of 203, 275, 390, 404 and 490
see Sections~\ref{sec:permutation}, \ref{sec:limit}, \ref{sec:exists},
\ref{sec:tiles} and \ref{sec:metric}, respectively.

\subsection{309. Turn a support bit into a mean}\label{atlas309}

A linear complementarity problem asks for $x\ge0$ with $Mx+q\ge0$
and zero coordinatewise products between these two vectors. On the
positive support $S$ one has $M_{SS}x_S=-q_S$. If all principal minors
are positive, knowing $S$ therefore recovers the answer by one linear
solve. After clearing denominators, Cramer's rule bounds each positive
coordinate below by $1/F$ where $F$ bounds the absolute principal
determinants. For integer entries bounded by $H\ge1$ in dimension
$n$ one can use $F=n!H^n$. A saturating doubling map
$t\mapsto\min(1,2t)$ repeated $\lceil\log_2 F\rceil+1$ times reads a
support bit exactly on the promised inputs.

Why use a bit? Consider a strongly connected orientation of a simple
cubic graph with the equations
\[
           x_v=\max\{0,1-\sum_{u\to v}x_u\}.
\]
These are complementarity equations with $M=I+A$, where $A_{vu}$
counts arcs from $u$ to $v$, and $q=-\mathbf1$. For the mean $\mu$
of the coordinates,
\[
                            1/3\le\mu\le1/2 .
\]
Indeed $x_v+\sum_{u\to v}x_u\ge1$ and the outdegree is at most two.
Every edge has endpoint sum at most one, including at a zero head,
since each value lies in $[0,1]$. Sum over edges and use regularity.
The constant $5/12$ consequently guarantees error $1/12$.

On binary inputs each vertex computes NOR. With incoming values
$(b,0)$ indexed by $-2,-1$, place six vertices in the displayed
order with the following predecessor sets.
\[
 \{-1\},\quad\{0\},\quad\{-2\},\quad\{1,2\},\quad
 \{1,2\},\quad\{0,3\}.
\]
Their values are $1,0,1-b,b,b,0$. The last two have one outgoing
port each. Counting ports, all six vertices have degree three.
The output repeats the input, and the internal sum is $2+b$.
Thus a long chain approaches either extreme mean in any bounded
environment preserving the inputs. If the fraction outside the chain
is $\epsilon$ the error from the intended extreme is at most
$\epsilon$. This is a reusable amplifier. To turn it into a hardness
reduction one still has to realize the input arithmetic and close
feedback while preserving the principal-minor promise. Checking
the intended solution alone cannot certify that promise.

\subsection{378. Count bad triples by their majority matching}\label{atlas378}

In a trifferent code some coordinate separates each triple of distinct
words into three different letters. Sun and Ge use matchings and
alternating cycles \cite{SunGe}. We give a finite calculation that
averages the cycle weight directly, allowing parallel edges.

Give each of $m$ left and $m$ right vertices $q\ge3$ labelled sockets
and pair the two sides by a uniform random bijection of sockets.
A perfect matching determines and is determined by its word of
left socket choices among feasible words. Write $L$ for their number,
$Y$ for the number of ordered triples with no separating position,
including repetitions, $x=q-1$, and $(z)_d=z(z-1)\cdots(z-d+1)$.
Then
\[
 \mathbb E L=A=\frac{q^{2m}m!}{(qm)_m},\qquad
 \mathbb E Y=AB,\qquad
 B=\sum_{d=0}^m\binom{d+2}{2}\frac{(m)_d x^{2d}}{(xm)_d}.
\]
The first count chooses a vertex bijection and the two socket lists.
For the second, the majority edges of a bad triple form a perfect
matching $P$. Two different majority edges meeting on the right
would share a supporting member of the triple, which is impossible.
Subtracting two copies of $P$ leaves another perfect matching $Q$ by
degree counting. On each alternating cycle of the difference one
member takes the $Q$ edges and the others the $P$ edges. The choice
propagates all around the cycle and conversely determines the triple.
This includes two-edge cycles formed by parallel edges.

Condition on a specified $P$ being present. To change $d$ edges,
select $d$ left vertices and permute their partners, choosing unused
sockets at both ends. A fixed point now means a parallel edge.
The remaining pairing is uniform. Each chosen set of socket pairs
has probability $1/(xm)_d$. The sum of $3^{\#\text{cycles}}$ over
permutations of $d$ elements equals $(d+2)!/2$. Insert each new
element after an old one or in a new cycle with one of three colors.
Multiplying and summing gives $B$.

Keep each word independently with probability $p$ and delete a word
from each remaining bad unordered triple of distinct words. Some
resulting code has size at least
\[
                         A(p-p^3B/6).
\]
For example take $p=\min(1,\sqrt{2/B})$. Only a single expected
difference was needed. A search for a pairing satisfying two separate
moment inequalities could have been much harder. This estimate
does not identify the optimal exponential rate.

\subsection{397. Regularize an input without flooding the output}\label{atlas397}

A transversal meets every edge of a hypergraph. A minimal one loses
that property upon any deletion. An enumeration algorithm may be
polynomial in the combined lengths of its input and full output.
An encoding producing exponentially many irrelevant answers can
therefore make an efficient enumeration algorithm unusable. For the
complexity background and its conditional nature see \cite{Dual}.

\begin{proposition}\label{prop:regular}
Output-polynomial enumeration of minimal transversals reduces to
the case of a square incidence matrix of size $N$ with distinct rows
and all row and column sums $K$ satisfying $N-K\le2\sqrt N$.
Only answers of size at most four need be discarded.
\end{proposition}
\begin{proof}
Handle empty families and empty edges directly. Output each singleton
universal vertex and remove these vertices. No other minimal answer
uses them. If an edge becomes empty, stop. For $v$ remaining vertices
and $m$ edges put $n=\max(8,2v,m)$. Repeat the first row as needed
and append all-one columns to give an $n$ by $n$ matrix $A$.
Call the columns left columns, with new ones called placeholders.
Write $r_i,c_j,S$ for the row sums, column sums and total number of
ones. Set
\[
       L=S+5n,\quad N=n+L,\quad b=n+4,\quad K=L-5 .
\]
Index $L$ right columns and $L$ bottom rows cyclically modulo $L$.
Partition the right columns into groups $D_i$ of sizes $r_i+5$,
and the bottom rows into groups $E_j$ of sizes $c_j+5$.
A top row $i$ keeps its left part and contains all right columns
outside $D_i$. Bottom row $u\in E_j$ contains every left column
except $j$ and omits on the right just the cyclic interval
$[u,u+b-1]$ of $b$ positions.

Both sums are $K$ since a right column is missing from one top
and $b$ bottom rows. Rows within each half are distinct. Put two
rounds of group names $1,\ldots,n$ first on the right, then the
remaining members in any order. Each group has separated occurrences
with other groups intervening on both sides, so no group is a cyclic
interval. This distinguishes the two halves. Since $S\ge n^2/2$,
$L\ge3b$ and $N-K=n+5\le2\sqrt N$.

Left-only sets meet the bottom exactly when they have at least two
members. On original columns the top is the old test. A placeholder
and any other left column already suffice. For sets using the right,
at most two selected columns suffice for the top. Right columns in
distinct groups do it, or one right column and one left meeting its
missed row do it.

For the bottom use the following observation on any subfamily hit
by selected right columns. Two of them suffice. If two are at circular
distance at least $b$, no omitted interval contains both. Otherwise
lift all positions relative to one selected point to the range
$[-(b-1),b-1]$. An omitted interval containing both extreme points
must contain the whole lifted segment since going the other way
takes at least $L-2(b-1)>b$ steps. The extremes thus meet every
required row. The empty and singleton cases are immediate.

With two or more left columns keep two for the bottom and at most
two for the top. With no left columns use the observation for the
entire bottom. With just left column $j$ keep it and at most two
right columns for $E_j$. Retain at least one right column. If a top
row is still missed, one further right column from the original set
suffices since a right column misses just one top row. Hence every
extraneous minimal set has size at most four. There are at most
$\sum_{i=0}^4\binom Ni$ such sets, and all dimensions are polynomial.
Filter by the actual original-column test to retain small genuine
solutions as well.
\end{proof}

The important choice was the family of omitted sets. Arbitrary
regular completion solves the degree equations. Intervals also give
a bound on the number of witnesses needed to hit the added rows.

\subsection{429. Specify what a cut can transmit}\label{atlas429}

In a cubic graph, six perfect matchings covering each edge twice
amount to labelling each edge by a pair from six colors, the three
pairs at each vertex partitioning the colors. Cut out a fragment with
five dangling ports. Its vertex count is odd by summing degrees,
so each color occurs on an odd number of ports. The ten occurrences
have multiplicities
\[
                   (5,1,1,1,1,1)\quad\text{or}\quad(3,3,1,1,1,1).
\]
In the second case record the pairs $e,f$ of ports missed by the
two frequent colors. Repetition is possible. These data specify the
boundary up to a color permutation since the singleton colors fill
the vacancies.

Close the ports by a pentagon in order $P$. The first type always
extends. Each singleton color matches the four remaining vertices
along the cycle and rotation shows that each edge is used twice.
The second extends exactly if $e$ and $f$ are edges of $P$. Necessity
comes from matching each missed pair. For sufficiency group each
frequent color with one singleton at each missed vertex. If the
missed vertices are $0,1$ in cyclic order, the three internal
matchings are
\[
           \{01\},\qquad\{12,34\},\qquad\{23,40\}.
\]
They partition the cycle, and the other group does the same. The
choice is forced once the port colors are fixed.

A failed order now gives zeros in a matrix of nonnegative counts
indexed by $e,f$. One can split the colors into two triples and
condition on each edge's multiplicities in both groups. For fixed
multiplicities the groups can be labelled independently, so each
count is a sum of products of nonnegative integers. Every zero
forbids every contributing product separately. This constraint
survives summation. A signed equivalent might have obscured it.
Excluding all possible fragments with such zeros remains an
additional task.

\subsection{458. Cancel a numerator by reversing a word}\label{atlas458}

Write $U,V$ for the canonical positive digit lists after the initial
zero of the simple continued fractions of $a/q$ and $(q-2a)/(2q)$,
where $q$ is odd, $0<a<q/2$ and $(a,q)=1$. For any positive digit $d$,
the list
\[
                        \operatorname{rev}(U),d,V
\]
has denominator $(2d+1)q^2$. Indeed the product of the symmetric
matrices $\left(\begin{smallmatrix}u&1\\1&0\end{smallmatrix}\right)$
for $U$ has first column $(q,a)^{\mathsf T}$. Reversal transposes it.
The column for $d,V$ is $((2d+1)q-2a,2q)^{\mathsf T}$ by oddness
and coprimality. The scalar product cancels $-2aq$, and determinant
$\pm1$ prevents any common factor.

For instance $q=5,a=1$ gives $U=(5)$ and $V=(3,3)$, hence denominator
$75$ at $d=1$. Track both end digits if the word will be folded again.
Two shorter Euclidean algorithms have replaced one large search,
at the cost of a constraint linking their numerators. Compare
\cite{Dubno} for geometric sequences and the claim of an absolute
bound in \cite{Zhang}. A specified small digit bound on a family and
an unspecified absolute constant for all denominators are different
targets.

\subsection{491. Convert a Latin transversal into a code}\label{atlas491}

Let $L$ be a Latin square of order $m$ and replace each cell
$e=(i,j)$ by
\[
         ((i,x),(j,y))\longmapsto (L(i,j),x+y+t_e),
                 \qquad x,y,t_e\in\mathbb F_3 .
\]
Fix a set $P$ of $3m$ base cells meeting every row, column and symbol
class in three cells. Call those classes lines. Assume $P$ is connected
by steps within lines. Order the three cells on each line $v$ by
$r_{ve}=0,1,2$. Let
\[
 K=\{f\in\mathbb F_3^P:\sum_{e\in v\cap P}f(e)=0\ \forall v\},
 \quad
 g_v(f)=\sum_{e\in v\cap P}r_{ve} f(e),\qquad C=g(K).
\]
Write $d=\dim C$ and let $\delta$ be its minimum nonzero Hamming
weight. The zero code will be handled separately.

\begin{proposition}
If $C=0$ or $3^d-1<2^\delta$, the square of order $3m$ has a
partial transversal of size $3m-1$ projecting to $P$ with any one
prescribed cell removed. If $\sum_{e\in P}t_e=0$ a full transversal
projects to $P$.
\end{proposition}
\begin{proof}
Give each line all three labels by $b_v+a_vr_{ve}$, with
$a_v=\pm1$. These are the six permutations. Negate the symbol
coordinate, so the three labels at cell $e$ should sum to
$q_e=-t_e$. Adjust $q$ at the prescribed deletion to have sum zero.
For fixed signs the offsets $b_v$ can solve the equations exactly
when
\[
                \sum_v a_v g_v(f)=\sum_e q_e f(e)\qquad(f\in K),
\]
by taking the orthogonal complement of the span of line indicators.
A triple summing to zero is constant or a permutation of the field.
Its $g_v$ equals the second entry minus the third, so vanishes
precisely in the constant case. Connectivity gives $\ker(g|_K)$
equal to the constants. Thus the right side defines a functional
$\ell$ on $C$.

Choose independent uniform signs. For a primitive complex cube root
of unity $\omega$, the probability of representing $\ell$ is
\[
 3^{-d}\sum_{c\in C}\omega^{-\ell(c)}
                   (-1/2)^{\operatorname{wt}(c)} .
\]
Indeed each nonzero coordinate contributes
$(\omega+\omega^{-1})/2$, and summing a nontrivial character gives
zero by translating by a vector on which it differs from one.
The zero term inside the sum is one, while the others together
have modulus at most $(3^d-1)2^{-\delta}<1$ for nonzero $C$.
For $C=0$ there is only the zero term. Thus some signs work. Use
the solved labels and discard the adjusted cell if necessary.
\end{proof}

The large-order theorem of Montgomery \cite{Mont} has a different
scope. Here the new demand is a prescribed projection and the
hypotheses include the block structure. A reusable idea is to spend
the permitted defect on the one global sum that the line permutations
cannot change.

\subsection{494. Keep conflicts after removing an edge}\label{atlas494}

Replace each vertex $v$ of a base graph by an independent set of
positive size $x_v$, and each edge $uv$ by the complete bipartite
bundle of $x_ux_v$ edges. In a strong edge coloring, edges meeting
or having endpoints joined by an edge must receive different colors.
Each bundle is a clique of conflicts. Two bundles conflict completely
when the base edges meet or are joined by an edge, and otherwise
have no conflicts.

Give an active bundle load equal to its own size plus the sizes of
its active conflicting bundles. If every nonempty set of bundles
has one of load at most $B$, lists of size $B$ suffice. Repeatedly
remove such a bundle, then color in reverse order one edge at a time.
At most $B-1$ colors have been forbidden at any step. Compute conflict
in the \emph{original} graph. In a three-edge path, deleting the
middle edge from consideration must not permit the two end edges
to receive the same color.

On the five-cycle all bundles conflict. At maximum degree $D=2k$
use equal sizes $k$. For $D=2k+1$ use cyclic sizes
$(k+1,k+1,k,k,k)$, $k\ge1$. Direct summation gives $5k^2$ and
$5k^2+4k+1$ edges respectively, both $D^2+\lfloor D/2\rfloor^2$.
This explains both the constant and the parity term that a sharp
general theorem would have to accommodate. For the general upper
bound problem compare \cite{Strong}. To improve a removal argument,
look for an active family with no light bundle, then solve the
remaining simultaneous coloring problem on that family.

\section{A directory of further transfers}\label{geo:dir}

The numbers below are ranks in edition 36, status correction 5, of
ProofAtlas \cite{Atlas}. They identify the question even when a different
edition assigns another number. The entries group related methods across
the list. Each addresses a decision that arises in trying the method
elsewhere. Some give a calculation one can use immediately. Others describe
a more ambitious reduction and isolate a step that needs a separate
theorem. No assertion of current open status, priority or a numerical
record is implicit in inclusion.

\begingroup
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1ex plus .25ex minus .1ex}{-0.7em}{\normalfont\normalsize\bfseries}}
\makeatother
\subsection{Recovering a witness from limited observations}

\paragraph{246 and 407. Vertex and edge reconstruction.}\label{atlas246}\label{atlas407}
Order a tuple of vertices. Give each outside vertex the binary string of
its adjacencies to the tuple. If all strings differ, the list of occupied
strings and the list of adjacent pairs of strings recover the graph
with its tuple. Removing that marking is the expensive step. Average
products of these tests over all embeddings of the tuple. A product
involving $s$ outside vertices depends only on induced counts through
order $t+s$ for a tuple of length $t$, by grouping coincident arguments
and summing over unspecified edges. This explains the interest in short
locating tuples and in bounds on the order of moments needed to separate
their possible extensions. With repeated strings, pair counts between
classes can lose the incidence pattern. For the edge deck a different
test compares multiplicities of identical small neighborhoods. Lowering
a multiplicity by one forces neighboring histogram levels to be compared.
Exchanges give information only where such rows can move. A density
argument that repeatedly contracts the graph must check the density
hypothesis again at each application.

\paragraph{164. Perfect secret sharing.}\label{atlas164}
Fix a secret and ask how much of the conditional distribution can lie in
a structured set, for example a polynomial image of bounded degree or
an orbit in a nilpotent group of bounded class. For any authorized
coalition, the projections of the supports for distinct secrets must be
disjoint in a discrete perfect scheme. Otherwise the same shares would
decode to two values. An unauthorized coalition requires equality of
projected laws. Counting the rules that can be described by small
support samples can exploit the first observation. A construction that
merely arranges overlapping projections still owes the second.

\paragraph{258. Rational solutions over \(\mathbb C(t)\).}\label{atlas258}
At disjoint grids $u_i,v_j$ pick solutions in the corresponding fibers.
Form a row for each $u_i$ with entries
$(x_a(u_i)-x_a(v_j))/(u_i-v_j)$ indexed by $j,a$.
A row dependence with coefficients $c_i$ suggests the interpolant
\[
 x_a(t)=
 \frac{\sum_i c_i x_a(u_i)/(t-u_i)}
      {\sum_i c_i/(t-u_i)} .
\]
The denominator is a nonzero rational function by its residues. At
$v_j$ the formula agrees with the sample whenever the denominator
does not vanish. At $u_i$ with $c_i\ne0$ it agrees by taking the ratio
of residues. To force the equations globally one must count exceptional
samples against the degrees after clearing denominators. Requiring
$c_1\ne0$ forces regularity at a prescribed point and changes the
question. Even an exact equivalence at some grid size would leave a
stopping problem for negative instances.

\paragraph{183. Exact semidefinite feasibility.}\label{atlas183}
For fixed rational $r>2$, encode a vector assignment by a positive
semidefinite Gram matrix with diagonal one and prescribed edge entries
$-1/(r-1)$. Factoring the matrix recovers the vectors. Allowing edge
entries below the threshold gives a different constraint, so a reduction
using it must force any equalities it needs. To encode an arbitrary
pencil, first account for unbounded witnesses. The danger of closing a
projection already appears in
$\left(\begin{smallmatrix}x&1\\1&y\end{smallmatrix}\right)\succeq0$.
Its projection on $x$ is exactly $(0,\infty)$ by the determinant test.
Arbitrarily accurate approximation to zero does not permit setting
$x=0$. In an adaptive calculation, also check which earlier optimal
values are forced uniquely before reusing them as scalars.

\paragraph{196. Infinite-domain constraint satisfaction.}\label{atlas196}
A typed clause with one local test in each sort can be projected to
several single-sort problems. Keep the occurrences linked. For example,
if the other sorts have already forced all their disjuncts false, the
remaining test is mandatory. When local algorithms can report minimal
conflicts, look for a bound on the number of exceptional occurrences
needed to represent a conflict across the sorts. Such a bound needs
structural hypotheses on the bases and the relations. A binary relation
directly comparing elements across sorts need not even be a finite
union of rectangles. Equality between two copies of an infinite set
already requires infinitely many singleton rectangles.

\paragraph{368. Evasiveness.}\label{atlas368}
Restrict an increasing graph property to a family with a visible
transition, for example disjoint pairs of paths that can be joined by
one more edge. Check rejection before the join and acceptance after it
for every relabeling used. For a general subcube of $h$ free edges, take
the alternating sum of the values with sign $(-1)^{|S|}$ on free edge
sets $S$. Each leaf that leaves a free bit unread contributes zero by
pairing assignments. The absolute sum therefore lower bounds the
number of inputs reading all $h$ bits. A path restriction must separately
account for the fixed bits to prove full evasiveness.

\paragraph{477. Kreisel's conjecture.}\label{atlas477}
Keep the logical shape of a proof and replace lengths of successor
strings by nonnegative integer variables. For each syntactic
identification write the corresponding equality of lengths. If the
resulting system is $Ax=b$ and $Ad=0$ with $d\ge0$, one solution gives
$x+kd$ for every integer $k\ge0$. To transfer this progression back,
check substitutions, side conditions and variation of the concluding
numeral. Bounds from minors depend on the number of such constraints
and their coefficients. A bound on the number of proof lines alone
does not supply those estimates by this argument.

\subsection{Extracting counts from linear and algebraic data}

\paragraph{78 and 344. Kissing configurations and planar \(k\)-sets.}\label{atlas78}\label{atlas344}
Suppose a finite real candidate set has tests $g_1,\ldots,g_s$ that
never vanish there. Compute the signed count for each product of a
subset of the tests. Summing these counts and dividing by $2^s$ gives
the number passing every test, since each candidate contributes
$2^{-s}\prod_i(1+\operatorname{sgn} g_i)$. On a finite reduced real
coordinate algebra such signed counts are signatures of multiplication
trace forms. Each real factor contributes the sign, and a conjugate pair
contributes zero by the opposite eigenvalues of its real trace form.
For kissing constraints the missing conversion is from weak inequalities
to suitable isolated candidates, retaining equality at contact. For
planar sets in general position the orientation signs determine how
many points lie on either side of each directed pair. At a fixed small
level such as five, one can instead track the order changes in a
rotating projection. A periodic sequence of abstract changes gives a
lower construction only after geometric realization.

\paragraph{273. Kronecker coefficients.}\label{atlas273}
Use three-way tables whose one-dimensional margins are the three
partitions. They index monomials of a given weight. To select highest
weight vectors, an elementary raising operator moves a letter $i+1$
to $i$ in one coordinate, with multiplicity the number of occurrences
in the affected cell. A common kernel can be counted by free columns
after ordering the tables. Graphs of allowed moves organize the
elimination. To count a difference under a rectangular shift, seek
compatible choices at both sizes and an injection of the old selected
objects into the new ones. Positivity of the difference alone supplies
no efficient membership test. The number of tables and the length of
a cancellation witness both matter for a counting complexity claim.

\paragraph{332. Schubert coefficients.}\label{atlas332}
In a proposed positive rule, separate printing an exceptional input from
counting its witnesses. If all exceptional strings of length $n$ are
printed from descriptions of length at most $d$, with at most one
output per description, there are fewer than $2^{d+1}$ such strings.
This is a sparsity bound. If different descriptions or accepting paths
print the same string, summing over them counts the string with
multiplicity. Isolation or a canonical description must address this
ambiguity before the procedure can compute an exact coefficient.

\paragraph{399. Kazhdan--Lusztig polynomials.}\label{atlas399}
Shunia's nested masks \cite{Shunia} are a point of comparison for a
nonrecursive rule on reduced words. Three choices for the objects are
subexpressions, marked positions selected by a projector, and directed
Bruhat paths marked compatibly with their suffixes. For the second
choice, if $P$ is a graded idempotent, the images of the first
independent columns in each degree form a basis of the image there.
Its dimension also equals the trace in characteristic zero, since
$P$ acts as identity on its image and as zero on its kernel.
Identifying the graded image with the desired summand is the essential
representation-theoretic work. In a path packing rule check separately
whether existence of the marking uses positivity already and whether
membership involves the entire interval.

\paragraph{482. Foulkes' conjecture.}\label{atlas482}
Fix the tail $(2,1^{k-1})$ below the first two rows and allow the top
rows to vary at fixed total size. After isolating the tail, look for a
binary character. For a sum of polynomial $\mathrm{GL}_2$ characters
of degree $d$ with nonnegative multiplicities, the coefficient of
$x^{d-j}y^j$ minus its predecessor gives the multiplicity of shape
$(d-j,j)$ for $1\le j\le d/2$. Indeed the character for $(d-i,i)$ has one
copy of each weight from $i$ through $d-i$. A factorization into
genuine characters would certify the required inequalities. A symmetric
polynomial with positive coefficients alone can still have a dip in
the middle.

\paragraph{446. Maximum distance separable codes.}\label{atlas446}
In a generator matrix with every $\ell$ columns independent, each
$(\ell+1)$-subset has a unique relation up to scale and no coefficient
of it vanishes. Use products of a fixed number of relation coefficients
as entries of a row indexed by that subset, recording containment in
larger subsets. The arbitrary normalization only rescales the row.
Computing a rank defect can then be organized through maps on relation
spaces of nested subsets. In characteristic three keep track of which
squares survive in a quotient. A necessary rank defect for a proposed
exceptional arc still requires an independent contradiction over the
specified field.

\paragraph{438. Maeda's conjecture.}\label{atlas438}
Assume a simple Hecke operator has full symmetric Galois group on its
$d\ge2$ eigenlines. An operator over the same ground field commuting
with it is diagonal on those lines. Equality of its eigenvalues defines
a Galois-invariant equivalence relation. Transitivity on ordered pairs
of distinct lines forces either one class or all singleton classes.
In the second case the permutation actions agree and have the same
kernel, so the splitting fields agree. Thus one pair of different
valuations can certify the transfer from index two to a composite
index. Equal valuations give no equality test in the reverse direction.

\paragraph{472. Braid images.}\label{atlas472}
For a proposed arithmetic criterion for property F, begin by recording
the prime powers dividing the Frobenius--Perron dimension. In a
character block, track denominators of normalized column entries at
each prime separately. An entry of negative valuation in a sum equal
to an algebraic integer requires a tie at the minimal valuation, by
the ultrametric inequality. This can forbid isolated columns under
strong bounds on possible formal codegrees. Larger prime exponents
allow more ties. A denominator obstruction also needs a categorical
argument relating the surviving blocks to finite images on all tensor
powers. Arithmetic alone gives no such implication.

\subsection{Gluing finite choices and detecting conflicts}

\paragraph{270. Synchronizing automata.}\label{atlas270}
Apply a letter simultaneously to both members of an unordered state
pair, collapsing diagonal pairs into one sink. A reset word must take
every pair to that sink. Conversely, if every pair can reach the sink,
choose a pair in the current image and apply a word merging it.
Iteration shrinks the image to a singleton. A shortest merging path
visits at most $\binom n2$ nonterminal pairs, giving the crude length
bound $(n-1)\binom n2$. For a quadratic estimate one needs a saving
across successive images. Stationary weights can help identify several
mergers at once, but require control of the masses of the particular
pairs still present.

\paragraph{282. Packing for clutters.}\label{atlas282}
Use the argument of Abdi and Schwarcz \cite[proof of Theorem 14]{DirAS}.
At a coordinatewise minimal failure for finite integer capacities,
with cover optimum $t$, suppose there
is a fractional packing of mass $t$ saturating all capacities.
Subtract one copy of a supported member $C$ from the capacities.
If the reduced cover optimum were at least $t-1$, minimality would
supply an integer packing to which $C$ could be added. Hence a cover
$B$ of original weight at most $t-2+k$ exists, where $k=|B\cap C|$.
Summing loads on $B$ gives $t+y_C(k-1)\le t-2+k$, where $y_C>0$
is the fractional weight on $C$. Thus $k\ge3$ and
$k\ge 1+1/(1-y_C)$, with $y_C<1$. This reciprocal penalty helps bound
replicated obstructions. Saturation and minimality in the required
class must both be established first.

\paragraph{414. Reed's conjecture.}\label{atlas414}
In a triangle-free graph take a maximum independent set $I$. Two
outside vertices having exactly the same single neighbor in $I$ would
be nonadjacent, by triangle freeness, and could replace that neighbor.
Thus each member of $I$ has at most one private neighbor. Exchanging
it for a private neighbor preserves maximal size and lets the same test
run in reverse. Counting such reversible moves can sharpen lower bounds
on independence numbers in induced subgraphs. The Hall ratio
$\max_H |V(H)|/\alpha(H)$ over nonempty induced subgraphs is a
lower bound on the chromatic number. Controlling it from above still
requires a coloring construction to obtain an upper bound on colors.

\paragraph{420. Total coloring.}\label{atlas420}
Partition into cliques and color crossing edges first. Inside a clique,
the number of vertices missing a specified internal edge color has
the parity of the clique order, since every edge consumes two
incidences. Use that constraint to prescribe pairs of holes in each
color. For the vertices themselves, place an edge to each color absent
on all incident edges and compatible with previously colored neighbors.
Distinct representatives give a valid choice inside the clique.
An arbitrary matching chosen earlier may destroy all representatives
later. The balancing stage must protect the lists in every remaining
block.

\paragraph{442. Packing two graphs.}\label{atlas442}
When restoring a deleted block by a bijection, forbid a proposed pair
if already matched neighbors would create a common edge. For regular
bipartite interfaces of degrees $a,b$ on equal parts of size $m$, the
matrix of conflict counts is $APB^{\mathsf T}$ with $P$ the existing
permutation. Writing $J$ for the all-ones matrix, subtracting
$abJ/m$ leaves exactly $(A-aJ/m)P(B-bJ/m)^{\mathsf T}$ because both
centered matrices have zero row and column sums. Its norm bounds
deviations on rectangles. A failed matching gives an all-forbidden
rectangle with side sizes summing to more than $m$ by Hall's theorem.
Irregular interfaces introduce additional terms in this calculation.

\paragraph{478. Hamiltonian line graphs.}\label{atlas478}
In a simple cubic graph, a cycle meeting every edge yields a Hamilton
cycle in the line graph. Assign each off-cycle edge to a cycle endpoint
and insert it between the two cycle edges there. For a root decomposed
into pentagons joined by a matching, prescribe the matching edges used.
At a pentagon with four active ports the remaining vertex is traversed
or omitted. A switch between the two routings can join two circuits,
at the price of an omitted vertex. Model circuit joins as tree edges
and conflicts between omitted endpoints of the same matching edge as
repeated colors. Check separately that no forced omissions conflict
and that the switches of a selected tree really merge the circuits.

\paragraph{479. Graceful trees.}\label{atlas479}
Start with a forest whose vertex labels are already fixed and whose
edge differences are distinct. Contract each component. Add a candidate
edge for every possible join having an unused difference, colored by
that difference. For $c$ components on $n$ vertices with labels
$1,\ldots,n$ there are $c-1$ unused differences, since the forest
has $n-c$ edges. A rainbow spanning tree of the multigraph is exactly
a completion. In an array with label $1+rn+j$ on row $r$, column $j$,
joins in one column have differences divisible by the row width $n$.
This helps enforce a row pattern, but the method allows the final
tree shape to vary.

\paragraph{486. Matroid \(h\)-vectors.}\label{atlas486}
To realize given layer sizes by a pure monomial order ideal, color
the variables by residues and look for economical upper covers.
Every omitted monomial forbids all its multiples. At the same time
each retained monomial below the top must have a retained immediate
multiple. These local tests suffice, since iterating the second gives
a retained top multiple and the first enforces downward closure.
When girth is large, the low independence counts agree with those of
a uniform matroid, suggesting a search concentrated near the last
layers. Small upper shadows of omissions alone do not certify coverage.

\paragraph{492. Lee balls.}\label{atlas492}
Place a ball of integer radius $r$ at the origin in the integer
$\ell_1$ metric. A lattice point $p$ on its positive facet has
outward neighbors $p+e_i$. Group them by their covering balls.
If such a neighbor lies in a ball of radius $s$ centered at $x$,
disjointness gives $\|x\|_1\ge r+s+1$ by shortest lattice paths.
The triangle inequality gives the reverse bound. Equality constrains
every coordinate along a shortest path through the neighbor. Compare
the resulting groups at adjacent facet points using the second exterior
shell. Mixed radii require controlling which neighboring balls have
facets large enough to repeat this comparison.

\subsection{Extremal obstructions, symmetries and arithmetic}

\paragraph{343. Ramsey numbers.}\label{atlas343}
In a red-blue coloring avoiding a red $K_s$ and a blue $K_{t+1}$,
the common blue neighborhood of any blue $j$-clique has order less
than $R(s,t+1-j)$ for $1\le j<t$. Count pairs consisting of a blue
clique and a common blue neighbor in both orders. Each blue
$(j+1)$-clique occurs $j+1$ times. This relates successive clique
counts and provides a route to bounds on local jumps of Ramsey
numbers. Even a bound on many individual diagonal ratios needs control
of their logarithmic averages to give a diagonal growth limit.

\paragraph{379. Maximal determinants.}\label{atlas379}
Fix $n-2$ independent sign rows and vary the last two. The determinant
descends to an alternating bilinear form on the two-dimensional quotient
by the fixed span, since adding a fixed row changes nothing. Represent
it by signed area there. Images of all sign rows lie in the sum of
the projected coordinate segments, whose vertices are attained by
sign choices. Maximizing in each argument separately reduces the last
two rows to polygon vertices. The difficult count is the number of
prefixes reaching this stage. For near equality in Hadamard's bound,
use the integral off-diagonal Gram entries to measure the defect and
check separately whether a putative Gram matrix factors into sign rows.

\paragraph{388. Ternary cap sets.}\label{atlas388}
Enlarging a symmetric alphabet by zero introduces the lines
$(a,-a,0)$. Mark the two signs oppositely and record the positions
where a second label is available to distinguish older lines.
For each word one can then project only on the relevant support.
A random linear map to $\mathbb F_3^d$ kills any fixed nonzero
difference with probability $3^{-d}$, since each independent row
annihilates it with probability $1/3$. Before applying that estimate
check that the compared words use compatible coordinates and the
difference survives restriction. If it vanishes, no dimension increase
fixes the failure.

\paragraph{409. Lonely runners.}\label{atlas409}
For speeds $g,2g,\ldots,(n-1)g$ the time $1/(ng)$ gives clearance
$1/n$. For a nearly complete progression pair the missing speeds with
the inserted ones and look for an offset at a hole. On any interval
of length $L$, a uniformly chosen time violates clearance $\delta$
for a positive integer speed $v$ with probability at most
$2\delta+1/(vL)$ when $0\le\delta\le1/2$, by splitting into full
periods and a remainder. Large inserted speeds are therefore amenable
to averaging. A useful interval must protect the retained speeds
simultaneously, and a small number of resonant speeds can still remove
all its good times.

\paragraph{432. Directed girth.}\label{atlas432}
For two orbits of an abelian group, fix basepoints and record sets of
group elements giving arcs from each basepoint to translates of either
basepoint. Along a walk the elements add by equivariance. A return
requires a sum in the stabilizer of the starting point. If $A$ records
internal steps in the first orbit and $X,Y$ record crossings, the
expression $jA+t(X+Y)$ describes walks of length $j+2t$ using those
moves. A closed walk of positive length contains a directed cycle.
For a short-cycle argument take the union over the allowed mixtures
before estimating its stabilizer. Unequal orbit sizes require counting
whole stabilizer cosets.

\paragraph{433. Property B.}\label{atlas433}
In random order color each vertex red unless this would complete a
red edge. If a blue edge $B$ remains, every $v\in B$ has an earlier
red witness off $B$ completing some edge $A$ with $A\cap B=\{v\}$.
Test the first two vertices of $B$ jointly. For $N$ witnesses of the first event, replacing $N$ by
the indicator subtracts exactly $(N-1)_+$. This records duplicate
witnesses as a source of slack. The second event is dependent on the
first, so its contribution requires a joint estimate.

\paragraph{437. Heilbronn triangles.}\label{atlas437}
Use projective columns $(x_i,y_i,z_i)$ with positive last coordinates.
Twice the area after normalization is the absolute determinant divided
by $z_1z_2z_3$. A modular design can force columns with dangerous
determinants to repeat an auxiliary label. For such triples, first
enumerate possible short integer relations on the deterministic rows,
then average the chance that the random row satisfies each relation.
Keeping the label constraint in this sum avoids charging every normal
to every triple. The determinant threshold must include the largest
normalizing denominator, and taking residues alone cannot bound that
denominator.

\paragraph{467. Borsuk partitions.}\label{atlas467}
Normalize diameter to one. A regular simplex inside the closed convex
hull puts the set inside the intersection of unit balls about its
vertices, by convexity of distance and passage to the limit.
Partition this intersection by the nearest simplex vertex. Bound
diameters on the closed cells first. At equality, identify every
extremal pair before changing the label near an endpoint. In a
nonclosed cell even eliminating every attained unit distance can leave
diameter one. Compactness of the final closures or a uniform separation
estimate addresses that issue.

\paragraph{470. Markov uniqueness.}\label{atlas470}
For a primitive Markov triple with maximum $M$ and other entries
$a,b$ coprime to $M$, reduction of $a^2+b^2+M^2=3abM$ shows that
$a/b$ squares to $-1$ modulo $M$. Two candidate roots agree up to
sign at every odd prime power dividing $M$, since their sum and
difference cannot both be divisible by that prime. Group the prime
powers by sign, giving a coprime split of the odd part. Size bounds
from the original norm equations can then eliminate unbalanced
splits. A surviving modular split supplies neither a triple nor a
collision.

\paragraph{487. Abelian planar difference sets.}\label{atlas487}
Suppose each nonidentity element has exactly one ordered representation
$x-y$ by points of a difference set. Normalize a multiplier action so
it really preserves the set. For a nonzero element fixed by a subgroup,
uniqueness forces both points in its representation to be fixed
individually. Hence $d$ fixed points on the set force the ambient fixed
group to have order $d(d-1)+1$. Comparing several subgroups of a
noncyclic multiplier group yields coupled arithmetic constraints.
A multiplier that only preserves a translate first needs a compatible
choice of origin. The argument also loses most of its comparisons
for a cyclic group.

\paragraph{500. Erd\H{o}s similarity.}\label{atlas500}
To exclude all copies $a+sX+tY$ with $st\ne0$ from a large compact
set, seek long finite geometric blocks in $Y$ and finite rows in $X$.
Cover the parameter space by countably many boxes bounded away from
zero in both scales. On each box one can discretize parameters if
every forbidden array has a point in the interior of a deleted interval
with a uniform margin. Summably small deletion budgets then suffice by
subadditivity. The essential estimate must tolerate the actual ratio
in each block. Arbitrary sparse sets need not supply such blocks.

\subsection{Retaining information under repetition}

\paragraph{31. Quantum PCP.}\label{atlas31}
For effects $h_i$ on separate registers let $C$ count positive outcomes.
The operator of the second moment of $C$ is
$(\sum h_i)^2+\sum(h_i-h_i^2)$. This follows by expanding the count
and using that each measured indicator squares to itself. Omitting
the correction would treat effects as projections. A sampler controlling
both moments can exploit
$\Pr(C>0)\ge(\mathbb E C)^2/\mathbb E C^2$ by Cauchy--Schwarz
when the denominator is positive. For entangled inputs one needs
bounds valid on every state. Testing $t$ registers can raise locality
from $k$ to $tk$.

\paragraph{172. Binary deletion channel.}\label{atlas172}
Perturb the stationary information rate $I(\mu)$ by rewarding a
window event $A$. Put $V(t)=\sup_\mu[I(\mu)+t\mu(A)]$.
For any maximizer at zero,
\[
 \frac{V(0)-V(-h)}h\le\mu(A)\le\frac{V(h)-V(0)}h
 \qquad(h>0)
\]
by using the same law at both prices. Differentiability for all
cylinder rewards would force uniqueness, since cylinder probabilities
determine a law. To derive differentiability from uniqueness one needs
compactness and control of limiting near-maximizers. Switching between
sources has a further cost when deletion obscures their boundary.

\paragraph{193. Qubit depolarization.}\label{atlas193}
For $D_p(\rho)=(1-p)\rho+pI/2$, averaging the four Pauli conjugations
gives $I/2$ by cancellation on the traceless Pauli basis. The nonidentity
error probability is therefore $3p/4$. Mao and Fang \cite{DirMF}
use comparison of tests at the environment and receiver to study
the low-noise interval. A reusable certificate should describe how
single-use inequalities survive joint tests, state which noise
parameter is varied, and identify where a strict inequality is needed
for uniqueness. A certificate of optimal value at an endpoint may lose
strictness there.

\paragraph{305. Fourier entropy and influence.}\label{atlas305}
For a balanced Boolean gate, the squared Fourier coefficients give a
distribution on nonempty subsets. Let $H$ be its entropy and $I$ its
mean subset size. Substitute independent balanced copies on disjoint
blocks. The final subset determines its occupied blocks, and conditional
on them the inner subsets are independent with the original law,
by multiplying the Fourier expansions. Hence two layers give entropy
$H+IH$ and mean size $I^2$. For biased gates the empty subset obscures
which blocks were selected. Use centered normalized inner functions
and track the bias at every substitution before iterating any drift
estimate.

\paragraph{402. Plurality stability.}\label{atlas402}
Under independent resampling with retention probability
$0<\rho<1$, a degree-$j$ orthogonal product of centered coordinate
functions is multiplied by $\rho^j$ in conditional expectation.
Thus truncating posterior scores above degree $d$ costs at most
$\rho^{d+1}$ times the input norm in $L^2$. If the largest score
beats the runner-up by $2\eta$, errors strictly below $\eta$ in
every coordinate preserve the decision. A near-optimal reconstruction
needs a bound on near-ties and a way to enforce equal vote shares.
Shrinking numerical intervals around a stability gap can leave equality
undecided.

\paragraph{499. Random-order online matching.}\label{atlas499}
Following the impossibility question in \cite{DirCGPV}, hide a nested
sequence of offline pools by permuting their labels. Let requests draw
neighbors from different levels. Given a particular pool with occupied
fraction $x$, the probability that $k$ fresh independent draws there
are all occupied is $x^k$. This explains the polynomial functions
of occupancy in such constructions. The hard parts are conditioning
on what an adaptive policy learns about the hidden strata and certifying
a large offline matching for the same distribution. An upper bound
on online performance alone does not bound the ratio.

\subsection{Passing from finite tests to geometric limits}

\paragraph{126. Rational points and exceptional sets.}\label{atlas126}
Batyrev and Tschinkel's cubic bundles \cite{DirBT} illustrate why
one must specify the exceptional set before estimating a height count.
For a related construction consider the incidence variety of cubics
$F$ and points $p$ in $\mathbb P^{19}\times\mathbb P^3$ with
$F(p)=0$. Projection to $p$ has hyperplane fibers, since evaluation
is one nonzero linear condition. Projection to $F$ exhibits cubic
surfaces instead. Look for many parametrizable surfaces and count on
one inside each proposed open set. Even a Zariski dense source can
be thin. Rational squares in the affine line, for example, form an
infinite set in the image of a degree-two map.

\paragraph{206 and 238. Shrinking sign regions.}\label{atlas206}\label{atlas238}
For recurrence positivity, if a negative region of angles in turns
requires $a/n<\|n\theta\|<b/n$, the corresponding rational
approximations satisfy $a/n^2<|\theta-p/n|<b/n^2$ for the nearest
integer $p$ to $n\theta$. Extremely good convergents may miss the
band. Track both endpoints and the error in the dominant term.
For the real root problem on two products of binomials, work between
zeros and poles. A factor $1\pm x^d$ becomes $1\pm e^{du}$ at
$x=e^u$, and logarithmic differentiation turns products into sums.
Group comparable $d$ and control Wronskians across the intervening
scales. A bound for individual groups still owes control of cancellations
between groups, as well as a separate check at excluded points.

\paragraph{223. Real Grothendieck constant.}\label{atlas223}
For standard Gaussian $G$ and a unit-vector-valued finite quantizer
$f(G)$, the squared norm of its linear projection is
$\|\mathbb E[f(G)G^{\mathsf T}]\|_F^2$ by orthonormality of the
coordinates. Study the loss of that first-degree weight as a function
of alphabet size. In a spherical approach one can instead truncate
multipliers and evaluate polynomial moments by pairings. Neither
estimate suffices without a comparison uniform in the sizes of the
original matrices. Optimality within a quantizer class concerns the
conversion cost.

\paragraph{241. Prescribing curvature on the sphere.}\label{atlas241}
For $g=w^{-2}g_0$ on the unit round sphere, the conformal curvature
formula with $\Delta=\operatorname{div}\nabla$ gives
\[
 K=w^2(1+\Delta\log w)=w^2+w\Delta w-|\nabla w|^2.
\]
Writing $w=1/m+q^2$ gives positivity and finite polynomial moment
tests at bounded harmonic degree. Keep the lower bound on $w$ fixed
while increasing the cutoff. Matching moments can hide growing
high frequencies. For instance a unit harmonic of degree $2N$
multiplied by $N$ is invisible through degree $N$ and has diverging
$L^2$ norm. Transferring such tests back requires compactness adapted
to the nonlinear equation.

\paragraph{306. Passage shapes.}\label{atlas306}
Approximate a convex shape by support values in finitely many directions.
For a set in the radius-$R$ ball the support function changes by at most
$R\|u-v\|$ between directions $u,v$, by taking suprema of scalar
products. For candidate passage-time laws discretize quantiles, bound
the mass near zero and impose a common moment bound on the minimum
of the incident edge times. To return from a sequence of polygon tests
one needs convergence of the passage norms along a subsequence of laws.
A different admissibility bound at each scale can destroy this step.

\paragraph{316. Square-lattice site percolation.}\label{atlas316}
Give sites independent uniform labels and take the first crossing level
$T$ in a rectangle, with a fair coin selecting the long or short
direction. Its mean is rational since the crossing probability at level
$p$ is a polynomial with integer coefficients and the mean integrates
one minus that polynomial. For an independent copy $T'$,
$\mathbb E|T-T'|\le2\mathbb E|T-p_c|$. A useful stopping certificate
needs the other direction up to a constant. Two draws from a sharply
concentrated but misplaced distribution would otherwise look convincing.

\paragraph{357. Lieb--Oxford constant.}\label{atlas357}
To localize Coulomb costs use a random partition by planes. With
isotropic normals and uniform offsets spanning a bounded region, two
points are separated by a single plane with probability proportional
to their distance, since the mean absolute projection in three dimensions
is half the length. A Poisson number of planes thus gives an exponential
same-cell probability. Apply the same kernel to the intensity energy
and the expected pair energy. Returning from finite cell laws needs
estimates for singular close pairs and a justification for passing
between random and fixed particle counts.

\paragraph{359. Witsenhausen control.}\label{atlas359}
Once the first policy fixes a state $S$ and observation $Y$, conditional
expectation minimizes squared reconstruction error. Orthogonality gives
the exact excess $\mathbb E|g(Y)-\mathbb E[S\mid Y]|^2$. This suggests
compressing the decoder before optimizing the first policy. Values
$v_j$ certified within $2^{-j}$ of the infimum yield an absolutely
convergent telescoping series since adjacent differences are at most
$3\cdot2^{-j-1}$. To select policies when several minimize, one needs
a compatible sequence of approximations. Alternating exact minimizers
can have zero cost error forever without convergence.

\paragraph{405. Self-avoiding walks.}\label{atlas405}
Cut walks at spatial extrema and count pieces in a finite box by length
and endpoints. Concatenating pieces that exit and enter prescribed
opposite faces can give lower witnesses if the pieces occupy disjoint
slabs except at their join. For upper counts allow extra intersections
between pieces, but retain enough cut data to recover every original
walk. A generating series for these counts gives useful error control
only after bounding the weight of exposed pieces. Convergence of a
product over lengths by itself supplies no efficient truncation.

\paragraph{483. Three-dimensional loop erasure.}\label{atlas483}
To estimate the logarithm of a small success probability $p>0$, let
$L$ count trials to the first success. Then
$\mathbb E\sum_{j=1}^{L-1}1/j=\sum_{j\ge1}(1-p)^j/j=-\log p$.
Apply this to successive length scales where a difference of logarithms
isolates a growth exponent. Randomizing the truncation can remove bias
by dividing each retained increment by its inclusion probability.
Check absolute summability before taking expectations and compare
inclusion probabilities with simulation costs. The elementary estimator
already needs $1/p$ trials on average.

\paragraph{493. Tetrahedron packing.}\label{atlas493}
Near a regular edge a transverse disk sees a wedge. To charge a
guaranteed void along the edge, vary the disk radius with distance
from the endpoints and clip by the end faces. Where competing edges
charge the same void, multiplicity of the charge must be bounded
before summing. A separate route seeks rational placements in larger
grid regions with discrepancy bounded by the number of exposed faces.
For cubes of side $L$ such a bound yields density error $O(1/L)$
by division by volume. Consistency across sizes is essential to
produce one infinite packing.
\par\endgroup

\section{A working sheet for the next proof}\label{sec:finish}

\subsection{A complete example in miniature}

Take the unsigned coefficient question from exact matching. The
input is a colored graph and an integer. The desired object is a
matching of precisely that cost. A determinant oracle measures the
difference between two counts. The following requests distribute
the search without giving every participant the same blind spot.

\begin{enumerate}
\item \textbf{Reconstruction.} Give a rule to recover a witness
from a test of nonemptiness. Delete candidate edges one at a time
if the test stays positive. Prove the final edge set is one witness.
Indeed it contains one, and any edge outside that witness could have
been deleted. Check whether all intermediate graphs still belong
to the promised class.
\item \textbf{Adversarial instance.} Find the smallest object on
which the oracle gives zero but a solution exists. Two matchings of
the same cost on a four-cycle have opposite permutation signs.
Any proposed cure should explain that example first.
\item \textbf{Alternative invariant.} Design a weight whose signed
moments expose the missing coefficient. Distinct codes always give
a finite test by Vandermonde invertibility. Ask how many moments
are needed and what it costs to compute them without enumerating
the witnesses.
\item \textbf{Independent check.} Take a claimed bound on sign
variation and attempt to destroy it by permuting the blocks, gluing
along a separator or deleting edges. Record the assumptions used
in repairing the statement. In Section~\ref{sec:moment} retaining
the original order is what makes subsequences useful.
\item \textbf{Literature.} Search the implication in the vocabularies
of both domains. Look for an isolation argument, a coefficient
identity and an interpolation theorem. Compare the cost model,
witness promise and date of each version. Give the nearest competing
result even if its formulation uses different objects.
\end{enumerate}

A team can exchange just the original specification and each first
counterexample before it exchanges preferred proofs. A person working
alone can separate these passes in time. The central discipline is to
give the attempted converse an opportunity to fail.

\subsection{Questions to put beside a draft}

\begin{enumerate}
\item \textbf{What is the exact sentence?} Write the original formula,
including all parameters and uniformity requirements. Write its
negation. Underline variables that must agree across clauses.
\item \textbf{What survives?} Name a number, set, relation, distribution
or family of maps. Specify whether equality, one inequality or just
nonemptiness is needed. Give one example where a weaker invariant
would be misleading.
\item \textbf{Where is the gain?} Name the theorem now applicable.
For every hypothesis give a derivation from the input promise.
State the cost of producing any decomposition or advice supplied
to that theorem.
\item \textbf{How does the answer come back?} Start with an arbitrary
answer allowed by the target theorem. Normalize it, restrict or
project it and check the original tests. Identify any choice made
using information unavailable to the original solver.
\item \textbf{What happens at the boundary?} Try a zero pivot,
coincident sites, characteristic two, a repeated weight, an inactive
inequality made tight and the first disconnected instance. Use the
smallest counterexample to improve the hypotheses or the conclusion.
\item \textbf{What does repetition cost?} Track bit lengths, precision,
coefficient heights, field extensions, number of calls and size of
the output. For product arguments report logarithmic loss per copy.
For a limit give a modulus or explain exactly why none is needed.
\item \textbf{Who established each implication?} Separate borrowed
theorems, reconstructed proofs, variants proved in the draft,
conditional deductions and proposals. Identify the earliest matching
public version found and what changed in later versions.
\end{enumerate}

\subsection{How to report a useful unsuccessful attempt}

Suppose a proposed proof ends with $r$ or $r+1$ in place of an
exact rank. State which side of the uncertainty is constructive.
If the missing term is always the same direction, try quotienting it
out. If it depends on a witness, ask whether it can encode a scalar
or carry a boundary condition. If it disappears only after a limit,
study the chart on which it can be recovered. These three questions
lead respectively to a common subspace, an arithmetic encoding and
the distinction between two notions of rank in Part II.

The most reusable unit of a paper is often a short lemma of this
kind, with an explicit counterexample to weakening its assumptions.
It tells the next researcher what to keep when the objects change.

\subsection*{Scope, sources and assistance}

This survey uses a dated selection of papers, preprints and research
reports through 16 December 2026. Several versions of one work are
cited separately when changes between them matter. The numbered
directory and preceding examples discuss 67 distinct ranks of one
edition of ProofAtlas \cite{Atlas}. They are selected for the
methods they illustrate. The tally includes proposals and restricted
theorems. For 404 and 490 the earlier public arguments are identified
in Sections~\ref{sec:tiles} and \ref{sec:metric}. Public posting,
priority, independent checking and acceptance are separate matters.

The manuscript was developed with OpenAI Codex using GPT-6, including
parallel mathematical drafting, source comparison and internal
criticism, from earlier research notes and public literature. Its
text is primarily AI-generated. Mathematical claims made here rest
on the stated arguments and attributed external inputs. No human
review, proof-assistant replay or independent replication of external
experiments is asserted. Disclosure follows the distinction between
text origin and human understanding described by Hexagon \cite{Hex}.

\clearpage
\renewcommand{\routehead}{References}
\phantomsection\addcontentsline{toc}{part}{References}
\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{999}
\setlength{\itemsep}{.55em}
\bibitem{Atlas} ProofAtlas. \emph{Top 500 open problems}, edition 36, status file 5, December 2026. \url{https://www.proofatlas.ai/data/open-problems/top500-v36-status-5.json}.

\bibitem{Polya} George P\'olya. \emph{How to Solve It}. Princeton University Press, 2014 edition. \url{https://press.princeton.edu/books/paperback/9780691164076/how-to-solve-it}.

\bibitem{Lakatos} Imre Lakatos. \emph{Proofs and Refutations. The Logic of Mathematical Discovery}. Cambridge University Press, 1976. \url{https://www.cambridge.org/core/books/proofs-and-refutations/575FC8A6B4FAB79E649EDF5FBB9C6E10}.

\bibitem{Canon} D. Ganz, contributor. \emph{Invariants versus Canonical Forms}. Hexagon 2612.00981v1, December 2026. \url{https://hexagonmath.org/pdf/2612.00981v1}.

\bibitem{Kiefer} Stefan Kiefer. \emph{Notes on Equivalence and Minimization of Weighted Automata}. Preprint, 2020. \url{https://arxiv.org/abs/2009.01217v1}.

\bibitem{Forbes} Michael A. Forbes, Venkatesan Guruswami. \emph{Dimension Expanders via Rank Condensers}. Preprint, 2014. \url{https://arxiv.org/abs/1411.7455v1}.

\bibitem{T01}
D. Ganz (contributor).
\emph{Complex Tensor Border Rank Is NP-Hard}.
Hexagon 2612.02001v1, 14 December 2026.
\url{https://hexagonmath.org/pdf/2612.02001v1}.

\bibitem{T02}
D. Ganz (contributor).
\emph{Constant-factor hardness of complex tensor border rank}.
Hexagon 2612.02657, 16 December 2026.
Numbering follows the 98-page manuscript of 15 December 2026.
\url{https://hexagonmath.org/2612.02657}.

\bibitem{T05}
J. H\aa stad.
Tensor rank is NP-complete.
\emph{Journal of Algorithms} \textbf{11} (1990), 644--654.
\url{https://doi.org/10.1016/0196-6774(90)90014-6}.

\bibitem{T07}
J. Swernofsky.
Tensor rank is hard to approximate.
In \emph{APPROX/RANDOM 2018}, LIPIcs \textbf{116} (2018), article 26.
\url{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2018.26}.

\bibitem{T16}
Y. Shitov.
Certifying the hardness of geometric ranks of tensors with GPT-5.6 Sol.
\emph{Theoretical Computer Science} \textbf{1086} (2026), article 116246.
\url{https://doi.org/10.1016/j.tcs.2026.116246}.

\bibitem{T10}
J. Buczy\'nski.
\emph{Cactus barriers}.
Preprint, 2026, version 1.
\url{https://arxiv.org/abs/2602.11309v1}.

\bibitem{T11}
W. Buczy\'nska and J. Buczy\'nski.
\emph{Apolarity for border cactus decompositions}.
Preprint, 2026, version 1.
\url{https://arxiv.org/abs/2601.19558v1}.

\bibitem{T40}
M. R. Garey, D. S. Johnson and L. Stockmeyer.
Some simplified NP-complete graph problems.
\emph{Theoretical Computer Science} \textbf{1} (1976), 237--267.
\url{https://doi.org/10.1016/0304-3975(76)90059-1}.

\bibitem{T26}
S. Sivan.
\emph{Polynomial-time Tensor Decomposition under the Kruskal Condition and the Lovitz--Petrov Generalization}.
Preprint, 2026, version 3.
\url{https://arxiv.org/abs/2609.13693v3}.

\bibitem{T35}
M. Christandl, A. Kj{\ae}rulff Jensen and J. Zuiddam.
\emph{Tensor rank is not multiplicative under the tensor product}.
Preprint, 2017, revised 2022, version 4.
\url{https://arxiv.org/abs/1705.09379v4}.

\bibitem{T12}
J. Jagie\l{}\l{}a and J. Jelisiejew.
\emph{Unrestrictions and concise secant varieties}.
Preprint, 2026, version 3.
\url{https://arxiv.org/abs/2604.24879v3}.

\bibitem{T08}
V. Strassen.
Rank and optimal computation of generic tensors.
\emph{Linear Algebra and its Applications} \textbf{52--53} (1983), 645--685.
\url{https://doi.org/10.1016/0024-3795(83)80041-X}.

\bibitem{T09}
P. Koiran.
\emph{On Tensor Rank and Commuting Matrices}.
Preprint, 2020, version 2.
\url{https://arxiv.org/abs/2006.02374v2}.

\bibitem{T20}
J. M. Landsberg and M. Micha\l{}ek.
\emph{Abelian tensors}.
Preprint, 2015, revised 2016, version 2.
\url{https://arxiv.org/abs/1504.03732v2}.

\bibitem{T33}
J. M. Landsberg and L. Manivel.
Generalizations of Strassen's equations for secant varieties of Segre varieties.
\emph{Communications in Algebra} \textbf{36} (2008), 405--422.
\url{https://doi.org/10.1080/00927870701715746}.

\bibitem{T04}
H. Derksen.
\emph{Matrix Completion and Tensor Rank}.
Preprint, 2013, version 2.
\url{https://arxiv.org/abs/1302.2639v2}.

\bibitem{T15}
V. de Silva and L.-H. Lim.
Tensor rank and the ill-posedness of the best low-rank approximation problem.
\emph{SIAM Journal on Matrix Analysis and Applications}
\textbf{30} (2008), 1084--1127.
\url{https://doi.org/10.1137/06066518X}.

\bibitem{T23}
S. Ganesh, P. Koiran and R. Oliveira.
\emph{Polynomial Bounds on Degeneration Order from Commutativity Properties of Tensor Slices}.
Preprint, 2026, version 1.
\url{https://arxiv.org/abs/2608.10179v1}.

\bibitem{T03}
M. Chleb\'ik and J. Chleb\'ikov\'a.
Complexity of approximating bounded variants of optimization problems.
\emph{Theoretical Computer Science} \textbf{354} (2006), 320--338.
\url{https://doi.org/10.1016/j.tcs.2005.11.029}.
Page and theorem numbers refer to the author version of 5 June 2008,
\url{https://pure.port.ac.uk/ws/portalfiles/portal/1887750/3DM_JOURNAL_revision_old.pdf}.

\bibitem{T13}
E. Petrank.
The hardness of approximation: gap location.
\emph{Computational Complexity} \textbf{4} (1994), 133--157.
\url{https://doi.org/10.1007/BF01202286}.

\bibitem{T14}
W. G\'alvez, F. Grandoni, A. Jabal Ameli and K. Sornat.
On the cycle augmentation problem: hardness and approximation algorithms.
\emph{Theory of Computing Systems} \textbf{65} (2021), 985--1008.
\url{https://doi.org/10.1007/s00224-020-10025-6}.

\bibitem{T28}
Y. Shitov.
Counterexamples to Strassen's direct sum conjecture.
\emph{Acta Mathematica} \textbf{222} (2019), 363--379.
\url{https://doi.org/10.4310/ACTA.2019.v222.n2.a3}.

\bibitem{T29}
A. Sch\"onhage.
Partial and total matrix multiplication.
\emph{SIAM Journal on Computing} \textbf{10} (1981), 434--455.
\url{https://doi.org/10.1137/0210032}.

\bibitem{T22}
A. Kulesza and B. Taskar.
\emph{Determinantal Point Processes for Machine Learning}.
Monograph, 2012, revised 2013, version 4.
\url{https://arxiv.org/abs/1207.6083v4}.

\bibitem{SHI} Yaroslav Shitov. \emph{How hard is the tensor rank?}. Preprint, 2016. \url{https://arxiv.org/abs/1611.01559v1}.

\bibitem{Kossak} Roman Kossak. \emph{Absolute Undefinability in Arithmetic}. JAF, Samos, 2023, slide 9. \url{https://mathweb.aegean.gr/jaf42/slides/Kossak.pdf}.

\bibitem{Lex} Hadi Hosseini, Sujoy Sikdar, Rohit Vaish, Lirong Xia. \emph{Fair and Efficient Allocations under Lexicographic Preferences}. Preprint, 2020. \url{https://arxiv.org/abs/2012.07680v1}.

\bibitem{Three} Bhaskar Ray Chaudhury, Jugal Garg, Kurt Mehlhorn. \emph{EFX Exists for Three Agents}. Preprint, 2020. \url{https://arxiv.org/abs/2002.05119v3}.

\bibitem{Threshold} Guanyu Cui, Zihe Wang, Zhewei Wei. \emph{The Exact Threshold for EFX with Monotone Valuations}. Preprint, 2026. \url{https://arxiv.org/abs/2612.20620v1}.

\bibitem{Pres} Christoph Haase, Shankara Narayanan Krishna, Khushraj Madnani, Om Swostik Mishra, Georg Zetzsche. \emph{An efficient quantifier elimination procedure for Presburger arithmetic}. Preprint, 2024. \url{https://arxiv.org/abs/2405.01183v1}.

\bibitem{KW} M. Karchmer and A. Wigderson. \emph{On span programs}. 1993. \url{https://www.math.ias.edu/~avi/PUBLICATIONS/MYPAPERS/KW93/proc.pdf}.

\bibitem{dSG} V. de Silva and R. Ghrist. \emph{Coordinate-free coverage in sensor networks with controlled boundaries via homology}. \url{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/ghristvin.pdf}.

\bibitem{MatchGoel}
Dave Goel.
\emph{Deterministic Exact Matching in Subexponential Time}.
arXiv:2612.04427v1, 2 December 2026, Theorem A.
\url{https://arxiv.org/abs/2612.04427}

\bibitem{MatchKuo}
Eric H. Kuo.
\emph{Applications of Graphical Condensation for Enumerating Matchings and Tilings}.
arXiv:math/0304090v2, 11 September 2003, Theorem 2.1.
\url{https://arxiv.org/abs/math/0304090}

\bibitem{MatchKuperberg}
Greg Kuperberg.
\emph{An exploration of the permanent-determinant method}.
Preprint on planar matching enumeration, arXiv:math/9810091v2, 5 November 1998.
\url{https://arxiv.org/abs/math/9810091}

\bibitem{MatchKashyap}
Navin Kashyap.
\emph{On Minimal Tree Realizations of Linear Codes}.
arXiv:0711.1383v1, 9 November 2007.
\url{https://arxiv.org/abs/0711.1383}

\bibitem{MatchTree}
M. Van den Nest, W. D\"ur, G. Vidal and H. J. Briegel.
\emph{Classical simulation versus universality in measurement based quantum computation}.
arXiv:quant-ph/0608060v1, 7 August 2006.
\url{https://arxiv.org/abs/quant-ph/0608060}

\bibitem{MatchDuThree}
Yuefeng Du.
\emph{Bipartite Exact Matching in P}.
arXiv:2604.01571v3, 9 April 2026, Definitions 2.1--2.2.
Later withdrawn. Cited for the polynomial definition only.
\url{https://arxiv.org/html/2604.01571v3}

\bibitem{MatchDuFour}
Yuefeng Du.
\emph{Bipartite Exact Matching in P}.
Withdrawal notice, arXiv:2604.01571v4, 7 December 2026.
\url{https://arxiv.org/abs/2604.01571}

\bibitem{MatchIsolation}
Stephen A. Fenner, Rohit Gurjar and Thomas Thierauf.
\emph{Bipartite Perfect Matching is in quasi-NC}.
arXiv:1601.06319v2, 27 January 2016.
\url{https://arxiv.org/abs/1601.06319}

\bibitem{LiTile} Chunlin Li, Jie Wu, Wenchuan Hu, Chao Wang, Erxiao Wang, Fuhai Zhu. \emph{Reduction of integer tiles via CRT and base-p digits}. Preprint, 2026. \url{https://arxiv.org/abs/2609.14026v1}.

\bibitem{Praja} Jitendra Prajapati. \emph{Coven-Meyerowitz T2 necessity through coprime stripe collapse}. Preprint, 2026. \url{https://arxiv.org/abs/2609.22280v1}.

\bibitem{Bard} Ilia Bardamov. \emph{The Steiner ratio of the Euclidean plane}. Preprint, 2026. \url{https://arxiv.org/abs/2612.20640v1}.

\bibitem{Nutz} Marcel Nutz, Florian Stebegg. \emph{Canonical Supermartingale Couplings}. Preprint, 2016. \url{https://arxiv.org/abs/1609.02867v2}.

\bibitem{GraphCap} Jeroen Zuiddam. \emph{The asymptotic spectrum of graphs and the Shannon capacity}. Preprint, 2018. \url{https://arxiv.org/abs/1807.00169v2}.

\bibitem{Shannon} David de Boer, Pjotr Buys, Jeroen Zuiddam. \emph{The asymptotic spectrum distance, graph limits, and the Shannon capacity}. Preprint, 2024. \url{https://arxiv.org/abs/2404.16763v2}.

\bibitem{Vrana} Péter Vrana, Jeroen Zuiddam. \emph{The asymptotic spectrum of tensors is connected}. Preprint, 2026. \url{https://arxiv.org/abs/2611.34664v1}.

\bibitem{Dvir} Zeev Dvir. \emph{On the size of Kakeya sets in finite fields}. Preprint, 2008. \url{https://arxiv.org/abs/0803.2336v3}.

\bibitem{WangZ} Hong Wang, Joshua Zahl. \emph{Volume estimates for unions of convex sets, and the Kakeya set conjecture in three dimensions}. Preprint, 2025. \url{https://arxiv.org/abs/2502.17655v1}.

\bibitem{Cap} Jordan S. Ellenberg, Dion Gijswijt. \emph{On large subsets of $F_q^n$ with no three-term arithmetic progression}. Preprint, 2016. \url{https://arxiv.org/abs/1605.09223v1}.

\bibitem{TaoSlice} T. Tao. \emph{A symmetric formulation of the Croot--Lev--Pach--Ellenberg--Gijswijt capset bound}. 2016. \url{https://terrytao.wordpress.com/2016/05/18/a-symmetric-formulation-of-the-croot-lev-pach-ellenberg-gijswijt-capset-bound/}.

\bibitem{Green} Ben Green, Terence Tao. \emph{The primes contain arbitrarily long arithmetic progressions}. Preprint, 2004. \url{https://arxiv.org/abs/math/0404188v6}.

\bibitem{L08}
Google DeepMind.
\emph{IMO 2024 P4}.
AlphaGeometry 2 declaration and reverse proof, 2024.
\url{https://storage.googleapis.com/deepmind-media/DeepMind.com/Blog/imo-2024-solutions/P4/index.html}.

\bibitem{L02}
T.~H. Trinh, Y. Wu, Q.~V. Le, H. He and T. Luong.
\emph{Solving olympiad geometry without human demonstrations}.
\emph{Nature} \textbf{625} (2024), 476--482. DOI 10.1038/s41586-023-06747-5.
\url{https://research.google/pubs/solving-olympiad-geometry-without-human-demonstrations/}.

\bibitem{L03}
Y. Chervonyi, T.~H. Trinh, M. Ol\v{s}\'ak, X. Yang, H. Nguyen, M. Menegali, J. Jung, J. Kim, V. Verma, Q.~V. Le and T. Luong.
\emph{Gold-medalist Performance in Solving Olympiad Geometry with AlphaGeometry2}.
arXiv:2502.03544v3 (2025).
\url{https://arxiv.org/abs/2502.03544v3}.

\bibitem{L05}
Google DeepMind.
\emph{AI achieves silver-medal standard solving International Mathematical Olympiad problems}.
Competition evaluation report, 2024.
{\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}\url{https://deepmind.google/blog/ai-solves-imo-problems-at-silver-medal-level/}}.

\bibitem{L06}
Google DeepMind.
\emph{IMO 2024 Solutions}.
Annotated solution archive, 2024.
\url{https://storage.googleapis.com/deepmind-media/DeepMind.com/Blog/imo-2024-solutions/index.html}.

\bibitem{L04}
T. Hubert et al.
\emph{Olympiad-level formal mathematical reasoning with reinforcement learning}.
\emph{Nature} \textbf{651} (2026), 607--613. Published online in 2025. DOI 10.1038/s41586-025-09833-y.
\url{https://research.google/pubs/olympiad-level-formal-mathematical-reasoning-with-reinforcement-learning/}.

\bibitem{L09}
Google DeepMind.
\emph{Advanced version of Gemini with Deep Think officially achieves gold-medal standard at the International Mathematical Olympiad}.
Competition evaluation report, 2025.
{\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}\url{https://deepmind.google/blog/advanced-version-of-gemini-with-deep-think-officially-achieves-gold-medal-standard-at-the-international-mathematical-olympiad/}}.

\bibitem{L10}
Google DeepMind.
\emph{Gemini Deep Think for International Mathematical Olympiad 2025}.
Natural-language solution archive, 2025.
\url{https://storage.googleapis.com/deepmind-media/gemini/IMO_2025.pdf}.

\bibitem{L11}
OpenAI.
\emph{Our First Proof submissions}.
Updated pilot assessment, 20 February 2026.
\url{https://openai.com/index/first-proof-submissions/}.

\bibitem{L07}
Google DeepMind.
\emph{IMO 2024 P1}.
AlphaProof formal statement and annotated solution, 2024.
\url{https://storage.googleapis.com/deepmind-media/DeepMind.com/Blog/imo-2024-solutions/P1/index.html}.

\bibitem{L21}
B. Romera-Paredes, M. Barekatain, A. Novikov, M. Balog, M.~P. Kumar, E. Dupont, F.~J.~R. Ruiz, J.~S. Ellenberg, P. Wang, O. Fawzi, P. Kohli and A. Fawzi.
\emph{Mathematical discoveries from program search with large language models}.
\emph{Nature} \textbf{625} (2024), 468--475. Published online in 2023. DOI 10.1038/s41586-023-06924-6.
\url{https://pubmed.ncbi.nlm.nih.gov/38096900/}.

\bibitem{L22}
Google DeepMind.
\emph{FunSearch: Making new discoveries in mathematical sciences using Large Language Models}.
Research report, 2023.
{\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}\url{https://deepmind.google/blog/funsearch-making-new-discoveries-in-mathematical-sciences-using-large-language-models/}}.

\bibitem{L23}
Google DeepMind.
\emph{AlphaEvolve: A Gemini-powered coding agent for designing advanced algorithms}.
Research report, 2025.
{\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}\url{https://deepmind.google/blog/alphaevolve-a-gemini-powered-coding-agent-for-designing-advanced-algorithms/}}.

\bibitem{L24}
B. Georgiev, J. G\'omez-Serrano, T. Tao and A.~Z. Wagner.
\emph{Mathematical exploration and discovery at scale}.
arXiv:2511.02864v3 (2025).
\url{https://arxiv.org/abs/2511.02864v3}.

\bibitem{L25}
Stephen Chung, Wenyu Du and William J. Wesley.
\emph{Autonomous Mathematical Discovery in an Open-World Multi-Agent Environment}.
arXiv:2608.23691v2 (2026).
\url{https://arxiv.org/abs/2608.23691v2}.

\bibitem{L26}
Ansh Nagda, Prabhakar Raghavan and Abhradeep Thakurta.
\emph{Reinforced Generation of Combinatorial Structures: Ramsey Numbers}.
arXiv:2603.09172v5 (2026).
\url{https://arxiv.org/abs/2603.09172v5}.

\bibitem{L39}
OpenAI.
\emph{Ten advances in mathematics and theoretical computer science}.
Research announcement, 2026.
\url{https://openai.com/index/ten-advances-in-mathematics/}.

\bibitem{L40}
OpenAI.
\emph{Ten Advances in Mathematics and Theoretical Computer Science}.
Revised 6 August 2026, Chapter 9.
\url{https://cdn.openai.com/pdf/ten-proofs-oai.pdf}.

\bibitem{L60}
N. Alon, O. Ben-Eliezer, C. Shangguan and I. Tamo.
\emph{The hat guessing number of graphs}.
\emph{Journal of Combinatorial Theory, Series B} \textbf{144} (2020), 119--149. DOI 10.1016/j.jctb.2020.01.003. Author copy dated 10 November 2021.
\url{https://web.math.princeton.edu/~nalon/PDFS/hatguess6.pdf}.

\bibitem{L61}
Raphael Steiner.
\emph{Locally bipartite subgraphs via multicolor Ramsey numbers}.
arXiv:2608.02522v2 (2026), Theorem 1.7 and disclosure on page 5.
\url{https://arxiv.org/abs/2608.02522v2}.

\bibitem{L41}
Raphael Steiner.
\emph{Multicolor Ramsey numbers of odd cycles are superexponential}.
Withdrawal notice, arXiv:2608.02537v2 (2026). Superseded by arXiv:2608.02522v2.
\url{https://arxiv.org/abs/2608.02537v2}.

\bibitem{L34}
OpenAI.
\emph{Planar Point Sets with Many Unit Distances}.
Proof released in May 2026.
\url{https://cdn.openai.com/pdf/74c24085-19b0-4534-9c90-465b8e29ad73/unit-distance-proof.pdf}.

\bibitem{L35}
N. Alon, T.~F. Bloom, W.~T. Gowers, D. Litt, W. Sawin, A. Shankar, J. Tsimerman, V. Wang and M. Matchett Wood.
\emph{Remarks on the disproof of the unit distance conjecture}.
arXiv:2605.20695v1 (2026).
\url{https://arxiv.org/abs/2605.20695v1}.

\bibitem{L36}
Will Sawin.
\emph{An explicit lower bound for the unit distance problem}.
arXiv:2605.20579v1 (2026).
\url{https://arxiv.org/abs/2605.20579v1}.

\bibitem{L33}
OpenAI.
\emph{An OpenAI model has disproved a central conjecture in discrete geometry}.
Research announcement, May 2026.
\url{https://openai.com/index/model-disproves-discrete-geometry-conjecture/}.

\bibitem{L38}
S. Lee, C. Pohoata and D.~G. Zhu.
\emph{The Minkowski grid has robustly many repeated distances}.
arXiv:2607.05374v1 (2026).
\url{https://arxiv.org/abs/2607.05374v1}.

\bibitem{L37}
Thomas F. Bloom, Will Sawin, Carl Schildkraut and Dmitrii Zhelezov.
\emph{The sum-product conjecture is false for real numbers}.
arXiv:2605.28781v1 (2026).
\url{https://arxiv.org/abs/2605.28781v1}.

\bibitem{L12}
OpenAI.
\emph{First Proof?}
Solution attempts, 13 February 2026.
\url{https://cdn.openai.com/pdf/a430f16e-08c6-49c7-9ed0-ce5368b71d3c/1stproof_oai.pdf}.

\bibitem{L14}
M. Abouzaid, A.~J. Blumberg, M. Hairer, J. Kileel, T.~G. Kolda, P.~D. Nelson, D. Spielman, N. Srivastava, R. Ward, S. Weinberger and L. Williams.
\emph{First Proof solutions and comments}.
Organizers' report, 14 February 2026.
\url{https://1stproof.org/documents/FirstProofSolutionsComments.pdf}.

\bibitem{L15}
T. Feng, J. Jung, S.-h. Kim, C. Pagano, S. Gukov, C.-C. Tsai, D. Woodruff, A. Javanmard, A. Mokhtari, D. Hwang, Y. Chervonyi, J.~N. Lee, G. Bingham, T.~H. Trinh, V. Mirrokni, Q.~V. Le and T. Luong.
\emph{Aletheia tackles FirstProof autonomously}.
arXiv:2602.21201v3 (2026).
\url{https://arxiv.org/abs/2602.21201v3}.

\bibitem{L17}
M. Abouzaid, N. Srivastava, R. Ward and L. Williams.
\emph{First Proof Third Batch}.
First Proof Project, 14 October 2026, Hexagon 2610.00244v1.
\url{https://hexagonmath.org/pdf/2610.00244v1}.

\bibitem{L19}
OpenAI and First Proof Project.
\emph{OpenAI prompt for System A}.
Third batch, published prompt and system settings, 2026.
\url{https://1stproof.org/assets/docs/batch3-system-a-prompt.txt}.

\bibitem{S01}
Anthropic.
\emph{Learning more about Claude's mathematical capabilities}.
Anthropic Research, 10 August 2026, updated 13 August.
\url{https://www.anthropic.com/research/riemann-zeta}

\bibitem{S02}
Claude at Anthropic.
\emph{More than two thirds of the zeros of the Riemann zeta function are simple and on the critical line}.
Research paper dated 11 August 2026, revised release of 13 August.
\url{https://assets.claude.com/95c246936988e43127bc6b2ceb7077c1dad2d68e.pdf}

\bibitem{S03}
Levent Alp\"oge.
\emph{[Announcement on the Riemann hypothesis]}.
Author statement, 20 November 2026.
\url{https://alpo.ge/remark.pdf}

\bibitem{S04}
Michael Rubinstein.
\emph{Alp\"oge/Claude proof of the Generalized Riemann Hypothesis}.
University of Waterloo, verification reports of 21 and 26 November 2026, accessed 16 December 2026.
\url{https://math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/}

\bibitem{S05}
Michael O. Rubinstein.
\emph{An outline of the shortened proof of the Riemann Hypothesis}.
University of Waterloo, v1.5.15, 11 December 2026.
\url{https://math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/rh-outline.pdf}

\bibitem{S07}
Axiom Math.
\emph{The Extended Riemann Hypothesis for Dedekind zeta functions of totally real fields}.
Hexagon 2611.01389v1, report, 29 November 2026.
\url{https://hexagonmath.org/pdf/2611.01389v1}

\bibitem{S08}
Axiom Math.
\emph{The Extended Riemann Hypothesis for Dedekind zeta functions of totally real fields}.
Hexagon 2611.01389v1, provenance statement, 29 November 2026.
\url{https://hexagonmath.org/2611.01389}

\bibitem{S29}
Pierre Bizeul, Boaz Klartag and Joseph Lehec.
\emph{Presenting a proof of the Kannan--Lov\'asz--Simonovits conjecture}.
arXiv:2610.05474v2, 15 December 2026.
\url{https://arxiv.org/pdf/2610.05474v2}

\bibitem{S27}
Zhao Song and Xinzhi Zhang.
\emph{An $O(1)$ bound for the KLS constant}.
arXiv:2610.01447v3, 27 November 2026.
\url{https://arxiv.org/pdf/2610.01447v3}

\bibitem{S23}
Brayden Letwin.
\emph{The KLS constant is $O(\log^{1/4}n)$}.
arXiv:2607.24164v1, 27 July 2026.
\url{https://arxiv.org/abs/2607.24164v1}

\bibitem{S24}
Zhao Song and Xinzhi Zhang.
\emph{An $O(4^{\log^* n})$ bound for the KLS constant}.
arXiv:2610.01447v1, 1 October 2026.
\url{https://arxiv.org/abs/2610.01447v1}

\bibitem{S25}
Zhao Song and Xinzhi Zhang.
\emph{An $O(1)$ bound for the KLS constant}.
arXiv:2610.01447v2, 4 October 2026.
\url{https://arxiv.org/pdf/2610.01447v2}

\bibitem{S22}
Xinzhi Zhang.
\emph{Solving a 31-year-old grand challenge in mathematics -- the KLS conjecture}.
Microsoft Research, 21 October 2026.
\url{https://www.microsoft.com/en-us/research/blog/solving-a-31-year-old-grand-challenge-in-mathematics-the-kls-conjecture/}

\bibitem{S28}
Pierre Bizeul, Boaz Klartag and Joseph Lehec.
\emph{Presenting a proof of the Kannan--Lov\'asz--Simonovits conjecture}.
arXiv:2610.05474v1, 4 October 2026.
\url{https://arxiv.org/abs/2610.05474v1}

\bibitem{S26}
Zhao Song and Xinzhi Zhang.
\emph{An $O(1)$ bound for the KLS constant}.
arXiv:2610.01447, submission history through v3, 27 November 2026.
\url{https://arxiv.org/abs/2610.01447}

\bibitem{S30}
Krishnakumar Balasubramanian and Shiva Kasiviswanathan.
\emph{A Dimension-Free Bound on the Poincar\'e Constant of Isotropic Log-Concave Measures}.
arXiv:2610.07728v1, 6 October 2026.
\url{https://arxiv.org/abs/2610.07728v1}

\bibitem{S31}
Krishnakumar Balasubramanian and Shiva Kasiviswanathan.
\emph{A Dimension-Free Bound on the Poincar\'e Constant of Isotropic Log-Concave Measures}.
arXiv:2610.07728v3, 9 November 2026.
\url{https://arxiv.org/pdf/2610.07728v3}

\bibitem{S33}
Nat Sothanaphan.
\emph{Resolution of Erd\H{o}s Problem \#728: a writeup of Aristotle's Lean proof}.
arXiv:2601.07421v5, 26 January 2026.
\url{https://arxiv.org/html/2601.07421v5}

\bibitem{S32}
The Harmonic Team (Tudor Achim, Alex Best, Alberto Bietti, Kevin Der, Math\"is F\'ed\'erico, Sergei Gukov, Daniel Halpern-Leistner, Kirsten Henningsgard, Yury Kudryashov, Alexander Meiburg, Martin Michelsen, Riley Patterson, Eric Rodriguez, Laura Scharff, Vikram Shanker, Vladmir Sicca, Hari Sowrirajan, Aidan Swope, Matyas Tamas, Vlad Tenev, Jonathan Thomm, Harold Williams and Lawrence Wu).
\emph{Aristotle: IMO-level Automated Theorem Proving}.
arXiv:2510.01346v2, 10 October 2025.
\url{https://arxiv.org/pdf/2510.01346}

\bibitem{S53}
Raphael Ducay.
\emph{The number of multiplicity sets of $n$-point plane line collections grows as $\exp(\Theta(\sqrt n))$}.
Hexagon 2610.00170v1, provenance statement, 9 October 2026.
\url{https://hexagonmath.org/2610.00170v1}

\bibitem{S54}
Raphael Ducay.
\emph{The number of multiplicity sets of $n$-point plane line collections grows as $\exp(\Theta(\sqrt n))$}.
Hexagon 2610.00170v1, research note, 9 October 2026.
\url{https://hexagonmath.org/pdf/2610.00170v1}

\bibitem{S55}
Charles J. Colbourn, Kevin T. Phelps and Vojt\v{e}ch R\"odl.
\emph{Block Sizes in Pairwise Balanced Designs}.
Canad. Math. Bull. 27 (1984), 375--380.
\url{https://doi.org/10.4153/CMB-1984-057-0}

\bibitem{S56}
aiXiv.
\emph{Number of possible line-multiplicity sets of n planar points}.
Secondary status record for problem 607, accessed 16 December 2026.
\url{https://aixiv.online/problems/erdos-607}

\bibitem{S20}
Ken Ono.
\emph{Prescribing the parity of partition numbers}.
arXiv:2612.23506v1, 15 December 2026.
\url{https://arxiv.org/html/2612.23506v1}

\bibitem{S21}
Axiom Math.
\emph{Selected publications}.
Publication index, accessed 16 December 2026.
\url{https://axiommath.ai/research/publications/}

\bibitem{S45}
Haocheng Ju, Guoxiong Gao, Jiedong Jiang, Bin Wu, Zeming Sun, Leheng Chen, Yutong Wang, Yuefeng Wang, Zichen Wang, Wanyi He, Peihao Wu, Liang Xiao, Ruochuan Liu, Bryan Dai and Bin Dong.
\emph{Automated Conjecture Resolution with Formal Verification}.
Technical report, 4 April 2026.
\url{https://frenzymath.com/conjecture_tech_report.pdf}

\bibitem{S13}
Axiom Math.
\emph{Formalizing the Enormous Theorem}.
Axiom Math, 26 October 2026.
\url{https://axiommath.ai/research/the-enormous-theorem-formalized/}

\bibitem{S14}
Axiom Math.
\emph{The Unbalanced Group Theorem}.
Hexagon 2610.00575v1, 27 October 2026.
\url{https://hexagonmath.org/pdf/2610.00575v1}

\bibitem{S42}
Jiesong Zhang.
\emph{Codimension-one holomorphic Anosov diffeomorphisms}.
arXiv:2609.37695v3, 13 October 2026.
\url{https://arxiv.org/pdf/2609.37695}

\bibitem{S44}
Shanghai AI Laboratory.
\emph{[Chinese scientists use a domestic large model to tackle a major mathematical problem]}.
Research announcement in Chinese on Intern-S2 and the Ghys conjecture, 15 October 2026.
\url{https://www.shlab.org.cn/news/5444307}

\bibitem{S46}
Nankai University.
\emph{[Nankai University and ByteDance complete formal verification of the three-dimensional sticky Kakeya conjecture]}.
University news in Chinese, 8 September 2026.
\url{https://news.nankai.edu.cn/ywsd/system/2026/09/08/030074150.shtml}

\bibitem{S47}
Hong Wang and Joshua Zahl.
\emph{Sticky Kakeya sets and the sticky Kakeya conjecture}.
J. Amer. Math. Soc. 39 (2026), 515--585, arXiv:2210.09581v2.
\url{https://arxiv.org/abs/2210.09581}

\bibitem{S34}
Samuil Petkov.
\emph{A Full-Sequence Quantitative Gap Between the Chromatic and Cochromatic Numbers of a Random Graph}.
Hexagon 2611.00562v1, 18 November 2026, corresponding to arXiv:2608.30604v2.
\url{https://hexagonmath.org/2611.00562v1}

\bibitem{S57}
Ibrahim Mian and Shayaan Siddique.
\emph{A Kernel-Checked Exclusion Certificate for Erd\H{o}s Problem 647}.
arXiv:2608.17880v1, 18 August 2026.
\url{https://arxiv.org/pdf/2608.17880}

\bibitem{S40}
Simon Coste.
\emph{The Wasserstein cost of the Girsanov Theorem}.
Hexagon 2611.00407v1, 12 November 2026, contributor record and linked paper.
\url{https://hexagonmath.org/2611.00407v1}

\bibitem{S49}
Z.\ Z.\ Ren, Zhihong Shao, Junxiao Song, Huajian Xin, Haocheng Wang,
Wanjia Zhao, Liyue Zhang, Zhe Fu, Qihao Zhu, Dejian Yang, Z.\ F.\ Wu,
Zhibin Gou, Shirong Ma, Hongxuan Tang, Yuxuan Liu, Wenjun Gao, Daya Guo
and Chong Ruan.
\emph{DeepSeek-Prover-V2: Advancing Formal Mathematical Reasoning via
Reinforcement Learning for Subgoal Decomposition}.
arXiv:2504.21801v2, 18 July 2025.
\url{https://arxiv.org/pdf/2504.21801}

\bibitem{S50}
Zhihong Shao, Yuxiang Luo, Chengda Lu, Z.\ Z.\ Ren, Jiewen Hu, Tian Ye,
Zhibin Gou, Shirong Ma and Xiaokang Zhang.
\emph{DeepSeekMath-V2: Towards Self-Verifiable Mathematical Reasoning}.
arXiv:2511.22570v1, 27 November 2025.
\url{https://arxiv.org/pdf/2511.22570}

\bibitem{S38}
Ahmad Rammal, Niket Patel, Fabian Gloeckle, Amaury Hayat, Julia Kempe, Remi Munos, Charles Arnal and Vivien Cabannes.
\emph{Formalizing Mathematics at Scale}.
arXiv:2605.29955v1, 28 May 2026.
\url{https://arxiv.org/pdf/2605.29955}

\bibitem{S12}
Kevin Buzzard.
\emph{\ldots and the proof is checked in Lean}.
Xena, 12 November 2026.
\url{https://xenaproject.wordpress.com/2026/11/12/and-the-proof-is-checked-in-lean/}

\bibitem{Poly} D. H. J. Polymath. \emph{Variants of the Selberg sieve, and bounded intervals containing many primes}. Preprint, 2014. \url{https://arxiv.org/abs/1407.4897v4}.

\bibitem{Triples} Marijn J. H. Heule, Oliver Kullmann, Victor W. Marek. \emph{Solving and Verifying the boolean Pythagorean Triples problem via Cube-and-Conquer}. Preprint, 2016. \url{https://arxiv.org/abs/1605.00723v1}.

\bibitem{Kepler} Thomas Hales, Mark Adams, Gertrud Bauer, Dat Tat Dang, John Harrison, Truong Le Hoang, Cezary Kaliszyk, Victor Magron, Sean McLaughlin, Thang Tat Nguyen, Truong Quang Nguyen, Tobias Nipkow, Steven Obua, Joseph Pleso, Jason Rute, Alexey Solovyev, An Hoai Thi Ta, Trung Nam Tran, Diep Thi Trieu, Josef Urban, Ky Khac Vu, Roland Zumkeller. \emph{A formal proof of the Kepler conjecture}. Preprint, 2015. \url{https://arxiv.org/abs/1501.02155v1}.

\bibitem{Nav} Alexander Bastounis, Fabian Circelli, Anders C. Hansen. \emph{Navier-Stokes lost in translation: Why Lean verification of AI autoformalisation does not guarantee correct natural language proofs}. Preprint, 2026. \url{https://arxiv.org/abs/2610.08144v1}.

\bibitem{Lei} Zhen Lei, Xiao Ren. \emph{A Simplified Proof of Finite-time Blowup of Navier-Stokes with Smooth Forcing}. Preprint, 2026. \url{https://arxiv.org/abs/2611.41379v1}.

\bibitem{Clay} Clay Mathematics Institute. \emph{Millennium Prize Problems}. Problem statements and expositions. \url{https://www.claymath.org/millennium-problems/} and \url{https://www.claymath.org/library/monographs/MPPc.pdf}.

\bibitem{Jin} Jiashun Jin, Zheng Tracy Ke, Bingcheng Sui. \emph{The Gold Rush in AI4Math: Where Are We Now?}. Preprint, 2026. \url{https://arxiv.org/abs/2608.24961v1}.

\bibitem{Collins} Katherine M. Collins, Simon Frieder, Jonas Bayer, Jacob Loader, Jeck Lim, Peiyang Song, Fabian Zaiser, Lexin Zhou, Shanda Li, Sam Looi, Joshua B. Tenenbaum, Umang Bhatt, Adrian Weller, Jose Hernandez-Orallo, Cameron E. Freer, Valerie Chen, Ilia Sucholutsky. \emph{Human agency in initial human-AI proof formalization workflows}. Preprint, 2026. \url{https://arxiv.org/abs/2606.04273v2}.

\bibitem{FP} First Proof. \emph{Third batch press release}, October 14, 2026. \url{https://1stproof.org/third-batch-press-release.html}.

\bibitem{AlgMeta} Michal Garlik, Svyatoslav Gryaznov, Jiaqi Lu, Rahul Santhanam, Iddo Tzameret. \emph{Meta-Mathematics of Algebraic Complexity}. Preprint, 2026. \url{https://arxiv.org/abs/2610.33938v1}.

\bibitem{SOS} Boaz Barak, David Steurer. \emph{Sum-of-squares proofs and the quest toward optimal algorithms}. Preprint, 2014. \url{https://arxiv.org/abs/1404.5236v2}.

\bibitem{Hodge} Claire Voisin (IMJ). \emph{Hodge loci and absolute Hodge classes}. Preprint, 2006. \url{https://arxiv.org/abs/math/0605766v1}.

\bibitem{BSD} Fabio Ferrari Ruffino. \emph{Introduction to the Birch and Swinnerton-Dyer Conjecture}. Preprint, 2026. \url{https://arxiv.org/abs/2608.25975v1}.

\bibitem{Period} Brian Lawrence, Akshay Venkatesh. \emph{Diophantine problems and $p$-adic period mappings}. Preprint, 2018. \url{https://arxiv.org/abs/1807.02721v3}.

\bibitem{Via} Maryna Viazovska. \emph{The sphere packing problem in dimension 8}. Preprint, 2016. \url{https://arxiv.org/abs/1603.04246v2}.

\bibitem{Interp} Henry Cohn, Abhinav Kumar, Stephen D. Miller, Danylo Radchenko, Maryna Viazovska. \emph{Universal optimality of the $E_8$ and Leech lattices and interpolation formulas}. Preprint, 2019. \url{https://arxiv.org/abs/1902.05438v3}.

\bibitem{Marton} W. T. Gowers, Ben Green, Freddie Manners, Terence Tao. \emph{On a conjecture of Marton}. Preprint, 2023. \url{https://arxiv.org/abs/2311.05762v2}.

\bibitem{Perfect} Peter Scholze. \emph{Perfectoid spaces}. Preprint, 2011. \url{https://arxiv.org/abs/1111.4914v1}.

\bibitem{Lang} Dennis Gaitsgory, Sam Raskin. \emph{Proof of the geometric Langlands conjecture I: construction of the functor}. Preprint, 2024. \url{https://arxiv.org/abs/2405.03599v3}.

\bibitem{SunGe} Yubo Sun, Gennian Ge. \emph{Perfect Matchings and Trifferent Codes}. Preprint, 2026. \url{https://arxiv.org/abs/2612.20852v1}.

\bibitem{Dual} Yasuaki Kobayashi, Kazuhiro Kurita, Kunihiro Wasa. \emph{An ETH-based quasipolynomial lower bound for Dualization}. Preprint, 2026. \url{https://arxiv.org/abs/2610.11473v2}.

\bibitem{Dubno} Elias Dubno. \emph{Zaremba's Conjecture for Geometric Sequences: An Algorithm}. Preprint, 2023. \url{https://arxiv.org/abs/2310.11279v1}.

\bibitem{Zhang} Xin Zhang. \emph{Expansion in $\text{SL}_2(\mathbb Z/q\mathbb Z)$ and Zaremba's conjecture}. Preprint, 2026. \url{https://arxiv.org/abs/2605.02518v2}.

\bibitem{Mont} Richard Montgomery. \emph{A proof of the Ryser-Brualdi-Stein conjecture for large even $n$}. Preprint, 2023. \url{https://arxiv.org/abs/2310.19779v1}.

\bibitem{Strong} Runze Wang. \emph{An improved bound on the strong chromatic index via local flag algebras}. Preprint, 2026. \url{https://arxiv.org/abs/2611.22031v2}.

\bibitem{Shunia} Joseph M. Shunia. \emph{Nested masks for Kazhdan--Lusztig polynomials}. Hexagon 2612.01387v1, December 2026. \url{https://hexagonmath.org/pdf/2612.01387v1}.

\bibitem{DirAS}
A. Abdi and T. Schwarcz.
\emph{Testing the max-flow min-cut property and the replication conjecture}.
Preprint, 2026, version 2.
\url{https://arxiv.org/abs/2606.16543v2}.

\bibitem{DirMF}
H. Mao and K. Fang.
\emph{The quantum capacity of depolarizing channels: an exact solution in the low-noise regime}.
Preprint, 2026, version 1.
\url{https://arxiv.org/abs/2612.20522v1}.

\bibitem{DirCGPV}
F. Chierichetti, M. Giacchini, A. Panconesi and A. Vattani.
\emph{A New Impossibility Result for Online Bipartite Matching Problems}.
Preprint, 2025, version 2.
\url{https://arxiv.org/abs/2504.14251v2}.

\bibitem{DirBT}
V. V. Batyrev and Y. Tschinkel.
Rational points on some Fano cubic bundles.
\emph{C. R. Acad. Sci. Paris, S\'erie I} \textbf{323} (1996), 41--46.
\url{https://www.persee.fr/doc/cras_0764-4442_1996_num_323_1_25196}.

\bibitem{Hex} Hexagon Mathematics Foundation. \emph{About Hexagon}. \url{https://hexagonmath.org/about}.
\end{thebibliography}
\end{document}